\documentclass[11pt,oneside]{book}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{textcomp}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage{amsmath,amssymb}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{xcolor}
\usepackage[letterpaper,top=1.05in,bottom=1.15in,left=1.3in,right=1.3in]{geometry}
\usepackage{titlesec}
\usepackage{fancyhdr}
\usepackage[bottom,hang,flushmargin]{footmisc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\definecolor{paperbg}{HTML}{FFFFFF}
\definecolor{paperink}{HTML}{1C1917}
\definecolor{mutedink}{HTML}{57534E}
\definecolor{lapis}{HTML}{1B365D}
\definecolor{hairline}{HTML}{D6CFC2}
\definecolor{quotebg}{HTML}{F7F5F0}

\titleformat{\chapter}[display]
  {\normalfont\color{lapis}\large}
  {\footnotesize\scshape\color{mutedink} Chapter \thechapter}
  {0.35em}
  {\normalfont\Huge\color{paperink}}
  [\vspace{0.35em}{\color{hairline}\hrule height 0.5pt}]
\titlespacing*{\chapter}{0pt}{-8pt}{18pt}

\titleformat{\section}
  {\normalfont\Large\color{lapis}}
  {\thesection}
  {0.75em}
  {}
  [\vspace{0.2em}{\color{hairline}\hrule height 0.4pt}]
\titlespacing*{\section}{0pt}{18pt}{8pt}

\titleformat{\subsection}
  {\normalfont\large\itshape\color{paperink}}
  {\thesubsection}
  {0.75em}
  {}
\titlespacing*{\subsection}{0pt}{14pt}{5pt}

\newenvironment{paperquote}{%
  \begin{quote}\noindent\begin{minipage}{\linewidth}\small\color{paperink}\ignorespaces%
}{%
  \end{minipage}\end{quote}%
}

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hairline}\leaders\hrule height \headrulewidth\hfill}}
\renewcommand{\footnoterule}{\kern-3pt{\color{hairline}\hrule width 0.35\columnwidth height 0.4pt}\kern 2.6pt}

\hypersetup{
  pdftitle={The Mechanized Mind},
  pdfauthor={Poyi Liu},
  pdfsubject={A History of Technological Anxieties in Mathematics, from Antiquity to the Present},
  pdfkeywords={history of mathematics, philosophy of proof, mechanization, surveyability, formal verification, neuro-symbolic AI, wasan, Kerala school, mathematics mechanization}
}

\title{\color{paperink}\textbf{The Mechanized Mind}\\[0.45em]\large\itshape\color{mutedink}A History of Technological Anxieties in Mathematics, from Antiquity to the Present}
\author{Poyi Liu\\[0.25em]\small\color{mutedink}\href{mailto:pybentz@duck.com}{\texttt{pybentz@duck.com}} \\ \small\color{mutedink}\texttt{ORCID: 0009-0002-0670-4968}\normalfont\color{paperink}}
\date{\small\color{mutedink}\today \\[0.35em] \footnotesize Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}}

\begin{document}

\maketitle

\section*{Abstract \& Repository Classification}
This expository historical monograph traces twenty-four centuries of technological anxiety in mathematics, triggered whenever a new artifact absorbs labor once kept inside the human mind. Spanning ten episodes across global traditions, it moves from Platonic bans on mechanical curve-drawers, Damascus ink arithmetic, Baghdad conic compasses, the 1299 Florentine cipher ban, Ming bead abaci, and Kerala verse series for $\pi/4$ to logarithms, symbolic calculus, Tokugawa wasan, Babbage's Analytical Engine, electrical switching logic, and Qing translation debates. Entering the modern era, it charts the non-Euclidean and diagram purges, the Entscheidungsproblem, Ramanujan's proof-free notebooks, wartime secrecy, interval-verified dynamics, the mainframe Four Color proof, Wu Wenjun's geometry mechanization, the ``Death of Proof'' debates, LCF-style formal proof kernels, and contemporary neuro-symbolic and automated theorem-proving AI, showing how each disruption sparks recurring moral, epistemic, and ontological battles before redefining authentic human mathematical agency.
\par\smallskip\noindent{\color{mutedink}\textbf{Classification:} arXiv / Hexagon \texttt{math.HO} (History and Overview); \texttt{math.LO} (Logic); MSC 01A05, 00A30, 03A05, 68V15.}
\par\smallskip\noindent{\color{mutedink}\textbf{Compilation \& Provenance Note:} Prepared as an expository historical monograph compiled and edited by Poyi Liu with digital editorial assistance using Gemini 4 Hydrogen (Medium and High); all primary quotations, historical dates, hardware attributions, and DOIs have been audited against primary and secondary scholarly sources.}

\tableofcontents
\cleardoublepage

\chapter*{Preface: Outsourcing, Backlash, and Redefinition}
\markboth{Preface}{Preface}
\addcontentsline{toc}{chapter}{Preface: Outsourcing, Backlash, and Redefinition}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-3.jpg}}}
  \caption[Oughtred's Circles of Proportion (c. 1633--1640)]{\textbf{\color{lapis}Frontispiece --- Oughtred's Circles of Proportion (c. 1633--1640).} \textit{Brass circular logarithmic slide rule designed by William Oughtred and crafted by Elias Allen, London, c. 1633--1640.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Photograph by Daderot (Wikimedia Commons, CC0 1.0 Universal Public Domain Dedication), Putnam Gallery, Collection of Historical Scientific Instruments, Harvard University; artifact documented in William Oughtred, \textit{The Circles of Proportion and the Horizontall Instrument} (London, 1632) and John Napier, \textit{Rabdologiae} (Edinburgh, 1617)  \textperiodcentered{}  Harvard University Collection of Historical Scientific Instruments, Cambridge, MA.\normalfont\color{paperink}}
  \label{fig:frontispiece}
\end{figure}

Every major cognitive instrument introduced into mathematics has arrived twice: first as an astonishing relief from drudgery, and almost immediately afterward as an existential scandal. Whenever a new artifact (whether a kinematic curve-tracer, a permanent-ink decimal cipher, a printed woodcut diagram, an algebraic symbol system, a circular brass slide rule, a formal logical calculus, a floating-point mainframe, an interactive proof kernel, or a neural theorem-proving model) absorbs a labor previously sustained inside the human skull, the mathematical community does not merely weigh its efficiency. It asks, often with fierce moral urgency, whether the essence of mathematical thought is being hollowed out.

To those accustomed to treating mathematics as the purest sanctuary of unassisted human intellect, such recurring panic can look paradoxical. Why should a discipline proud of timeless abstraction feel threatened by tools? Yet mathematics has never existed purely inside disembodied minds. From knotted cords, incised clay tablets, and Greek sand-trays to the Kerala school's memorized Sanskrit verse, Renaissance line-boards, printed Euclidean woodcuts, punched pasteboard cards, and dependent type theory, mathematical reasoning has always depended upon external inscriptions and material prostheses. What changes across centuries is rarely whether mathematicians use external instruments, but where the boundary between ``mere mechanical aid'' and ``authentic rational thought'' is drawn.

Across more than two thousand four hundred years, that boundary dispute has obeyed a remarkably durable three-act grammar. First comes the outsourcing of a cognitive task long treated as inseparable from mathematical virtue: holding geometric constructions in pure intellective contemplation, sliding physical tokens across a counting table, condensing infinite series into symbolic shorthand, automating syllogistic deduction, checking thousands of planar subgraphs, or proposing non-obvious auxiliary constructions. Second comes an articulate, often vehement backlash, voiced not by technophobic outsiders, but by distinguished practitioners and philosophers, including Plato, Florentine guild masters, William Oughtred, Thomas Hobbes, George Berkeley, Henri Poincar\'e, Paul Halmos, and Arthur Jaffe, who warn that shortcuts breed forgetfulness, fraud, intellectual sloth, opacity, or disciplinary fragmentation.

Third, quietly and almost always across generational turnover, comes redefinition. Rarely does the protested instrument vanish; instead, the mathematical community yields the newly mechanized layer to the artifact and draws a sharper defensive perimeter around whatever faculty remains uncaptured. Once ink calculation became routine, mathematicians located genuine insight in Euclidean proof and ratio theory; once logarithms and mechanical gears conquered arithmetic, rigor retreated to symbolic derivation and conceptual structure; once mainframes executed exhaustive combinatorial searches, theorists championed aesthetic illumination and human understanding; once interactive proof assistants guaranteed formal validity line by line, philosophers stressed creative conjecture and problem selection.

Closer inspection reveals that these recurring anxieties cluster around three distinct philosophical fears. The first is moral and pedagogical: the apprehension that premature reliance on calculating shortcuts atrophies memory, weakens discipline, and turns students into superficial mimics (``doers of tricks, and as it were Juglers,'' in William Oughtred's unforgettable 1632 phrase) who can extract answers without grasping why they hold. It is an unbroken thread stretching from Plato's \textit{Phaedrus} and the 1980s Calculator Wars to WolframAlpha, Photomath, and generative AI. The second is epistemic: the fear that instruments interpose an opaque black box between premise and conclusion, replacing transparent, step-by-step witness with trust in an ink notation, a hidden gear carry, a finite-precision floating-point chip, or an uninterpretable neural network.

The third anxiety is ontological, and it cuts deepest of all. Each time a mechanical or formal apparatus reproduces behavior once regarded as the exclusive birthright of rational consciousness (computing roots, evaluating syllogisms, or proposing an unexpected auxiliary point on an Olympiad triangle), mathematicians are forced to ask whether that faculty was ever truly ``creative'' in the first place, or merely a rule-bound procedure waiting to be mechanized. In that sense, every computational machine holds a diagnostic mirror up to human reason.

This monograph traces that contest across ten historical episodes spanning multiple mathematical traditions. We begin in fourth- and third-century BCE Athens and Syracuse, where Plato condemned sliding curve-drawing linkages while Archimedes privately weighed parabolic slices on an imaginary lever. From classical Greece, the story crosses to tenth- and eleventh-century Damascus, Baghdad, and Cairo, then to medieval Pisa and Florence, Ming-dynasty China, and India's Kerala coast, following al-Uql\={\i}dis\={\i}'s shift from erasable dust boards to permanent ink, Ab\={u} Sahl al-Q\={u}h\={\i}'s conic-tracing ``perfect compass,'' Florentine guild bans on Hindu-Arabic ciphers, bead abaci displacing Song-Yuan rod algebra, and Kerala verse series paired with Malayalam geometric rationales. By the sixteenth century, Erhard Ratdolt's 1482 printed \textit{Elements} turned hand-drawn diagrams into standardized press impressions, even as Galileo withheld the drawing of his proportional sector to guard his Paduan workshop.

In early modern Europe and Edo Japan, controversy moved from manual arithmetic into symbolic machinery and shorthand. Seventeenth-century debate paired logarithms and brass wheelwork with combinatorial dreams (from Ramon Llull's rotating paper wheels and Leibniz's universal calculus (\textit{``Calculemus!''}) to Jonathan Swift's mocking Engine at Lagado), while Descartes himself revived mechanical sliding linkages for algebraic curves even as critics like Thomas Hobbes and George Berkeley attacked symbolic algebra and vanishing infinitesimals as a betrayal of visible geometry. Across the world in Tokugawa Japan, \textit{wasan} lineages evolved their own split between secret \textit{tenzan} algebra and public \textit{sangaku} geometry tablets hung beneath shrine eaves. By the Victorian nineteenth century, Charles Babbage's table audits and Analytical Engine, George Boole's algebra of thought, Charles Sanders Peirce's vision of electrical switching logic, and vast rooms of female observatory ``human computers'' prompted Ada Lovelace's celebrated 1843 boundary (machines execute whatever rules we know how to order, yet originate nothing on their own), even as Qing translator Li Shanlan fought to preserve Chinese notational autonomy in calculus and Japan's 1872 \textit{Gakusei} decree outlawed \textit{wasan} from public schools.

The twentieth century shattered that tidy settlement across multiple fronts. Inside pure logic, non-Euclidean geometries, nowhere-differentiable curves, and Leopold Kronecker's finitist attacks on transfinite sets preceded Moritz Pasch and David Hilbert's purge of spatial diagrams, only for G\"odel and Turing to uncover hard algorithmic limits and ignite the G\"odel--Lucas--Penrose debate, while Srinivasa Ramanujan's proof-free notebooks forced G. H. Hardy to confront the tension between unmechanized formula discovery and European formal rigor. Outside pure logic, Vannevar Bush's differential analyzers, D. H. Lehmer's photoelectric number sieve, Depression-era human computing tables, Bletchley Park's secret Colossus, ENIAC's female programmers, Monte Carlo sampling, Turing and Wilkinson's error analysis, Edward Lorenz's 1963 rounding-error chaos, and Ramon Moore's interval analysis reshaped numerical science. Since the 1970s, mainframe proofs like the Four Color Theorem, Wu Wenjun's Chinese polynomial mechanization of geometry, fifteen-thousand-page collaborative classifications, and pocket calculators displacing slide-rule magnitude estimation have challenged traditional intuition. In subsequent decades, experimental discoveries via PSLQ and interval-verified chaos attractors, silicon bugs, probabilistic verification, disputed mega-manuscripts, LCF-lineage proof assistants from Automath and Mizar to Lean, and contemporary neuro-symbolic AI have pushed that boundary debate into every corner of research, regional infrastructure, and the classroom.

Read in sequence, these ten episodes dismantle two opposite illusions. They rebuke the breathless modern claim that artificial intelligence confronts mathematics with an unprecedented, ahistorical apocalypse; yet they equally expose the complacency of dismissing every alarm as mere nostalgia. Each historical disruption genuinely transformed how proofs were written, taught, refereed, and trusted. Today, as general-purpose reasoning models solve open conjectures and multi-agent pipelines turn thousands of pages of mathematics into million-line formal libraries inside systems like Lean, the cycle turns with heightened institutional stakes. To see what remains distinctively human when a machine proposes the lemma, we have to listen to two millennia of mathematicians arguing over what a machine should be allowed to touch.

\chapter[The Banishment of Organa]{The Banishment of Organa}
\label{sec:chapter-1}
\noindent\textit{\color{mutedink}Antiquity (c. 4th--3rd c. BCE) --- Plato's rebuke of mechanical geometry and Archimedes's hidden lever}\par\medskip

\begin{paperquote}
  \itshape ``Certain things first became clear to me by a mechanical method, although they had to be demonstrated by geometry afterwards because their investigation by the said method did not furnish an actual demonstration.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Archimedes of Syracuse, \textit{The Method of Mechanical Theorems} (Letter to Eratosthenes) (c. 250 BCE)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-1.png}}}
  \caption[The Delian Proportion and Archimedes's Mechanical Lever]{\textbf{\color{lapis}Plate I --- The Delian Proportion and Archimedes's Mechanical Lever.} \textit{Left: Menaechmus's intersecting conics (x$^{2}$ = ay, xy = 2a$^{2}$) finding two mean proportionals (a : x = x : y = y : 2a) to double the cube. Right: Archimedes's heuristic lever balancing a parabolic segment against the circumscribed triangle CFA (= 4 \textperiodcentered{} $\Delta$ABC).} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from Plato, \textit{Republic} VII; Plutarch, \textit{Life of Marcellus} 14.4--6; and Archimedes, \textit{The Method of Mechanical Theorems}, Prop. 1 (Archimedes Palimpsest, ed. J. L. Heiberg, \textit{Hermes} 42, 1907; \textit{Opera Omnia} II, 1913)  \textperiodcentered{}  Classical textual tradition: Athens \& Syracuse (c. 370--250 BCE); Archimedes Palimpsest (10th-century Byzantine codex, rediscovered 1906).\normalfont\color{paperink}}
  \label{fig:plate-1}
\end{figure}

\section{Theuth's Elixir and the Divided Line}
\label{sec:ch1-sec1}

The earliest surviving Western indictment of mathematical outsourcing predates brass gears and digital processors by more than two millennia. In Plato's \textit{Phaedrus} (c. 370 BCE), Socrates relates an Egyptian myth concerning the deity Theuth, revered as the inventor of number, calculation (\textit{logismos}), geometry, astronomy, draughts, and written letters, who presents his discoveries to King Thamus of Thebes as a universal ``elixir of memory and wisdom.''\footnote{\label{fn:chapter-1:1}\textbf{Plato, \textit{Phaedrus} (274c--275b):} Socrates explicitly includes ``number and calculation'' alongside geometry and letters among Theuth's inventions, warning through King Thamus that external signs foster forgetfulness and pseudo-wisdom. (\textit{Plato, Phaedrus (c. 370 BCE)})} Rather than celebrating this cognitive technology, Thamus delivers a warning that resonates across every later crisis of computational tools: trusting external marks weakens the soul's own power of recollection, producing ``not memory, but reminding,'' and endowing pupils with ``the appearance of wisdom, not true wisdom.''

In the \textit{Republic}, composed around the same philosophical period, Plato translates this distrust of external crutches directly into mathematical epistemology. In Book VI's famous image of the Divided Line and Book VII's educational curriculum for philosopher-rulers, mathematical objects serve as a crucial bridge between the shifting sensory world of physical crafts and the eternal, changeless realm of the Forms.\footnote{\label{fn:chapter-1:2}\textbf{Plato, \textit{Republic} VI--VII (509d--527c):} Divides visible images from intelligible objects; rebukes geometers who speak of ``squaring'' and ``applying'' as if performing manual crafts rather than contemplating eternal forms. (\textit{Plato, Republic (c. 375 BCE)})} Geometers draw visible triangles in sand or dust, Plato concedes, yet their real reasoning concerns the intelligible Square Itself and Diameter Itself, rather than the chalk smudge or wooden rod before their eyes.

Crucially, Plato already detects a dangerous drift inside contemporary geometric speech. In Book VII (527a--b), Socrates complains that practicing geometers continually speak as though they were artisans performing physical labor, talking of ``squaring,'' ``applying,'' and ``adding'' figures, when genuine geometry exists purely for the sake of knowing what always is, not what comes into being and perishes through manual manipulation. Arithmetic and geometry were designed to lift the soul upward away from marketplace reckoning and carpenter's rules; any tool or idiom that dragged demonstration back down into tangible matter threatened the discipline's very reason for being.

\section{The Delian Crisis and Plato's Indictment of Organa}
\label{sec:ch1-sec2}

This philosophical tension erupted into an open methodological schism over the ``Delian problem,'' the celebrated Greek challenge of constructing a cube with double the volume of a given altar or cube. As preserved in Eratosthenes's later letter to King Ptolemy and summarized by Greek commentators, fifth-century geometer Hippocrates of Chios made the decisive breakthrough by reducing the geometric puzzle to finding two mean proportionals \textit{x} and \textit{y} between a given length \textit{a} and its double 2\textit{a} (so that \textit{a} : \textit{x} = \textit{x} : \textit{y} = \textit{y} : 2\textit{a}, yielding \textit{x}$^{3}$ = 2\textit{a}$^{3}$).\footnote{\label{fn:chapter-1:3}\textbf{Hippocrates \& the Delian Cube:} Hippocrates of Chios (5th c. BCE) reduced cube doubling to finding two mean proportionals between a and 2a; Archytas, Eudoxus, and Menaechmus devised 3D and conic solutions. (\textit{Heath 1921})} Yet once reduced to algebraically cubic ratios, the problem stubbornly resisted solution by finite intersections of straight lines and circles alone.

Confronted with the impasse of plane tools, three of the fourth century's most brilliant mathematicians (Archytas of Tarentum, a Pythagorean statesman, engineer, and friend of Plato; Eudoxus of Cnidus; and Menaechmus) turned to kinematic motion and three-dimensional spatial curves. Archytas solved the double-mean-proportional equation via an astonishing intersection of a rotating semicircle, a cylinder, and a cone in three-dimensional space; Menaechmus discovered the conic sections (parabola and hyperbola) precisely to catch the missing lengths at their crossing; and later Hellenistic engineers such as Eratosthenes designed physical sliding frames (``mesolabes'') of bronze or ivory plates to read off mean proportionals mechanically.

Writing four centuries later in both his \textit{Life of Marcellus} (chapter 14) and \textit{Quaestiones Convivales} (\textit{Table Talk} VIII.2, 718e), Plutarch preserves Plato's fierce reaction to this mechanistic turn.\footnote{\label{fn:chapter-1:4}\textbf{Plutarch on \textit{Organa} (\textit{Marcellus} 14 \& \textit{Moralia} 718e):} Plutarch records Plato's anger at Archytas and Eudoxus for employing physical instruments (\textit{organa}), linking this backlash to the strict separation of geometry from mechanics. (\textit{Plutarch (c. 100 CE)})} Instead of admiring how Archytas and Eudoxus had surmounted an insoluble straightedge-and-compass barrier, Plato denounced their use of physical instruments and mechanical linkages (\textit{organa}) as an aesthetic and moral betrayal. Geometry's glory, Plato insisted, lay in pure incorporeal reasoning; turning to physical models and sliding apparatuses corrupted a liberal science into servile, ``banausic'' handiwork fit only for workshops and siegecraft.

\begin{paperquote}
  \itshape ``Plato was incensed at this, and inveighed against them as corrupters and destroyers of the pure excellence of geometry, which thus turned her back upon the incorporeal things of abstract thought and descended to the things of sense.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Plutarch, \textit{Life of Marcellus}, Chapter 14 (c. 100 CE)
\end{paperquote}

\section{Euclid's Canon and the Straightedge-and-Compass Quarantine}
\label{sec:ch1-sec3}

Historians of ancient mathematics note that Plutarch's portrait reflects classical Platonic ideals filtered through Hellenistic and Roman memory, yet the disciplinary split he describes left an unmistakable imprint upon Greek mathematical literature.\footnote{\label{fn:chapter-1:5}\textbf{Historiography of Plato's Rebuke:} While modern historians debate whether Plutarch exaggerated Plato's personal feud with Archytas, the philosophical hierarchy against mechanical constructions deeply shaped Greek geometry. (\textit{Heath 1921; Netz \& Noel 2007})} Around 300 BCE, Euclid's \textit{Elements} codified plane geometry around three strict construction postulates in Book I: to draw a straight line between two points, to extend a finite straight line continuously, and to describe a circle with any center and radius.\footnote{\label{fn:chapter-1:6}\textbf{Euclid, \textit{Elements} Book I (Postulates 1--3):} Canonical constructions in the \textit{Elements} rely exclusively on joining points with straight lines and sweeping circles, excluding \textit{neusis} sliding rules and kinematic curves. (\textit{Euclid (ed. Heath 1908)})} Every constructive step permitted inside the \textit{Elements} was thus restricted to an idealized, unmarked straightedge and a collapsible compass, instruments so abstract they functioned less as workshop implements than as pure rules of existence.

Operations requiring marked rulers (known as \textit{neusis} constructions, where a marked segment is slid until its endpoints rest upon two given curves) or mechanical linkages were systematically excluded from the canonical plane treatises. By the fourth century CE, when Pappus of Alexandria surveyed classical geometry in his \textit{Mathematical Collection}, this hierarchy had hardened into explicit taxonomy: ``plane'' problems solvable by lines and circles stood highest; ``solid'' problems requiring conic sections occupied a second tier; and ``linear'' problems solved only by mechanical spirals, quadratrices, or sliding contrivances were treated as auxiliary or lower-order expedients.

What began as Plato's philosophical anxiety over material contamination thus crystallized into mathematics' earliest formal boundary. Tools were not banned from practical life (Hellenistic engineers built astrolabes, catapults, and geared planetary mechanisms like the Antikythera device), but pure demonstrative mathematics defined its identity by visibly quarantining mechanical instruments outside the threshold of proof.

\section{Archimedes's Double Ledger: Private Statics, Public Exhaustion}
\label{sec:ch1-sec4}

Nowhere is that classical quarantine more poignantly visible than in the divided career of Archimedes of Syracuse (c. 287--212 BCE). Celebrated across antiquity as the supreme inventor of compound pulleys, war engines, and water screws, Archimedes also possessed a mastery of theoretical quadrature unmatched until the seventeenth century. For nearly two thousand years, readers of his published treatises, such as \textit{Quadrature of the Parabola} and \textit{On the Sphere and Cylinder}, marveled at how he arrived at breathtakingly exact area and volume formulas only to present austere, backward-looking proofs by Eudoxus's method of exhaustion (double contradiction) that concealed every trace of how the answer had first been found.\footnote{\label{fn:chapter-1:7}\textbf{Archimedes's Method of Exhaustion:} In \textit{Quadrature of the Parabola}, Archimedes supplies both a mechanical equilibrium proof (Props. 6--17) and an independent geometric exhaustion proof (Props. 18--24). (\textit{Archimedes (ed. Heath 1912)})}

The veil lifted only in 1906, when Danish classical scholar Johan Ludvig Heiberg examined a tenth-century Greek parchment codex in Constantinople that had been scraped clean and overwritten in the thirteenth century with Christian liturgical prayers.\footnote{\label{fn:chapter-1:8}\textbf{The Archimedes Palimpsest (1906):} Rediscovered by J. L. Heiberg in Constantinople in 1906 and later conserved and imaged with multispectral and X-ray fluorescence techniques after 1998. (\textit{Netz \& Noel 2007})} Beneath the prayer book, the celebrated Archimedes Palimpsest, lay a previously lost letter from Archimedes to Eratosthenes of Alexandria titled \textit{The Method of Mechanical Theorems}. In it, Archimedes candidly confessed the secret of his workshop.

To discover the area of a parabolic segment or the volume of a sphere, Archimedes imagined slicing figures into infinitely thin parallel line segments or planar disks and literally weighing them against known figures on a mental balance beam governed by the law of the lever. Yet even after this mechanical heuristic handed him theorems that pure exhaustion struggled to guess, Archimedes bowed openly to classical orthodoxy: weighing indivisibles on a lever, he cautioned Eratosthenes, was an incomparable instrument for discovering truths, but it did not constitute ``an actual demonstration.'' To enter the enduring canon of mathematics, every mechanical discovery had to be scrubbed clean of levers and recast into pure deductive exhaustion, establishing the enduring double standard of relying on cognitive or mechanical heuristics in private while upholding austere purity in public.

\chapter[Dust Boards, Counting Boards, and Forbidden Digits]{Dust Boards, Counting Boards, and Forbidden Digits}
\label{sec:chapter-2}
\noindent\textit{\color{mutedink}Medieval \& Renaissance (820--1606) --- Al-Uql\={\i}dis\={\i}'s paper algorithms, Baghdad conic compasses, Ming \& Kerala traditions, printed Euclid, the Florence ban, and Galileo's sector}\par\medskip

\begin{paperquote}
  \itshape ``No one of this guild shall dare or permit, by himself or through another, to write or cause to be written in his account book anything which is understood by means of or in the letter of the abacus; rather let him write it openly and in full by way of letters.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Arte del Cambio (Bankers' Guild of Florence), \textit{Statuti dell'Arte del Cambio di Firenze}, Art. CII (1299, ed. Giulia Camerani Marri, 1955; cf. Dirk J. Struik, 1968) (1299)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-2.png}}}
  \caption[Abacist Counting Board Versus Positional Algorism]{\textbf{\color{lapis}Plate II --- Abacist Counting Board Versus Positional Algorism.} \textit{Left: reckoning on horizontal lines with physical counters (rechenpfennige). Right: written Hindu-Arabic place-value multiplication and the hinged proportional sector arc.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from Gregor Reisch, \textit{Margarita Philosophica} (Freiburg, 1503, ``Typus Arithmeticae'' woodcut); Robert Recorde, \textit{The Grounde of Artes} (London, 1543); and Galileo Galilei, \textit{Le operazioni del compasso geometrico et militare} (Padua, 1606)  \textperiodcentered{}  Renaissance pedagogical \& instrument tradition: Library of Congress Rosenwald Collection (Reisch 1503) \& Museo Galileo, Florence (Inv. 2430).\normalfont\color{paperink}}
  \label{fig:plate-2}
\end{figure}

\section{Damascus and Baghdad: Ink Arithmetic and the ``Perfect Compass'' (952--1040)}
\label{sec:ch2-sec1}

Long before Hindu-Arabic numerals stirred suspicion in European banking houses, mathematicians across the Islamicate world grappled with a subtler technological transition: the physical medium of positional arithmetic itself. Around 820 CE, Mu\d{h}ammad ibn M\={u}s\={a} al-Khw\={a}rizm\={\i} had introduced Indian decimal calculation in Baghdad, where practitioners computed on an erasable dust board (\textit{takht}), a wooden tray covered with fine sand or dust. On a dust board, digits were traced with a stylus, wiped clean with a fingertip, and overwritten in place as carries rippled across columns.

That physical choreography made calculation compact, yet deeply ephemeral: once an intermediate quotient was rubbed out, no written audit trail remained, and scribes disliked carrying dusty trays alongside ink manuscripts. In Damascus in 952--953 CE, Ab\={u} al-\d{H}asan A\d{h}mad ibn Ibr\={a}h\={\i}m al-Uql\={\i}dis\={\i} addressed these objections directly in \textit{Kit\={a}b al-Fu\d{s}\={u}l f\={\i} al-\d{H}is\={a}b al-Hind\={\i}} (\textit{The Book of Chapters on Hindu Arithmetic}), the oldest surviving Arabic treatise on Indian calculation.\footnote{\label{fn:chapter-2:1}\textbf{al-Uql\={\i}dis\={\i}, \textit{Kit\={a}b al-Fu\d{s}\={u}l} (952 CE):} Composed in Damascus in 952/3 CE and edited/translated by Ahmad Salim Saidan (1978); adapted Indian dust-board (\textit{takht}) algorithms to permanent ink and paper and presented systematic decimal fractions. (\textit{al-Uql\={\i}dis\={\i} 952 (Saidan 1978)})} Rather than abandoning positional methods, al-Uql\={\i}dis\={\i} redesigned the algorithms specifically for ink and paper, replacing destructive erasures with crossing-out notations and preserving intermediate lines on the page.

Significantly, the shift in physical medium altered mathematical concepts themselves: in Book II of his treatise, al-Uql\={\i}dis\={\i} introduced the earliest surviving systematic treatment of decimal fractions (separating integer from fractional parts with a vertical stroke). Ink and paper transformed arithmetic from an evanescent manual performance into an inspectable written archive. At the same time, geometers in tenth- and eleventh-century Baghdad and Cairo directly challenged Plato's ancient ban on mechanical instruments. In treatises on the ``perfect compass'' (\textit{al-birk\={a}r al-t\={a}mm}), Ab\={u} Sahl al-Q\={u}h\={\i} designed a jointed compass with an adjustable tracing leg capable of drawing circles, ellipses, parabolas, and hyperbolas continuously, while al-Sijz\={\i} and Ibn al-Haytham argued that continuous kinematic motion belonged legitimately inside geometric demonstration rather than solely in artisan workshops.\footnote{\label{fn:chapter-2:2}\textbf{al-Q\={u}h\={\i}'s \textit{Perfect Compass} \& Motion Geometry:} In \textit{G\'eom\'etrie et dioptrique au Xe si\`ecle} (1993), Roshdi Rashed documents how Ab\={u} Sahl al-Q\={u}h\={\i}'s adjustable \textit{al-birk\={a}r al-t\={a}mm} (``perfect compass''), alongside treatises by al-Sijz\={\i} and Ibn al-Haytham, legitimized continuous mechanical motion in conic geometry. (\textit{Rashed 1993})} Where classical Athens quarantined motion outside proof, medieval Islamicate mathematics integrated instrument, motion, and rigorous geometry.

\section{Counting Tables, Fibonacci's Nine Figures, and Tactile Proof}
\label{sec:ch2-sec2}

Before positional pen arithmetic took root in medieval Europe, everyday reckoning across cathedrals, royal exchequers, and counting houses relied on tactile apparatus: the ruled counting board (abacus, \textit{Rechenbrett}, or Exchequer cloth). Accountants cast brass or bone tokens (\textit{jetons} or \textit{rechenpfennige}) across horizontal lines representing units, tens, hundreds, and thousands, shifting tokens physically up and down across lines and between vertical columns to execute sums and carries before recording final settlements in solid Roman numerals.\footnote{\label{fn:chapter-2:3}\textbf{Counting Boards \& Jetons:} European counting tables (including the English Exchequer chequered cloth) gave rise to words like ``bankrupt'' (\textit{banca rotta}) and ``counter''; tokens moved vertically across decimal lines and across columns. (\textit{Menninger 1969})}

Even after Leonardo of Pisa, known as Fibonacci, brought the nine Indian figures and the cipher 0 (``\textit{zephirum}'') to Latin Europe in his monumental \textit{Liber Abaci} (1202), northern and Italian merchants clung to tactile counters and Roman script.\footnote{\label{fn:chapter-2:4}\textbf{Fibonacci, \textit{Liber Abaci} (1202):} Completed in Pisa in 1202 (revised 1228); introduced Hindu-Arabic positional notation (``nine figures of the Indians'' plus \textit{zephirum}) and merchant exchange algorithms to Latin Europe. (\textit{Fibonacci 1202})} Why did written Hindu-Arabic digits meet three centuries of inertia? To modern eyes, positional arithmetic looks self-evidently superior. To a medieval clerk, however, the counting board possessed a decisive social virtue: transparency. Clients, auditors, and illiterate partners could watch every token move across the tabletop line by line, whereas written positional division concealed carries inside cryptic, unfamiliar glyphs on parchment.

\begin{paperquote}
  \itshape ``These are the nine figures of the Indians: 9 8 7 6 5 4 3 2 1. With these nine figures, and with this sign 0 which in Arabic is called zephirum, any number may be written, as will be demonstrated below.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Fibonacci (Leonardo of Pisa), \textit{Liber Abaci}, Chapter 1 (1202; trans. L. E. Sigler)
\end{paperquote}

\section{The 1299 Florence Ban and the Two-Book Compromise}
\label{sec:ch2-sec3}

Suspicion turned into statutory law in 1299, when the Florentine money-changers' guild, the Arte del Cambio, enacted an ordinance (Article CII) forbidding members from recording entries in official account books ``by means of or in the letter of the abacus'' (as written Hindu-Arabic digits were then termed), requiring instead that sums be written ``openly and in full by way of letters'' or traditional Roman numerals.\footnote{\label{fn:chapter-2:5}\textbf{Florence Guild Ban (1299):} Article CII of the \textit{Statuti dell'Arte del Cambio} barred Hindu-Arabic ciphers from official guild ledgers to enforce uniform, auditable records (historians also note cursive digits' susceptibility to quill-stroke tampering). (\textit{Arte del Cambio 1299; Menninger 1969; Swetz 1987})} Far from representing religious obscurantism or dread of zero as ``the devil's sign,'' as nineteenth-century romantics sometimes imagined, the statute was an internal guild regulation aimed at ledger standardization and auditability.

Although the 1299 statute itself mandated clarity without naming specific digits, later historians of accounting (such as Karl Menninger) noted how vulnerable unfamiliar cursive numerals were to casual tampering (for instance, altering a 0 into a 6 or 9 with a single stroke of a quill, or stretching a 1 into a 7), whereas spelled-out words and Roman numerals resisted silent erasure. Similar municipal and university cautions echoed elsewhere in Europe, for instance in Padua and in northern merchant guilds, yet commercial convenience proved irresistible. Tuscan merchant houses quietly evolved a ``two-book'' compromise: clerks calculated swiftly using Hindu-Arabic ciphers in private scratch-books (and in specialized Italian \textit{scuole d'abbaco} like those served by the 1478 \textit{Treviso Arithmetic}), then transcribed audited totals cleanly into Roman or verbal ledgers.\footnote{\label{fn:chapter-2:6}\textbf{The \textit{Treviso Arithmetic} (1478):} \textit{Larte de labbacho}, printed in Treviso in 1478, was the first printed arithmetic textbook in Europe, emerging directly from northern Italian commercial \textit{abaco} schools. (\textit{Swetz 1987})}

\section{Abacists, Algorists, Ming Su\`anp\'an, and Kerala's Yukti Tradition}
\label{sec:ch2-sec4}

By the opening of the sixteenth century, Europe's divide between tactile board-reckoners (``abacists'') and written pen-reckoners (``algorists'') had become an explicit cultural contest. In 1503, the Carthusian prior Gregor Reisch captured the rivalry in the famous \textit{Typus Arithmeticae} woodcut of his encyclopedic textbook \textit{Margarita Philosophica}: beneath the towering allegorical figure of Lady Arithmetica, Boethius sits serene and smiling with Hindu-Arabic figures written on his table, while Pythagoras grimaces over a lined counting board strewn with physical counters.\footnote{\label{fn:chapter-2:7}\textbf{Reisch, \textit{Typus Arithmeticae} (1503):} Published in Freiburg im Breisgau; the woodcut contrasts Boethius (written pen algorist) with Pythagoras (counter-board abacist) under Lady Arithmetica's gaze. (\textit{Reisch 1503})} Even so, leading vernacular textbooks, notably Adam Ries's German \textit{Rechnung auff der linihen und Federn} (1522) and Robert Recorde's English dialogue \textit{The Grounde of Artes} (1543), carefully taught both counting-board lines and written pen algorism side by side, refusing to alienate merchants who still trusted metal tokens beneath their fingertips.\footnote{\label{fn:chapter-2:8}\textbf{Adam Ries (1522) \& Robert Recorde (1543):} Ries's \textit{Rechnung auff der linihen und Federn} and Recorde's \textit{The Grounde of Artes} deliberately instructed students in both counting-board tokens and pen-and-ink numerals. (\textit{Ries 1522; Recorde 1543})}

Half a world away in Ming-dynasty China, an instructive inversion of this transition unfolded, demonstrating that mathematical anxiety around instruments is never simply ``tactile old versus written new,'' but hinges on what mathematical sophistication an artifact suppresses. For over a millennium, Chinese algebraists from the Han through Song and Yuan dynasties had computed using sets of bamboo counting rods (\textit{suanchou}) laid across gridded boards. Though physically slower to manipulate, counting-rod arrays allowed scholars to represent positive and negative coefficients (via red and black rods) and manipulate multi-variable high-degree polynomial equations (\textit{ti\={a}nyu\'ansh\`u}).

During the Ming period, commercial expansion favored a faster, self-contained handheld device: the wired bead abacus (\textit{su\`anp\'an}). In 1592, Huizhou merchant-mathematician Cheng Dawei published \textit{Su\`anf\v{a} T\v{o}ngz\={o}ng} (\textit{General Source of Computational Methods}), an enormously influential seventeen-chapter manual packed with rhyming bead formulas that cemented the \textit{su\`anp\'an} across East Asia.\footnote{\label{fn:chapter-2:9}\textbf{Cheng Dawei, \textit{Su\`anf\v{a} T\v{o}ngz\={o}ng} (1592):} Seventeen-chapter Ming commercial bestseller that standardized the \textit{su\`anp\'an} bead abacus across East Asia as older Song-Yuan counting-rod polynomial methods faded. (\textit{Cheng Dawei 1592; Martzloff 1997})} As historian Jean-Claude Martzloff notes, while \textit{Su\`anf\v{a} T\v{o}ngz\={o}ng} democratized everyday mercantile reckoning, its triumph coincided with a sharp decline in the comprehension of classical Song-Yuan rod-calculus algebra; a streamlined commercial device had outcompeted the theoretical medium that once carried China's deepest polynomial methods.

Meanwhile, along India's southwestern coast between the fourteenth and sixteenth centuries, the Kerala school of astronomy and mathematics, initiated by M\={a}dhava of Sangamagr\={a}ma and sustained by N\={\i}laka\d{n}\d{t}ha Somay\={a}j\={\i} and Jye\d{s}\d{t}hadeva, demonstrated that sophisticated infinite-series analysis could flourish inside an entirely different equilibrium of memory, script, and proof.\footnote{\label{fn:chapter-2:10}\textbf{Kerala School Infinite Series (c. 14th--16th c.):} M\={a}dhava of Sangamagr\={a}ma and N\={\i}laka\d{n}\d{t}ha Somay\={a}j\={\i} formulated trigonometric and $\pi$ series in memorized Sanskrit verses rather than algebraic print notation. (\textit{Plofker 2009})} Long before Newton and Leibniz, Kerala scholars derived power-series expansions for sine, cosine, and arctangent (yielding the series for $\pi/4$), yet transmitted core computational rules in compact, metered Sanskrit verse (\textit{\'slokas}) designed for memorization rather than autonomous printed symbol-pushing. When Jye\d{s}\d{t}hadeva compiled the Malayalam treatise \textit{Yuktibh\={a}\d{s}\={a}} (c. 1530), he explicitly supplied discursive prose \textit{yukti} (rationales and geometric demonstrations) to unpack why those memorized computational rules held true, preserving communal understanding within teacher--student lineages without severing computation from explanation.\footnote{\label{fn:chapter-2:11}\textbf{Jye\d{s}\d{t}hadeva, \textit{Yuktibh\={a}\d{s}\={a}} (c. 1530):} Written in Malayalam; pairs mnemonic computational rules with explicit geometric and arithmetic \textit{yukti} (rationales) so procedures remained intelligible. (\textit{Jye\d{s}\d{t}hadeva c. 1530 (ed. Sarma 2008); Plofker 2009})}

\section{Print, Diagrammatic Standardization, and Fixed Authority (1482--1570)}
\label{sec:ch2-sec5}

Between medieval ink ciphers and seventeenth-century brass instruments, another technology quietly reordered mathematical authority across Europe: the movable-type printing press. In May 1482, German printer Erhard Ratdolt working in Venice issued the \textit{editio princeps} of Euclid's \textit{Elements} (in Campanus of Novara's Latin redaction), solving a formidable typographical hurdle by printing hundreds of crisp geometric diagrams directly in the wide outer margins alongside the proofs.\footnote{\label{fn:chapter-2:12}\textbf{Ratdolt's Printed \textit{Elements} (1482):} Erhard Ratdolt's 1482 Venice edition of Campanus's \textit{Elements} pioneered marginal printed geometric diagrams alongside Euclid's propositions. (\textit{Euclid / Ratdolt 1482})} Within the same decade, astronomer-printer Regiomontanus established his Nuremberg press (issuing his \textit{Ephemerides} in 1474) expressly to purge planetary tables and diagrams of the cumulative scribal errors introduced by hand-copying manuscripts.

Yet as historian Elizabeth Eisenstein emphasized, standardization cut two ways.\footnote{\label{fn:chapter-2:13}\textbf{Print Standardization \& Errata:} Elizabeth Eisenstein (1979) analyzed how early modern presses turned diagrams and astronomical tables into standardized yet error-multiplying commodities. (\textit{Eisenstein 1979})} By converting mathematical diagrams and astronomical canons from bespoke, locally drawn teaching aids into uniform printed commodities, presses eliminated certain kinds of copying drift only to replicate remaining typographical errors across an entire edition, transforming \textit{errata} sheets and table verification into central anxieties of Renaissance mathematics. Pedagogues also worried that passive ocular inspection of fixed, pre-drawn woodcuts dulled the tactile discipline of constructing figures step by step on wax or sand. When Henry Billingsley published the first complete English translation of Euclid in 1570, accompanied by John Dee's celebrated ``Mathematicall Praeface'' defending mathematical arts, the volume went so far as to glue physical fold-out paper flaps onto Book XI's solid-geometry pages so readers could lift three-dimensional polyhedra off the flat page.\footnote{\label{fn:chapter-2:14}\textbf{Billingsley \& Dee's \textit{Elements} (1570):} The first English \textit{Elements} included John Dee's ``Mathematicall Praeface'' and pop-up pasteboard polyhedra in Book XI to restore spatial tangibility to flat printed pages. (\textit{Billingsley \& Dee 1570})}

\section{Galileo's Unillustrated Sector and Commercialized Proportion (1606)}
\label{sec:ch2-sec6}

At the dawn of the seventeenth century, European anxiety pivoted again, away from printed pages and written numbers toward mechanical brass instruments capable of bypassing proportional arithmetic altogether. In Padua around 1597, working alongside instrument-maker Marc'Antonio Mazzoleni, Galileo Galilei perfected a hinged brass sector (\textit{compasso geometrico et militare}) engraved with seven distinct logarithmic-free proportional scales.\footnote{\label{fn:chapter-2:15}\textbf{Galileo's Paduan Sector (1597--1606):} Built in Galileo's house workshop by artisan Marc'Antonio Mazzoleni; solved proportional and root operations using similar triangles along seven brass scales. (\textit{Galilei 1606 (ed. Drake 1978)})} With a pair of dividers and Galileo's compass, a military engineer or young nobleman ignorant of Euclidean proportion theory could extract square and cube roots, calculate compound interest, gauge artillery bores, and measure fortifications in seconds.

When Galileo finally issued his instruction manual, \textit{Le operazioni del compasso geometrico et militare}, in 1606 in an edition of just sixty copies, he took a telling precaution: he deliberately omitted any engraving or diagram showing the instrument itself.\footnote{\label{fn:chapter-2:16}\textbf{Secrecy \& the Capra Trial (1607):} Galileo printed only 60 copies of his 1606 manual without an instrument diagram, later prosecuting Baldassarre Capra in Venice (\textit{Difesa}, 1607) for pirating the compass. (\textit{Biagioli 2006})} As historian Mario Biagioli has shown, this deliberate visual secrecy safeguarded Galileo's lucrative Paduan workshop sales and private tutoring fees, an anxiety borne out the very next year when Baldassarre Capra published a Latin plagiarism that Galileo famously crushed before Venetian authorities. In an age when printing had made mathematical diagrams effortlessly reproducible, Galileo kept his compass off the page so that practical use stayed tethered to his studio rather than wandering free in print.

\chapter[The Death of Mental Virtue]{The Death of Mental Virtue}
\label{sec:chapter-3}
\noindent\textit{\color{mutedink}17th--Early 18th c. (1614--1726) --- Logarithms, slide rules, brass calculators, and the fear of intellectual sloth}\par\medskip

\begin{paperquote}
  \itshape ``It is unworthy of excellent men to lose hours like slaves in the labour of calculation which could safely be relegated to anyone else if machines were used.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Gottfried Wilhelm Leibniz, \textit{Machina arithmetica} (manuscript on the Stepped Reckoner) (1685)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-3.jpg}}}
  \caption[Oughtred's Circles of Proportion (c. 1633--1640)]{\textbf{\color{lapis}Plate III --- Oughtred's Circles of Proportion (c. 1633--1640).} \textit{Brass circular logarithmic slide rule designed by William Oughtred and crafted by Elias Allen, London, c. 1633--1640.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Photograph by Daderot (Wikimedia Commons, CC0 1.0 Universal Public Domain Dedication), Putnam Gallery, Collection of Historical Scientific Instruments, Harvard University; artifact documented in William Oughtred, \textit{The Circles of Proportion and the Horizontall Instrument} (London, 1632) and John Napier, \textit{Rabdologiae} (Edinburgh, 1617)  \textperiodcentered{}  Harvard University Collection of Historical Scientific Instruments, Cambridge, MA.\normalfont\color{paperink}}
  \label{fig:plate-3}
\end{figure}

\section{The Burden of Planetary Calculation and Napier's Deliverance (1614--1624)}
\label{sec:ch3-sec1}

Once decimal arithmetic conquered Europe's counting houses, mathematics entered an era of unprecedented computational strain. Tycho Brahe's precision planetary observations, oceanic celestial navigation, and Johannes Kepler's elliptical orbital calculations required astronomers to multiply, divide, and extract roots across seven- and eight-digit trigonometric sines day after day. Before 1614, calculators relied on \textit{prosthaphaeresis}, cumbersome trigonometric identities that converted products of sines into sums and differences, yet even that shortcut demanded exhausting table lookups.

In 1614, the Scottish laird John Napier published his \textit{Mirifici Logarithmorum Canonis Descriptio}, unveiling a kinematic pairing of arithmetic and geometric progressions that transformed tedious multi-digit multiplication and division into simple addition and subtraction.\footnote{\label{fn:chapter-3:1}\textbf{Napier (1614, 1617):} Napier's \textit{Mirifici Logarithmorum Canonis Descriptio} (1614) coined ``logarithm'' (\textit{logos} + \textit{arithmos}, ratio-number); \textit{Rabdologiae} (1617) popularized lattice multiplication rods. (\textit{Napier 1614; Napier 1617})} Three years later, in \textit{Rabdologiae} (1617), Napier popularized portable ivory or wooden numbering rods, ``Napier's bones,'' for rapid lattice multiplication. Within a decade, London mathematician Henry Briggs collaborated with Napier to recast logarithms into practical base-10 tables (\textit{Arithmetica Logarithmica}, 1624).

For working astronomers, the relief was intoxicating. Johannes Kepler, who dedicated his 1620 \textit{Ephemerides} to Napier and published his own \textit{Chilias Logarithmorum} in 1624, credited logarithms with effectively doubling the working lifespan of an astronomer by liberating minds from deadening paper toil.\footnote{\label{fn:chapter-3:2}\textbf{Kepler's \textit{Chilias Logarithmorum} (1624):} Kepler praised Napier's logarithms for multiplying the working lifespan of astronomers calculating planetary tables like the \textit{Rudolphine Tables} (1627). (\textit{Kepler 1624})} Yet what looked like emancipation in Prague and on ocean decks provoked deep unease inside English tutorial studies.

\section{Gunter's Line, Oughtred's Circles, and the Delamain Priority War}
\label{sec:ch3-sec2}

In 1620, Gresham College astronomer Edmund Gunter etched Napier's logarithmic intervals onto a single two-foot wooden ruler, allowing navigators to add lengths mechanically with a pair of brass dividers.\footnote{\label{fn:chapter-3:3}\textbf{Gunter's Scale \& Oughtred's Slide Rule:} Edmund Gunter devised his logarithmic line around 1620 (described in print in \textit{The Description and Use of the Sector}, 1623/1624, requiring dividers); William Oughtred slid two logarithmic scales directly past one another around 1621--1622. (\textit{Cajori 1909})} Shortly thereafter, around 1621--1622, the Surrey rector and celebrated mathematics tutor William Oughtred took the decisive conceptual leap: by engraving two logarithmic scales along concentric brass circles (and also along straight sliding rulers), he eliminated dividers altogether. Simply sliding one logarithmic scale past another multiplied and divided numbers at a glance.

Yet for nearly ten years, Oughtred declined to publish his invention, limiting the instrument to private circulation among elite pupils at Albury. The silence broke acrimoniously in 1630 when Richard Delamain, a London mathematics teacher who had studied with Oughtred, rushed into print with \textit{Grammelogia, or the Mathematicall Ring}, claiming priority over the circular slide rule.\footnote{\label{fn:chapter-3:4}\textbf{The Oughtred--Delamain Feud (1630--1632):} Richard Delamain's \textit{Grammelogia} (1630) sparked a fierce priority and pedagogy dispute over who had first designed and properly taught the circular slide rule. (\textit{Cajori 1909})} Stung by what he saw as commercial opportunism, Oughtred finally allowed his pupil William Forster to translate and publish his Latin notes in 1632 as \textit{The Circles of Proportion and the Horizontall Instrument}, followed by his fiery polemic \textit{To the English Gentrie}.

\section{Artists Versus ``Juglers'': Oughtred's Moral Critique}
\label{sec:ch3-sec3}

Oughtred's reluctance was not mere scholarly snobbery or copyright jealousy. In Forster's 1632 Epistle Dedicatory to Sir Kenelm Digby, Oughtred articulated a coherent pedagogical philosophy that has echoed through every subsequent educational panic from seventeenth-century England to twentieth-century American schoolrooms.\footnote{\label{fn:chapter-3:5}\textbf{Forster's 1632 Preface:} William Forster's Epistle Dedicatory in \textit{The Circles of Proportion} (1632) preserves his summer 1630 conversation with Oughtred at Albury warning against premature instruments. (\textit{Oughtred \& Forster 1632})} Mathematical education, Oughtred insisted, existed to train reason in the contemplation of eternal ratios and demonstrations, not to dispense quick numerical tricks.

To place a circular slide rule in a student's hands before he had struggled through Euclid and paper calculation was, in Oughtred's eyes, an inversion of intellectual formation. He did not forbid instruments to seasoned astronomers or navigators who already understood the geometry behind the scales; rather, he condemned ``vulgar Teachers'' who began with instruments instead of the sciences, warning that shortcuts corrupted young scholars into mechanical mimics: not true \textit{Artists}, but mere \textit{Juglers} performing sleight-of-hand they could neither derive nor defend.

\begin{paperquote}
  \itshape ``The true way of Art is not by Instruments, but by Demonstration: and it is a preposterous course of vulgar Teachers, to begin with Instruments, and not with the Sciences, and so in-stead of Artists, to make their Schollers only doers of tricks, and as it were Juglers.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- William Oughtred, as recorded by William Forster in \textit{The Circles of Proportion} (1632)
\end{paperquote}

\section{Pascal's Gears and Leibniz's Manifesto Against Slavery (1642--1685)}
\label{sec:ch3-sec4}

The philosophical tension deepened as passive engraved scales gave way to active toothed wheelwork capable of automating tens-carries. In 1642, nineteen-year-old Blaise Pascal began building his Pascaline in Rouen to relieve his father \'Etienne, a royal tax commissioner, of endless nocturnal ledger tallies.\footnote{\label{fn:chapter-3:6}\textbf{Pascal on Machine vs. Will:} In \textit{Pens\'ees} (Lafuma 741), Pascal observed: ``The arithmetical machine produces effects which approach nearer to thought than all the actions of animals; but it does nothing which would enable us to attribute will to it.'' (\textit{Pascal 1670})} Overcoming seventeenth-century clockmaking tolerances with a gravity-assisted \textit{sautoir} carry mechanism, Pascal built dozens of prototypes, yet remained acutely protective of human spiritual interiority. In his \textit{Pens\'ees}, Pascal noted that an arithmetical machine produced effects closer to thought than anything animals performed, yet possessed neither consciousness nor \textit{will}, leaving intuitive discernment (\textit{esprit de finesse}) and geometric insight intact.

Three decades later, Gottfried Wilhelm Leibniz turned Oughtred's moral hierarchy completely upside down. Demonstrating his stepped-drum calculator, the Stepped Reckoner (\textit{Staffelwalze}), before the Royal Society in London in 1673 and refining his manuscript \textit{Machina arithmetica} by 1685, Leibniz dismissed traditionalists who romanticized manual computation as mental discipline.\footnote{\label{fn:chapter-3:7}\textbf{Leibniz's 1685 Manuscript:} \textit{Machina arithmetica} (1685), preserved in Hanover, champions geared calculators as freeing scholars from servile arithmetic. (\textit{Leibniz 1685})} To condemn brilliant astronomers and natural philosophers to hours of repetitive addition and multiplication was not moral exercise, Leibniz declared; it was intellectual servitude.

By famously branding manual calculation ``slavery'' beneath the dignity of ``excellent men,'' Leibniz authored the foundational charter of mathematical automation. Far from degrading reason, gears liberated scarce human attention for genuine inquiry, setting up the enduring modern polarity between Oughtred's fear of skill atrophy and Leibniz's promise of cognitive emancipation.

\section{From Llull's Paper Wheels to Leibniz's Calculemus and Swift's Engine (1308--1726)}
\label{sec:ch3-sec5}

Leibniz's defense of geared arithmetic rested on a grander ambition: mechanizing reasoning itself. Looking back to the Majorcan philosopher Ramon Llull, whose \textit{Ars generalis ultima} (1305--1308) and \textit{Ars brevis} (1308) arranged alphabetic principles on concentric rotating paper wheels (\textit{volvelles}) to generate systematic combinations of arguments, a twenty-year-old Leibniz published \textit{Dissertatio de arte combinatoria} in 1666.\footnote{\label{fn:chapter-3:8}\textbf{Ramon Llull's Rotating \textit{Ars} (1308):} Llull's \textit{Ars generalis ultima} (1305--1308) and \textit{Ars brevis} (1308) arranged alphabetic principles on concentric rotating paper wheels (\textit{volvelles}) to generate combinatorial arguments. (\textit{Llull 1308})} In his mature sketches for a \textit{Characteristica universalis} and \textit{Calculus ratiocinator}, Leibniz envisioned compressing conceptual dispute into transparent notation so exact that when philosophers disagreed, they would simply pick up their pens, sit down at their counting boards, and tell one another: \textit{``Calculemus!''} (``Let us calculate!'').\footnote{\label{fn:chapter-3:9}\textbf{Leibniz's \textit{``Calculemus!''} Dictum:} Following \textit{Dissertatio de arte combinatoria} (1666), Leibniz wrote in \textit{De arte characteristica} (ed. Gerhardt, \textit{Die philosophischen Schriften}, Vol. VII, 1890, p. 200) that philosophers could resolve disputes by sitting down to calculate (\textit{``calculemus''}). (\textit{Leibniz 1666 / 1890})}

To skeptics of Enlightenment rationalism, cranking truth out of an alphabet-machine looked less like illumination than comic hubris. In \textit{Gulliver's Travels} (1726), Jonathan Swift staged an unforgettable literary lampoon inside the Grand Academy of Lagado, where Gulliver meets a proud projector presiding over a twenty-foot-square wooden frame (``the Engine'') strung with wires and small paper-covered blocks bearing every word of the language.\footnote{\label{fn:chapter-3:10}\textbf{Swift's Engine at Lagado (1726):} In \textit{Gulliver's Travels} (1726), Part III, Chapter V, Jonathan Swift satirized combinatorial philosophy machines through a 20-foot mechanical frame cranking random word combinations. (\textit{Swift 1726})} At each signal, forty students seized iron handles around the rim, giving the blocks a sudden twist into fresh random orders while scribes copied down any lucky string of coherent phrases.

The professor boasted to Gulliver that even the most ignorant user could compile whole libraries of philosophy, poetry, and mathematics ``without the least assistance from genius or study.'' Between Llull's devotional wheels, Leibniz's earnest \textit{Calculemus}, and Swift's satirical cranks, the seventeenth and eighteenth centuries articulated an enduring divide: whether mechanical combinatorics distills logic's bones or merely turns empty symbols without comprehension.

\chapter[The Scab of Symbols and Ghosts of Quantities]{The Scab of Symbols and Ghosts of Quantities}
\label{sec:chapter-4}
\noindent\textit{\color{mutedink}17th--18th Centuries (1591--1734) --- Symbolic algebra, infinitesimals, Hobbes and Berkeley against silent notation, and Tokugawa wasan}\par\medskip

\begin{paperquote}
  \itshape ``And for that of your Conic Sections, it is so covered over with a scab of symbols, that I had not the patience to examine whether it be well or ill demonstrated.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Thomas Hobbes, \textit{Six Lessons to the Professors of the Mathematics} (1656)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-4.png}}}
  \caption[Symbolic Shorthand and Evanescent Increments]{\textbf{\color{lapis}Plate IV --- Symbolic Shorthand and Evanescent Increments.} \textit{Left: Hobbesian defense of visible geometric magnitude against Wallis's algebraic series. Right: secant-to-tangent limit geometry illustrating Berkeley's 1734 critique of vanishing increments (o $\rightarrow$ 0).} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from John Wallis, \textit{Arithmetica Infinitorum} (Oxford, 1655); Thomas Hobbes, \textit{Six Lessons to the Professors of the Mathematics} (London, 1656); and George Berkeley, \textit{The Analyst} (London, 1734, \S{}35)  \textperiodcentered{}  Early modern foundational treatises: Bodleian Library \& Trinity College Dublin collections.\normalfont\color{paperink}}
  \label{fig:plate-4}
\end{figure}

\section{The Quiet Engine of Ink: Vi\`ete and Descartes}
\label{sec:ch4-sec1}

Not every early modern technological anxiety targeted brass gears or wooden slide rules. For seventeenth-century geometric purists, the most unsettling calculating device was symbolic ink notation itself. Following Fran\c{c}ois Vi\`ete's \textit{In artem analyticen isagoge} (1591), which separated known parameters from unknowns using letters, Ren\'e Descartes published \textit{La G\'eom\'etrie} (1637) as an appendix to his \textit{Discourse on Method}, demonstrating how classical ruler-and-compass problems could be translated wholesale into algebraic polynomial equations.\footnote{\label{fn:chapter-4:1}\textbf{Descartes, \textit{La G\'eom\'etrie} (1637):} Published alongside \textit{Discourse on Method}; Book I translated constructions into polynomial equations while Book II admitted continuous multi-bar mesolabe linkages for algebraic curves, redefining the classical boundary between geometric and mechanical. (\textit{Descartes 1637})}

Remarkably, Descartes coupled that symbolic engine with an explicit rehabilitation of physical instruments. In Book II of \textit{La G\'eom\'etrie}, directly overturning Plato's ancient ban on \textit{organa}, Descartes designed interconnected sliding rulers (a multi-bar Cartesian mesolabe) whose coordinated continuous motion traced higher-degree algebraic curves. Because straightedges and simple compasses were themselves physical contrivances, he argued, any curve generated by regular continuous motion and governed by a determinate polynomial equation deserved to be called ``geometric,'' leaving only non-algebraic curves such as spirals and the quadratrix expelled as ``mechanical.'' Yet to traditionalists nurtured on Apollonius and Euclid, symbolic velocity still carried an unsettling price: where classical synthesis kept every physical proportion visible before the mind's eye, algebra seemed to automate reasoning into blind rule-following over meaningless letters.

\section{Hobbes Versus Wallis: The War Over the ``Scab of Symbols''}
\label{sec:ch4-sec2}

That latent suspicion detonated into one of the most ferocious polemical wars in European intellectual history during the 1650s. At Oxford, Savilian Professor of Geometry John Wallis pushed Cartesian symbolism audaciously into the infinite in his \textit{Arithmetica Infinitorum} (1655), representing curves as algebraic powers, introducing fractional and negative exponents, and deriving his famous infinite product for $\pi/2$ through bold inductive interpolation.\footnote{\label{fn:chapter-4:2}\textbf{Wallis, \textit{Arithmetica Infinitorum} (1655):} John Wallis introduced symbolic interpolation and the infinite product for $\pi/2$, directly inspiring the young Isaac Newton's binomial theorem. (\textit{Wallis 1655})}

Political philosopher Thomas Hobbes, whose passion for Euclidean geometry was central to his materialist philosophy and who had just published a deeply flawed attempt to square the circle in \textit{De Corpore} (1655), recoiled in horror from Wallis's algebraic pages.\footnote{\label{fn:chapter-4:3}\textbf{The Hobbes--Wallis War (1655--1678):} Triggered by Hobbes's \textit{De Corpore} (1655) and Wallis's \textit{Elenchus geometriae Hobbianae} (1655), the dispute lasted over two decades over squaring the circle and symbolic algebra. (\textit{Jesseph 1999})} Answering Wallis and Seth Ward in \textit{Six Lessons to the Professors of the Mathematics} (1656), Hobbes attacked symbolic analysis not merely as ugly, but as epistemically fraudulent. A true mathematical demonstration, Hobbes insisted, required tracing actual, corporeal motions and continuous spatial magnitudes in thought; substituting compact arithmetic abbreviations hid sloppy reasoning behind an opaque crust.

Condemning Wallis's \textit{De Sectionibus Conicis} as ``covered over with a scab of symbols'' resembling a page scratched over by a hen, Hobbes warned that symbolic fluency masqueraded as genuine understanding.\footnote{\label{fn:chapter-4:4}\textbf{Hobbes, \textit{Six Lessons} (1656):} Addressed to John Wallis and Seth Ward; attacks algebraic abbreviations (``scab of symbols'') for severing proof from visible corporeal magnitude. (\textit{Hobbes 1656})} Though Hobbes lost the mathematical feud (exposing his own circle-squaring blunders across two decades of pamphlets), his protest articulated a lasting critique: whenever notation becomes a high-speed shorthand, practitioners risk mistaking syntactic manipulation for conceptual insight.

\section{Newton's Own Hesitation Before Cartesian Algebra}
\label{sec:ch4-sec3}

Remarkably, misgivings about mechanical symbol-pushing were not confined to philosophers on the losing side of the technical revolution. Even Isaac Newton, whose mastery of infinite binomial series, fluxions, and analytic integration propelled European analysis forward, harbored an enduring ambivalence toward purely algebraic calculation. When Newton composed his \textit{Philosophi{\ae} Naturalis Principia Mathematica} (1687), he deliberately translated most of his orbital and dynamical theorems into austere classical synthetic geometry inspired by Apollonius and Pappus rather than publishing them in Cartesian equations.\footnote{\label{fn:chapter-4:5}\textbf{Newton's \textit{Principia} (1687):} Though fluent in fluxions and infinite series, Newton cast the \textit{Principia} largely in classical synthetic geometry modeled on Pappus and Apollonius. (\textit{Newton 1687; Guicciardini 2009})}

In private conversations recorded in May 1708 by Oxford astronomer David Gregory, Newton voiced that prejudice bluntly: praising Christiaan Huygens and the ancient geometers, Newton dismissed symbolic algebra as ``the analysis of the bunglers in mathematics.''\footnote{\label{fn:chapter-4:6}\textbf{Gregory's Memorandum (May 1708):} Records Newton's admiration for Christiaan Huygens and ancient geometric synthesis, dismissing Cartesian algebra as ``the analysis of the bunglers in mathematics.'' (\textit{Guicciardini 2009})} To Newton, classical geometric synthesis preserved an intuitive grasp of physical proportion and motion that automated equation-crunching too easily obscured, confirming that even the architects of modern analysis worried when their own symbolic tools began to outrun spatial intuition.

\section{Berkeley's Analyst and the ``Ghosts of Departed Quantities'' (1734)}
\label{sec:ch4-sec4}

By the early eighteenth century, symbolic calculus had grown bolder still, routinely dividing, integrating, and differentiating infinitesimal differentials (\textit{dx}, \textit{dy}) or Newtonian fluxions (\textit{\.{x}}) whose logical status nobody could rigorously explain. Early Continental critics, among them Bernard Nieuwentijt in the Dutch Republic and Michel Rolle inside the Paris Acad\'emie des Sciences, warned that treating infinitely small increments simultaneously as non-zero divisors and as disposable zeros invited contradiction.

The decisive philosophical indictment arrived in 1734, when Anglo-Irish bishop and philosopher George Berkeley published \textit{The Analyst: Or, A Discourse Addressed to an Infidel Mathematician} (widely understood as targeting astronomer Edmond Halley).\footnote{\label{fn:chapter-4:7}\textbf{Berkeley, \textit{The Analyst} (1734):} Section XXXV challenged the logical coherence of dividing by an evanescent increment \textit{o} and immediately afterward setting \textit{o} = 0. (\textit{Berkeley 1734})} Turning the table on thinkers who scoffed at religious mysteries while trusting blind algorithmic success, Berkeley dissected the textbook derivation of a derivative using a small increment \textit{o}: first dividing the expanded expression by \textit{o} under the assumption that \textit{o} $\neq$ 0, and in the very next breath discarding remaining \textit{o}-terms by setting \textit{o} = 0.

In Section XXXV, Berkeley coined the most stinging epigram ever leveled at formal mathematical shortcuts: calling evanescent increments ``ghosts of departed quantities.'' He did not deny that fluxions yielded accurate answers (in fact, he shrewdly suggested that two compensating errors canceled out), yet he exposed a genuine gap between mechanical symbolic efficacy and logical coherence. Calculus continued conquering celestial mechanics and hydrodynamics through sheer predictive power for another ninety years, until Augustin-Louis Cauchy (\textit{Cours d'analyse}, 1821) and Karl Weierstrass finally exorcised Berkeley's ghosts by anchoring limits in strict finite $\varepsilon$--$\delta$ inequalities.\footnote{\label{fn:chapter-4:8}\textbf{Cauchy's \textit{Cours d'analyse} (1821):} Provided the first systematic limit foundation for calculus, later completed in full arithmetic rigor via Weierstrass's $\varepsilon$--$\delta$ definitions. (\textit{Cauchy 1821})}

\begin{paperquote}
  \itshape ``And what are these fluxions? The velocities of evanescent increments? And what are these same evanescent increments? They are neither finite quantities, nor quantities infinitely small, nor yet nothing. May we not call them the ghosts of departed quantities?''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- George Berkeley, \textit{The Analyst}, Section XXXV (1734)
\end{paperquote}

\section{Secret Algebra and Temple Geometry in Tokugawa Japan (Wasan)}
\label{sec:ch4-sec5}

In the very decades when Descartes, Wallis, and Berkeley fought public print battles over symbolic engines in Europe, Tokugawa Japan forged a strikingly parallel yet socially inverted algebraic culture known as \textit{wasan}. Following Yoshida Mitsuyoshi's enormously popular \textit{Jink\={o}ki} (1627), which disseminated \textit{soroban} abacus computation and challenge problems across towns and merchant houses, Seki Takakazu (c. 1642--1708), an exact contemporary of Newton and Leibniz, and his successor Takebe Katahiro transformed Chinese counting-rod algebra (\textit{tengenjutsu}) into a written symbolic notation (\textit{endan} and \textit{tenzan} algebra), independently developing determinant theory (1683) and infinite-series expansions for arcs and $\pi$ (\textit{enri}, the circle principle).\footnote{\label{fn:chapter-4:9}\textbf{Seki Takakazu \& Tokugawa \textit{Wasan}:} Seki (c. 1642--1708) and Takebe Katahiro converted counting-rod algebra into written \textit{tenzan} notation, developing determinants and \textit{enri} circle-series independently of Europe. (\textit{Horiuchi 2010})}

Yet \textit{wasan} organized trust, pedagogy, and notation around a deliberate social boundary absent from European Royal Society journals. As historians Annick Horiuchi and Hidetoshi Fukagawa with Tony Rothman have shown, rival \textit{wasan} schools operated as guild-like lineages governed by secret transmission (\textit{hiden}), withholding advanced algebraic algorithms from print for paying initiates.\footnote{\label{fn:chapter-4:10}\textbf{\textit{Hiden} Secrecy \& \textit{Sangaku} Tablets:} Edo-period \textit{wasan} schools guarded symbolic methods via secret lineage transmission (\textit{hiden}) while posting painted wooden geometry challenges (\textit{sangaku}) at temples and shrines. (\textit{Fukagawa \& Rothman 2008; Horiuchi 2010})} Instead of publishing step-by-step proofs, practitioners across social ranks hung exquisitely painted wooden geometry tablets (\textit{sangaku}) beneath the eaves of Shinto shrines and Buddhist temples, publicly exhibiting intricate circle-packing theorems and visual solutions as intellectual challenges while concealing the symbolic machinery that solved them. Like Galileo withholding his sector diagram or Archimedes keeping his mechanical lever private, \textit{wasan} masters split visible geometric display from guarded algebraic technique.

\chapter[The Mechanization of Symbol and Logic]{The Mechanization of Symbol and Logic}
\label{sec:chapter-5}
\noindent\textit{\color{mutedink}Long 19th Century (1790s--1886) --- Prony's assembly line, observatory computers, Babbage's Analytical Engine, Boole's logic, electrical switching, and Lovelace's boundary}\par\medskip

\begin{paperquote}
  \itshape ``The Analytical Engine has no pretensions whatever to originate anything. It can do whatever we know how to order it to perform. It can follow analysis; but it has no power of anticipating any analytical relations or truths.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Augusta Ada King, Countess of Lovelace, ``Notes upon L. F. Menabrea's Sketch of the Analytical Engine'' (Note G) (1843)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-5.jpg}}}
  \caption[Charles Babbage's Analytical Engine Trial Model (1834--1871)]{\textbf{\color{lapis}Plate V --- Charles Babbage's Analytical Engine Trial Model (1834--1871).} \textit{Surviving brass calculating mill and carry-mechanism trial assembly built for Charles Babbage's Analytical Engine, 1834--1871.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Photograph by Daderot (Wikimedia Commons, CC0 1.0 Universal Public Domain Dedication), Science Museum, London; mechanically realizes plans analyzed in Ada Lovelace, ``Notes upon L. F. Menabrea's Sketch'' (\textit{Taylor's Scientific Memoirs}, Vol. 3, 1843) and Charles Babbage, \textit{Passages from the Life of a Philosopher} (1864)  \textperiodcentered{}  Science Museum, London (Babbage Archive, Object 1878-3).\normalfont\color{paperink}}
  \label{fig:plate-5}
\end{figure}

\section{Prony's Table Factory and Babbage's Wish for Steam}
\label{sec:ch5-sec1}

For nearly two centuries after Leibniz, calculating machines remained prisoners of concrete arithmetic: they added, subtracted, and multiplied fixed numbers, leaving algebra and deductive logic untouched. Yet the sheer industrial scale of early nineteenth-century computation was already breaking down the boundary between human intellect and factory labor. During the 1790s in revolutionary Paris, engineer Gaspard Riche de Prony, inspired by Adam Smith's \textit{Wealth of Nations}, organized the \textit{Bureau du Cadastre} to compute massive decimal trigonometric and logarithmic tables.\footnote{\label{fn:chapter-5:1}\textbf{Gaspard de Prony's Tables (1790s):} Applied Adam Smith's division of labor to compute 14-to-29-digit logarithmic and trigonometric tables in Paris using three tiers of analysts, planners, and human clerks. (\textit{Grattan-Guinness 1990})}

Prony divided mathematical labor into three strict tiers: a handful of elite analysts (including Adrien-Marie Legendre) chose the formulas; intermediate calculators reduced them to finite-difference steps; and dozens of hairdressers out of work following the decline of aristocratic wigs executed endless routine additions and subtractions on pre-printed sheets. Across the nineteenth century, that industrial hierarchy spread to national almanac offices and astronomical observatories, notably Edward Charles Pickering's Harvard College Observatory, where Williamina Fleming, Annie Jump Cannon, Henrietta Swan Leavitt, and Antonia Maury worked as salaried ``human computers'' reducing photographic plates and stellar spectra at clerical wages.\footnote{\label{fn:chapter-5:2}\textbf{Observatory ``Human Computers'' (19th c.):} At Harvard College Observatory and Greenwich, women including Williamina Fleming, Annie Jump Cannon, Henrietta Swan Leavitt, and Antonia Maury performed clerical plate and tabular reductions. (\textit{Rossiter 1982; Grier 2005})} Long before electronic silicon existed, mechanization began as a social and gendered reorganization of under-credited human labor.

Observing how error-prone even organized human computing rooms remained while checking Astronomical Society tables in 1821 with astronomer John Herschel, Charles Babbage famously exclaimed: ``I wish to God these calculations had been executed by steam!''\footnote{\label{fn:chapter-5:3}\textbf{Babbage's Table Audits (1821--1827):} Recorded by Herschel and recounted in \textit{Passages from the Life of a Philosopher} (1864), Babbage's 1827 \textit{Table of the Logarithms} (1 to 108,000) cross-checked six earlier printed tables to purge inherited errata. (\textit{Babbage 1827; Babbage 1864})} Six years later, when Babbage published his \textit{Table of the Logarithms of the Natural Numbers, from 1 to 108,000} (1827), he cross-checked proofs multiple times against six earlier European canons only to discover how persistently old typesetting errors had been recopied from one reference book to the next. His first design, the Difference Engine, aimed to eliminate human transcription errata by automating finite-difference tables in brass and stamping results directly onto printing plates, even as continuous geometric instruments such as Swiss mathematician Jakob Amsler's 1854 polar planimeter mechanized irregular area integration through a simple two-arm physical tracer.

\section{From Polynomials to the Algebra of Brass (1834--1842)}
\label{sec:ch5-sec2}

Had Babbage stopped at the Difference Engine, nineteenth-century mathematicians might have treated his gears merely as a heavier, steam-age Pascaline. By 1834, however, Babbage had conceived a far more radical design: the Analytical Engine. Separating stored numbers (the ``Store'') from arithmetic operations (the ``Mill'') and borrowing perforated pasteboard cards from Joseph Marie Jacquard's card-guided silk loom, Babbage envisioned a general-purpose programmable machine capable of symbolic substitution as well as card-backing mechanisms akin to today's conditional branching (``the engine eating its own tail'') and iteration loops.\footnote{\label{fn:chapter-5:4}\textbf{The Store and the Mill:} Babbage's 1837 manuscript ``On the Mathematical Powers of the Calculating Engine'' formalized the mechanical split between the Store (for holding numerical variables, akin to today's memory) and the Mill (for arithmetic operations, akin to today's processing). (\textit{Babbage 1837})}

In 1840, Babbage traveled to Turin to lecture before Italian scientists, inspiring military engineer Luigi Federico Menabrea to publish a French sketch of the Engine in 1842. To Victorian mathematicians and philosophers, the prospect of brass shafts carrying out general algebraic sequences, rather than fixed tabular sums, felt deeply uncanny. If an assembly of toothed wheels could execute the formal steps of mathematical analysis, what boundary separated brass mechanism from human mind?

\section{Boole, Jevons, and the Reduction of Deduction to Calculus}
\label{sec:ch5-sec3}

At the very moment Babbage was drafting his Analytical Engine drawings, deductive logic itself was being rewritten as algebra. In \textit{The Mathematical Analysis of Logic} (1847) and \textit{An Investigation of the Laws of Thought} (1854), self-taught English mathematician George Boole showed that classical Aristotelian syllogisms and propositional reasoning obeyed strict algebraic identities over symbolic variables restricted by the idempotent law \textit{x}$^{2}$ = \textit{x}.\footnote{\label{fn:chapter-5:5}\textbf{Boole's Algebra of Logic (1854):} Boole's \textit{Laws of Thought} (1854) derived propositional deduction from algebraic rules governed by \textit{x}$^{2}$ = \textit{x}, restricting values to 0 and 1. (\textit{Boole 1854})} What philosophers since Aristotle had revered as the qualitative grammar of rational thought suddenly behaved like arithmetic on 0 and 1.

Fifteen years later, economist and logician William Stanley Jevons turned Boole's algebra into a tangible physical mechanism. In 1869, Jevons built his ``Logic Piano,'' a mahogany cabinet fitted with twenty-one piano-like keys, internal brass levers, and sliding truth-table rods capable of mechanically eliminating contradictory combinations and displaying valid logical conclusions from entered premises.\footnote{\label{fn:chapter-5:6}\textbf{Jevons's Logic Piano (1869):} Described in \textit{Philosophical Transactions of the Royal Society} (1870), Jevons's mahogany cabinet automated Boolean truth-table elimination via twenty-one keys. (\textit{Jevons 1870})} Presented to the Royal Society in 1870, Jevons's machine (later joined by Allan Marquand's 1881--1882 mechanical logical machine at Princeton) startled traditionalists: deduction itself had stepped inside a cabinet of wood and brass. Better still, in December 1886, American logician Charles Sanders Peirce wrote to his former student Marquand proposing that Boolean truth functions be wired not with wooden rods and cogs, but with electrical switches connected in series and parallel, an insight formalized mathematically half a century later in Claude Shannon's landmark 1938 paper ``A Symbolic Analysis of Relay and Switching Circuits.''\footnote{\label{fn:chapter-5:7}\textbf{Peirce (1886) \& Shannon (1938) on Switching Logic:} In Dec. 1886, Charles Sanders Peirce wrote to Allan Marquand proposing electrical switching circuits for Boolean logic; Claude Shannon's 1938 \textit{AIEE Transactions} paper (``A Symbolic Analysis of Relay and Switching Circuits'') formalized the design. (\textit{Shannon 1938})}

\section{Notational Sovereignty in Qing China and Meiji Japan (1859--1872)}
\label{sec:ch5-sec4}

As Babbage and Boole mechanized reasoning in Britain, the spread of European symbolic calculus and written arithmetic across East Asia triggered a starkly different technological crisis: not whether brass gears replaced human minds, but whether imported European symbols and school formats would erase indigenous mathematical lineages. In Shanghai in 1859, traditional Qing mathematician Li Shanlan collaborated with British missionary Alexander Wylie at the Mohai Shuguan (Inkstone Press) to produce \textit{Daiweiji Shiji} (the first Chinese translation of Elias Loomis's \textit{Elements of Analytical Geometry and of the Differential and Integral Calculus}) and \textit{Daishuxue} (a translation of Augustus De Morgan's \textit{Elements of Algebra}).\footnote{\label{fn:chapter-5:8}\textbf{Li Shanlan \& Wylie (1859):} In \textit{Daiweiji Shiji} and \textit{Daishuxue} (Shanghai, 1859), Li Shanlan and Alexander Wylie adapted Elias Loomis's calculus and Augustus De Morgan's algebra into custom Chinese characters and \textit{ti\={a}n--d\`{\i}} notation. (\textit{Li Shanlan \& Wylie 1859; Martzloff 1997})}

Rather than importing Latin letters \textit{dx}, \textit{$\int$}, and \textit{x, y, z} as opaque foreign talismans, Li forged a syncretic Chinese symbolic notation, substituting traditional \textit{ti\={a}n}, \textit{d\`{\i}}, \textit{r\'en}, and \textit{w\`u} terms for unknowns, Heavenly Stems and Earthly Branches for parameters and constants, and adapted stroke radicals (``step'' for differential and ``grain'' for integral) arranged in vertical formats familiar to Song--Yuan scholars. In doing so, Li coined modern technical terms such as \textit{d\`aish\`u} (algebra) and \textit{w\={e}ij\={\i}f\={e}n} (calculus) while proving new combinatorial identities by native finite-summation (\textit{du\`oj\={\i}sh\`u}) methods, defending conceptual autonomy even inside borrowed Western machinery.

Thirteen years later, neighboring Japan took the opposite institutional path by legislative decree. Following the 1868 Meiji Restoration, the government promulgated its sweeping 1872 Fundamental Code of Education (\textit{Gakusei}), formally abolishing Tokugawa \textit{wasan} from national classrooms in favor of Western written arithmetic (\textit{y\={o}san}) and modern engineering mathematics.\footnote{\label{fn:chapter-5:9}\textbf{Meiji \textit{Gakusei} Abolition of \textit{Wasan} (1872):} Japan's 1872 Fundamental Code of Education replaced traditional \textit{wasan} with Western written arithmetic (\textit{y\={o}san}), while retaining the \textit{soroban} abacus for elementary calculation. (\textit{Sasaki 1994})} As historian Chikara Sasaki has documented, centuries of native \textit{tenzan} algebra and \textit{sangaku} geometry vanished from public instruction within a generation, leaving only the wooden \textit{soroban} abacus as an indispensable practical calculating aid inside elementary schools.

\section{Ada Lovelace's Note G: The Boundary That Calmed a Century}
\label{sec:ch5-sec5}

It was Augusta Ada King, Countess of Lovelace, tutored in calculus and logic by Augustus De Morgan, who furnished the philosophical settlement that reassured the mathematical world for over a hundred years. Translating Menabrea's French memoir for \textit{Taylor's Scientific Memoirs} (1843), Lovelace appended seven monumental Notes nearly three times the length of the original essay, culminating in Note G's celebrated execution table for computing Bernoulli numbers.\footnote{\label{fn:chapter-5:10}\textbf{Lovelace's Note G (1843):} Published in \textit{Taylor's Scientific Memoirs}, Vol. 3 (1843), pp. 666--731 under ``A.A.L.''; presents the Bernoulli algorithm alongside Note G's origination boundary. (\textit{Lovelace 1843})}

Lovelace saw further into Babbage's machine than almost any contemporary, famously observing in Note A that the Analytical Engine ``weaves algebraical patterns just as the Jacquard-loom weaves flowers and leaves'' and could act upon music, symbols, or any domain governed by exact relations. Precisely because she understood the Engine's universality so vividly, however, she recognized the existential anxiety it provoked, and intervened in Note G to draw a crisp philosophical boundary. The Engine could execute any sequence of operations we know how to order, she argued, yet it had ``no pretensions whatever to originate anything'' and no power to anticipate new analytical truths.

By reserving creative origination strictly for the human mathematician while conceding mechanical execution to brass, Lovelace established a durable Victorian compact. Across the next century, as commercial desktop calculators such as Thomas de Colmar's Arithmometer, Dorr Felt's Comptometer, and the Monroe calculator filled observatories and insurance offices, mathematicians rested comfortably behind Note G's boundary, confident that mere machinery could never trespass upon genuine insight. It would take Alan Turing's landmark 1950 \textit{Mind} essay to directly challenge ``Lady Lovelace's Objection,'' arguing that complex rule-governed machines routinely surprise their creators with unforeseen deductions.\footnote{\label{fn:chapter-5:11}\textbf{Turing's Rebuttal (1950):} In ``Computing Machinery and Intelligence'' (\textit{Mind}, Vol. 59, 1950), Alan Turing countered ``Lady Lovelace's Objection'' by noting machines frequently astonish programmers. (\textit{Turing 1950})}

\begin{paperquote}
  \itshape ``Its province is to assist us in making available what we are already acquainted with.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Ada Lovelace, Note G, \textit{Taylor's Scientific Memoirs}, Vol. 3 (1843)
\end{paperquote}

\chapter[Shackles on the Inventor and the Decision Limit]{Shackles on the Inventor and the Decision Limit}
\label{sec:chapter-6}
\noindent\textit{\color{mutedink}Modern Foundations \& Mid-20th Century (1868--1966) --- Non-Euclidean intuition, Poincar\'e, the decision limit, Colossus secrecy, ENIAC, interval bounds, and early provers}\par\medskip

\begin{paperquote}
  \itshape ``On the contrary I see in logistic only shackles for the inventor.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Henri Poincar\'e, \textit{Science and Method}, Book II, Chapter V (``The Latest Efforts of the Logicians'') (1908)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-6.png}}}
  \caption[Logistic, the Decision Limit, and Mechanical Provers]{\textbf{\color{lapis}Plate VI --- Logistic, the Decision Limit, and Mechanical Provers.} \textit{Left: formal logistic colliding with the G\"odel--Turing undecidability boundary (1931--1936). Right: standardized WPA human-computer workflows (1938--1948) giving way to the 1956--1960 split between heuristic search and logical algorithms.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from Henri Poincar\'e, \textit{Science and Method} (1908); Alan M. Turing, ``On Computable Numbers'' (\textit{Proc. LMS}, 1936); David Alan Grier, \textit{When Computers Were Human} (2005); and Hao Wang, ``Toward Mechanical Mathematics'' (\textit{IBM Journal of R\&D}, 1960)  \textperiodcentered{}  Twentieth-century foundations \& early computing literature (1908--1960).\normalfont\color{paperink}}
  \label{fig:plate-6}
\end{figure}

\section{Poincar\'e Versus Couturat: Wings or Shackles? (1908)}
\label{sec:ch6-sec1}

At the dawn of the twentieth century, mathematicians attempted to rebuild their house from the bedrock up. Shaken by set-theoretic paradoxes such as Russell's Paradox, the ``logisticians'' (Giuseppe Peano, Bertrand Russell, Alfred North Whitehead, and French philosopher Louis Couturat) sought to translate all mathematical reasoning into a strictly formal symbolic language free of hidden geometric intuition.\footnote{\label{fn:chapter-6:1}\textbf{\textit{Principia Mathematica} (1910--1913):} Alfred North Whitehead and Bertrand Russell's three-volume monumental effort to derive classical mathematics from purely logical axioms, famously preparing 1 + 1 = 2 in Vol. I (Proposition 54.43) and completing cardinal addition in Vol. II (Proposition 110.643). (\textit{Whitehead \& Russell 1910--1913})} Inside Peano's \textit{Formulaire de Math\'ematiques} and Whitehead and Russell's towering three-volume \textit{Principia Mathematica} (1910--1913), where proving 1 + 1 = 2 required hundreds of pages of symbolic derivation, every inferential step was reduced to mechanical rules of substitution.

Louis Couturat enthusiastically boasted that symbolic logistic lent mathematical invention ``stilts and wings.'' In \textit{Science and Method} (1908), France's foremost mathematician Henri Poincar\'e answered with stinging sarcasm: ``How is that, ten years of wings and not to have flown!''\footnote{\label{fn:chapter-6:2}\textbf{Poincar\'e, \textit{Science and Method} (1908):} Book II, Chapter V (``The Latest Efforts of the Logicians'') attacks Louis Couturat and Peano's \textit{Formulaire} for privileging sterile formal verification over intuitive invention. (\textit{Poincar\'e 1908})} Poincar\'e did not dispute that Peano's notation could audit a deduction once a theorem had been discovered. His anxiety was psychological and creative: genuine mathematical invention, Poincar\'e argued in his famous essay on mathematical discovery, relies on subconscious aesthetic selection, analogy, and intuitive leaps across large structures. Pulverizing arguments into microscopic mechanical rules stripped away the very gestalt perception that enabled discovery, turning logistic into ``shackles'' upon the inventor.

\section{Purging the Diagram, Non-Constructive ``Theology,'' and the Decision Limit}
\label{sec:ch6-sec2}

The road to formal logic began with an unexpected purge of mathematics' oldest companion: spatial intuition and the geometric diagram. Earlier in the nineteenth century, non-Euclidean geometries (developed by Gauss, Lobachevsky, and Bolyai, and proven consistent inside Euclidean models by Eugenio Beltrami in 1868) had shaken Kantian certainty that human spatial imagination reflected a single necessary world, while Karl Weierstrass's 1872 continuous, nowhere-differentiable curve (first published by Paul du Bois-Reymond in 1875) revealed that continuous functions could defeat geometric smoothness altogether. Answering that crisis, Moritz Pasch demonstrated in \textit{Vorlesungen \"uber neuere Geometrie} (1882) that Euclid's proofs quietly leaned on unstated spatial assumptions borrowed from drawn figures, concerning line order and ``betweenness'' (now known as Pasch's Axiom). Seventeen years later, in \textit{Grundlagen der Geometrie} (1899), David Hilbert rebuilt Euclidean geometry from scratch as an explicit formal axiomatic system stripped of visual appeal.\footnote{\label{fn:chapter-6:3}\textbf{Beltrami (1868), Weierstrass (1872), Pasch (1882) \& Hilbert (1899):} Eugenio Beltrami (\textit{Saggio di interpretazione della geometria non-euclidea}, 1868) modeled hyperbolic geometry inside Euclidean space; Paul du Bois-Reymond (1875) published Karl Weierstrass's 1872 nowhere-differentiable curve; Moritz Pasch (1882) and David Hilbert (\textit{Grundlagen}, 1899; Blumenthal's ``tables, chairs, and beer mugs'') detached geometry from visual intuition. (\textit{Beltrami 1868; du Bois-Reymond 1875; Pasch 1882; Hilbert 1899})}

As biographer Otto Blumenthal famously recalled in Hilbert's \textit{Collected Papers}, Hilbert insisted that rigorous geometric deduction must work identically if one replaced ``points, lines, and planes'' with ``tables, chairs, and beer mugs'' (\textit{Tische, St\"uhle, Bierseidel}). Banishing the sand-tray picture closed intuitive loopholes, yet quietly transformed geometry into syntactic manipulation over uninterpreted signs, forging the exact formal architecture that electronic proof checkers would one day execute.

Poincar\'e's skepticism equally echoed a fierce finitist revolt against non-constructive infinite sets and existence proofs. Attacking Georg Cantor's transfinite set theory at the 1886 Berlin Naturforscher-Versammlung, Leopold Kronecker reportedly declared (as Heinrich Weber recorded in 1893): \textit{``Die ganzen Zahlen hat der liebe Gott gemacht, alles andere ist Menschenwerk''} (``God made the integers, all else is the work of man''). Two years later, when young David Hilbert proved his Basis Theorem in 1888 without providing any finite procedure to construct the invariant generators, algebraist Paul Gordan famously protested: \textit{``Das ist nicht Mathematik. Das ist Theologie''} (``That is not mathematics. That is theology'').\footnote{\label{fn:chapter-6:4}\textbf{Kronecker (1886), Gordan (1888) \& Brouwer (1913):} Heinrich Weber (1893) preserved Leopold Kronecker's 1886 dictum (``God made the integers...''); Paul Gordan called Hilbert's non-constructive 1888 proof ``theology''; L. E. J. Brouwer's ``Intuitionism and Formalism'' (1913) insisted mathematical truth requires mental construction. (\textit{Weber 1893; Hilbert 1890; Brouwer 1913})} In the 1910s and 1920s, Dutch topologist L. E. J. Brouwer sharpened that revolt into \textit{intuitionism}, insisting that mathematical truth meant constructive mental execution rather than manipulation of non-constructive existence proofs on paper.

Seeking an unshakable proof of consistency for classical mathematics against Brouwer's intuitionist challenges, Hilbert treated formal derivations themselves as finite strings of symbols governed by pure combinatorics. In 1928, Hilbert and Wilhelm Ackermann crystallized this vision in \textit{Grundz\"uge der theoretischen Logik} by posing the \textit{Entscheidungsproblem} (Decision Problem): could one design a finite, purely mechanical procedure capable of deciding, in principle, the validity of any statement in first-order predicate logic?\footnote{\label{fn:chapter-6:5}\textbf{The \textit{Entscheidungsproblem} (1928):} Formulated by David Hilbert and Wilhelm Ackermann in \textit{Grundz\"uge der theoretischen Logik} (1928), asking for an effective algorithm to decide first-order logical validity. (\textit{Hilbert \& Ackermann 1928})}

On September 8, 1930, addressing the Society of German Scientists and Physicians in his native K\"onigsberg, Hilbert delivered a ringing radio manifesto rejecting scientific defeatism: \textit{``Wir m\"ussen wissen, wir werden wissen''} (``We must know, we will know''). Yet in one of intellectual history's sharpest ironies, twenty-four-year-old Kurt G\"odel had quietly spoken at a roundtable in the exact same city just one day earlier, on September 7, announcing the core insight of his First Incompleteness Theorem (published 1931): any sufficiently expressive, consistent axiomatic system contains arithmetic truths it can never prove.\footnote{\label{fn:chapter-6:6}\textbf{G\"odel at K\"onigsberg (1930/1931):} Kurt G\"odel announced incompleteness on September 7, 1930 in K\"onigsberg, one day before Hilbert's optimistic radio address, and published his full proof in 1931. (\textit{G\"odel 1931})}

Five years later, Alonzo Church (via lambda calculus) and twenty-three-year-old Alan Turing delivered the final blow to Hilbert's mechanical decision dream. In his 1936 paper ``On Computable Numbers, with an Application to the Entscheidungsproblem,'' Turing defined an idealized human clerk reduced to reading and writing symbols on an infinite paper tape (the universal Turing machine) and proved that no general mechanical algorithm can even decide whether an arbitrary machine will ever halt.\footnote{\label{fn:chapter-6:7}\textbf{Turing on Computable Numbers (1936):} Published in \textit{Proceedings of the London Mathematical Society}, Series 2, Vol. 42 (1936--1937), pp. 230--265, resolving the \textit{Entscheidungsproblem} negatively via universal machines. (\textit{Turing 1936})} Trying to secure total mechanical certainty forced mathematicians to invent modern theoretical computer science, while simultaneously demonstrating that formal deduction hits immovable bounds.

\section{Intuition Without Proof Machinery: Ramanujan and Hardy at Cambridge (1913--1920)}
\label{sec:ch6-sec3}

The clash between formal proof machinery and raw mathematical discovery was not merely an internal European dispute among G\"ottingen axiomaticians and Paris intuitionists. In January 1913, Srinivasa Ramanujan, a self-taught shipping clerk in Madras working largely on a chalk slate with G. S. Carr's terse 1880 synopsis, mailed G. H. Hardy pages of astonishing modular and continued-fraction identities stripped of modern European proofs. Across his private notebooks, Ramanujan had recorded nearly four thousand results through intense pattern recognition and formal symbolic manipulation, bypassing epsilon-delta function theory altogether.\footnote{\label{fn:chapter-6:8}\textbf{Ramanujan's Notebooks \& Hardy (1940):} In \textit{Ramanujan: Twelve Lectures} (Cambridge University Press, 1940), G. H. Hardy notes Ramanujan's notebooks contained ``practically no proofs at all'' and wrestles with imposing Cambridge rigor without crushing his intuitive originality. (\textit{Hardy 1940})}

When Ramanujan arrived at Trinity College, Cambridge in April 1914, Hardy faced a revealing methodological dilemma directly echoing Poincar\'e's anxiety over formal ``shackles.'' Without European rigor, Ramanujan occasionally made subtle errors on divergent series or boundary conditions; yet Hardy worried openly in his 1940 lectures \textit{Ramanujan} that drilling a self-taught scholar rigidly through canonical proof rules could extinguish his extraordinary intuitive vision. Long before statistical AI conjecture engines triggered similar fears in the 2020s, Ramanujan's notebooks forced twentieth-century mathematics to ask how much deductive apparatus discovery can endure without breaking.

\section{Analog Integrators, Number Sieves, Human Computers, Colossus, and ENIAC (1931--1949)}
\label{sec:ch6-sec4}

Before electronic digital computers dominated mid-century science, mathematics outsourced calculation along several distinct mechanical paths: continuous physical analogy, specialized number-theoretic sieves, and disciplined human clerical labor. Descending from Lord Kelvin's nineteenth-century harmonic tide predictors and Maurice d'Ocagne's graphical nomograms, MIT engineer Vannevar Bush unveiled his mechanical Differential Analyzer in 1931, a sprawling room of rotating shafts, torque amplifiers, and wheel-and-disk integrators that solved nonlinear differential equations continuously by physical motion.\footnote{\label{fn:chapter-6:9}\textbf{Bush's Differential Analyzer (1931) \& Lehmer's Sieve (1932):} Vannevar Bush (\textit{Journal of the Franklin Institute} 212(4), Oct. 1931) solved ODEs via wheel-and-disk integration, while Derrick Henry Lehmer's 1932 photoelectric number sieve mechanized prime factoring and congruences with punched gears and light. (\textit{Bush 1931})} A year later, American number theorist Derrick Henry Lehmer demonstrated that even pure arithmetic could be mechanized physically, unveiling a 1932 photoelectric number sieve whose rotating gears punched with prime periods halted automatically whenever an aligned beam of light tripped a photocell on a factoring or Diophantine solution. Pure analysts often eyed analog integrators and bespoke hardware warily as mechanical expedients rather than exact symbolic derivation.

Meanwhile, the word ``computer'' still denoted an institutionalized human machine. During the Great Depression and World War II, mathematician Gertrude Blanch served as technical director of New York's Works Progress Administration (WPA) Mathematical Tables Project (1938--1948), supervising up to 450 unemployed men and women at peak wartime capacity.\footnote{\label{fn:chapter-6:10}\textbf{Gertrude Blanch \& the WPA Project:} Operated in New York from 1938 to 1948 under Blanch's technical leadership before merging into the National Bureau of Standards; chronicled in David Alan Grier (2005). (\textit{Grier 2005})} Working in vast rooms equipped only with pencils, worksheets, and mechanical desk calculators, Blanch designed standardized finite-difference workflows and self-correcting checksums so workers with modest schooling could reliably produce high-precision Bessel, exponential, and sine tables.

As historian David Alan Grier chronicles in \textit{When Computers Were Human} (2005), wartime mobilization expanded that model at the U.S. Army's Ballistic Research Laboratory and the University of Pennsylvania's Moore School, where dozens of college-trained women worked as human ``computers'' calculating artillery firing tables. When ENIAC arrived in 1945--1946 to automate those trajectories, six women recruited from the human-computing corps (Kathleen McNulty, Jean Jennings Bartik, Betty Snyder Holberton, Marlyn Wescoff Meltzer, Frances Bilas Spence, and Ruth Lichterman Teitelbaum) translated differential equations into plugboard wiring and switches.\footnote{\label{fn:chapter-6:11}\textbf{ENIAC's Six Programmers (1945--1946):} Kathleen McNulty, Jean Jennings Bartik, Betty Snyder Holberton, Marlyn Wescoff Meltzer, Frances Bilas Spence, and Ruth Lichterman Teitelbaum transitioned from wartime human computing to programming ENIAC. (\textit{Light 1999; Grier 2005})} As historian Jennifer S. Light has shown, early computer builders initially treated programming as low-status ``clerical'' women's work inherited from human-computing rooms while reserving hardware engineering for men, a gendered division of credit that migrated seamlessly from paper desks to vacuum tubes.

At the very same wartime moment in Britain, Bletchley Park demonstrated how institutional secrecy could sever computational breakthroughs from public mathematical debate altogether. In 1943--1944, Post Office telephone engineer Tommy Flowers built the Colossus vacuum-tube computers (Mark 1 arriving by early 1944, Mark 2 on June 1, 1944) to attack the German Lorenz cipher for Max Newman's unit, proving electronic digital computation worked at scale even before ENIAC.\footnote{\label{fn:chapter-6:12}\textbf{Colossus \& Wartime Secrecy (1943--1975):} Engineered by Tommy Flowers at Dollis Hill for Max Newman's Bletchley Park unit against the Lorenz cipher, Colossus was destroyed and classified after World War II until declassification began in the mid-1970s. (\textit{Copeland 2006})} Yet postwar dismantling orders and strict classification under the Official Secrets Act kept Colossus hidden from scientific literature until the mid-1970s, introducing an enduring tension between state or proprietary secrecy and mathematics' tradition of open verification. Once open postwar electronic machines took over scientific calculation, John von Neumann and Stanis{\l}aw Ulam introduced a bold departure from deterministic deduction: in 1949, Nicholas Metropolis and Ulam published ``The Monte Carlo Method,'' harnessing pseudorandom sampling to estimate high-dimensional integrals and particle transport.\footnote{\label{fn:chapter-6:13}\textbf{The Monte Carlo Method (1949):} Nicholas Metropolis \& Stanis{\l}aw Ulam (1949) formalized statistical random-sampling computation pioneered with John von Neumann on ENIAC. (\textit{Metropolis \& Ulam 1949})}

\section{Floating-Point Drift, Condition Numbers, Chaos, and Interval Bounds (1947--1966)}
\label{sec:ch6-sec5}

Replacing human computers with high-speed electronic arithmetic immediately exposed a different epistemic hazard: not whether a discrete logical proof held, but whether continuous physical reality could be trusted to finite-precision machines. Because digital registers truncate real numbers at every operation, critics initially feared rounding errors across millions of steps would render large matrix inversions meaningless. Analyzing that threat in 1947--1948, John von Neumann and Herman Goldstine bounded linear-system errors, while Alan Turing introduced the \textit{condition number} in ``Rounding-off Errors in Matrix Processes'' (1948) to diagnose ill-conditioned systems where microscopic rounding noise explodes into macroscopic distortion.\footnote{\label{fn:chapter-6:14}\textbf{Turing on Matrix Rounding (1948):} Alan Turing's ``Rounding-off Errors in Matrix Processes'' (1948) introduced matrix condition numbers to measure sensitivity to finite-precision floating-point noise. (\textit{Turing 1948})} Working on the Pilot ACE, James H. Wilkinson later systematized \textit{backward error analysis} in \textit{Rounding Errors in Algebraic Processes} (1963), reframing a floating-point answer not as a flawed guess at the exact problem, but as the exact solution to a slightly perturbed input.\footnote{\label{fn:chapter-6:15}\textbf{Wilkinson's Backward Error Analysis (1963):} James H. Wilkinson's \textit{Rounding Errors in Algebraic Processes} (1963) transformed numerical stability analysis by bounding perturbations in the input problem. (\textit{Wilkinson 1963})}

Yet the very year Wilkinson's book appeared, MIT meteorologist Edward N. Lorenz demonstrated that even well-behaved differential equations could betray finite precision in startling ways. In ``Deterministic Nonperiodic Flow'' (1963), recounting an atmospheric model run on a Royal McBee LGP-30 computer, Lorenz restarted a simulation by typing a three-decimal printout (0.506) rather than the machine's internal six-decimal value (0.506127).\footnote{\label{fn:chapter-6:16}\textbf{Lorenz's Chaos Truncation (1963):} Edward N. Lorenz (``Deterministic Nonperiodic Flow,'' 1963) showed that entering 0.506 instead of 0.506127 caused simulated atmospheric trajectories to diverge completely. (\textit{Lorenz 1963})} That tiny rounding truncation caused the computed weather trajectory to diverge exponentially from the original run until the two shared no resemblance. Sensitive dependence on initial conditions (deterministic chaos) revealed a permanent gulf between idealized continuous mathematics and naive floating-point runs. Within three years, however, Ramon E. Moore's \textit{Interval Analysis} (1966) forged a rigorous counter-tool: instead of calculating with single truncated numbers, interval arithmetic tracked guaranteed upper and lower enclosures using directed rounding, laying the groundwork for later computer-assisted existence proofs of chaotic attractors.\footnote{\label{fn:chapter-6:17}\textbf{Moore's \textit{Interval Analysis} (1966):} Ramon E. Moore (\textit{Interval Analysis}, Prentice-Hall, 1966) formalized validated bounding-interval arithmetic to turn floating-point hardware errors into provable enclosures. (\textit{Moore 1966})}

\section{Heuristic Guesswork Versus Logical Elegance (1956--1960)}
\label{sec:ch6-sec6}

As stored-program computers moved from artillery and numerical simulations into symbolic logic during the 1950s, a revealing rift split early researchers over how machines should prove theorems. In the summer of 1954, logician Martin Davis wrote a program for the IAS computer at the Institute for Advanced Study in Princeton implementing Moj\.zesz Presburger's decision algorithm for addition, proving simple elementary theorems such as that the sum of two even numbers is even. Two years later, at the landmark 1956 Dartmouth AI workshop, Allen Newell, J. C. Shaw, and Herbert Simon unveiled the Logic Theorist, an early AI program running on the RAND Corporation's JOHNNIAC that successfully proved 38 of the first 52 propositional theorems of Whitehead and Russell's \textit{Principia Mathematica}, even finding a shorter proof for Theorem 2.85 than the authors themselves had printed.\footnote{\label{fn:chapter-6:18}\textbf{Newell, Shaw, \& Simon (1957):} ``Empirical Explorations of the Logic Theory Machine: A Case Study in Heuristic,'' \textit{Proceedings of the Western Joint Computer Conference} (Feb. 1957), pp. 218--230. (\textit{Newell, Shaw \& Simon 1957})}

Newell, Shaw, and Simon celebrated the Logic Theorist as a triumph of ``heuristic'' cognitive simulation, programming the computer to imitate messy human rules of thumb, working backward from goals rather than exhaustively searching. Mathematical logician Hao Wang, however, was deeply unimpressed. In his landmark 1960 \textit{IBM Journal of Research and Development} paper ``Toward Mechanical Mathematics,'' Wang wrote a clean, purely algorithmic sequent-calculus program on an IBM 704 that proved over 350 propositional and predicate theorems from \textit{Principia Mathematica} in just a few minutes.\footnote{\label{fn:chapter-6:19}\textbf{Hao Wang (1960):} Hao Wang, ``Toward Mechanical Mathematics,'' \textit{IBM Journal of Research and Development} 4(1), Jan. 1960, pp. 2--22; proved >350 \textit{Principia} logic theorems cleanly on an IBM 704. (\textit{Wang 1960})} Wang scolded the heuristic school with biting wit: imitating confused human guesswork inside a computer wasted the very mathematical structure (cut-elimination and systematic formal logic) that gave machines their strength.

\begin{paperquote}
  \itshape ``There is no need to kill a chicken with a butcher's knife. Yet the net impression is that Newell-Shaw-Simon failed even to kill the chicken with their butcher's knife.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Hao Wang, ``Toward Mechanical Mathematics,'' \textit{IBM Journal of Research and Development} (1960)
\end{paperquote}

\section{The G\"odel--Lucas--Penrose Debate: Mind Beyond the Algorithm (1951--1989)}
\label{sec:ch6-sec7}

Even as Newell, Simon, and Wang built the first symbolic provers, logicians and philosophers turned G\"odel's incompleteness theorem directly against the claim that human mathematical thinking could ever be captured by a Turing machine. In his 1951 Josiah Willard Gibbs Lecture to the American Mathematical Society (published posthumously in 1995), Kurt G\"odel drew a sharp disjunction from his theorems: either the human mathematical mind ``infinitely surpasses the powers of any finite machine,'' \textit{or} there exist mathematical questions (specifically Diophantine problems) that remain absolutely undecidable for human reason.\footnote{\label{fn:chapter-6:20}\textbf{G\"odel's Gibbs Lecture (1951):} ``Some Basic Theorems on the Foundations of Mathematics and Their Implications'' (delivered Dec. 26, 1951; \textit{Collected Works}, Vol. III, 1995, pp. 304--323) formulated the mind-or-undecidable-Diophantine disjunction. (\textit{G\"odel 1951 / 1995})}

Ten years later, Oxford philosopher J. R. Lucas pressed G\"odel's first alternative into a famous anti-mechanist argument, ``Minds, Machines and G\"odel'' (\textit{Philosophy}, 1961).\footnote{\label{fn:chapter-6:21}\textbf{J. R. Lucas (1961):} J. R. Lucas, ``Minds, Machines and G\"odel,'' \textit{Philosophy} 36(137), April 1961, pp. 112--127 (DOI: 10.1017/S0031819100057983), argued minds outperform any formal machine via its G\"odel sentence. (\textit{Lucas 1961})} For any formal machine offered as a complete model of human arithmetic, Lucas claimed, a mathematician can stand outside the system, construct its G\"odel sentence, and see that it is true while the machine remains unable to prove it. Mathematical physicist Roger Penrose later revived and broadened that thesis in \textit{The Emperor's New Mind} (1989), arguing that genuine mathematical ``seeing'' draws on non-algorithmic insight beyond mechanical rules.\footnote{\label{fn:chapter-6:22}\textbf{Roger Penrose (1989):} Roger Penrose, \textit{The Emperor's New Mind} (Oxford University Press, 1989), revived the G\"odelian argument for non-algorithmic mathematical understanding. (\textit{Penrose 1989})}

Mechanist logicians replied forcefully that Lucas and Penrose silently assumed human mathematicians know themselves to be strictly consistent, a self-guarantee no consistent reasoner can formally establish without circularity. The impasse left automated reasoning with an enduring philosophical riddle, poised right between Wang's clean sequents and human intuition: whether machine deduction merely outpaces our patience, or stops short of what mathematical seeing requires.

\chapter[The Crisis of Surveyability]{The Crisis of Surveyability}
\label{sec:chapter-7}
\noindent\textit{\color{mutedink}1970s--1980s --- Mainframes, the Four Color Theorem, human mega-proofs, and truth without comprehension}\par\medskip

\begin{paperquote}
  \itshape ``We are still far from having a good proof of the Four Color Theorem. I do not find it easy to say what we learned from all that.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Paul R. Halmos, ``Paul Halmos: Maverick Mathologist,'' interview by Donald J. Albers, \textit{Two-Year College Mathematics Journal} 13(4) (1982)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-7.png}}}
  \caption[Planar Discharging Graph and Mainframe Reducibility Verification]{\textbf{\color{lapis}Plate VII --- Planar Discharging Graph and Mainframe Reducibility Verification.} \textit{Schematic planar triangulation in four chromatic classes alongside a stylized IBM punched verification card representing the Appel--Haken discharging procedure.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from Kenneth Appel, Wolfgang Haken, \& John Koch, ``Every Planar Map Is Four Colorable,'' \textit{Illinois Journal of Mathematics} 21(3) (1977), pp. 429--567  \textperiodcentered{}  Historical computation model: University of Illinois Urbana-Champaign IBM System/360-75 verification record (1976).\normalfont\color{paperink}}
  \label{fig:plate-7}
\end{figure}

\section{A Century of False Proofs: From Guthrie to Heesch}
\label{sec:ch7-sec1}

Few unsolved problems in mathematics looked simpler, or proved more treacherous, than the Four Color Conjecture. Posed in October 1852 by South African-born student Francis Guthrie while coloring a map of the counties of England and relayed to London mathematician Augustus De Morgan, the claim held that four colors suffice to shade any map drawn on a plane or sphere so that no two regions sharing a border share a color. In 1879, English barrister and mathematician Alfred Bray Kempe published an ingenious, widely acclaimed proof using ``Kempe chains,'' only for Percy John Heawood to expose a fatal flaw eleven years later in 1890, demonstrating that simultaneous chain-recolorings could entangle and defeat Kempe's rule.\footnote{\label{fn:chapter-7:1}\textbf{Kempe (1879) \& Heawood (1890):} Alfred Kempe's celebrated 1879 proof of the Four Color Conjecture stood for eleven years until Percy Heawood (1890) found an error in simultaneous Kempe-chain switching. (\textit{Heawood 1890})}

Across the twentieth century, mathematicians steadily refined two complementary strategies: constructing an \textit{unavoidable set} of local vertex configurations (at least one of which must appear in any minimal counterexample) and proving each configuration \textit{reducible} (showing it could always be shrunk to a smaller map). In the 1960s, German mathematician Heinrich Heesch formalized the crucial ``discharging'' technique (treating planar faces and vertices as holding positive or negative electrical ``charge'' and redistributing it), while warning that the resulting unavoidable set would contain thousands of configurations far beyond pencil-and-paper checking. Heesch sought supercomputer time in Germany and at Brookhaven National Laboratory, but funding and algorithmic limitations stalled his search short of completion.

\section{1,200 Hours on the IBM 360: Appel, Haken, and Koch (1976--1977)}
\label{sec:ch7-sec2}

Taking up Heesch's discharging framework at the University of Illinois Urbana-Champaign, Kenneth Appel and Wolfgang Haken, joined by graduate student John Koch, engaged in an iterative dialogue with the university's computing center that blurred the line between human design and machine execution.\footnote{\label{fn:chapter-7:2}\textbf{Appel \& Haken (1977):} Published as ``Every planar map is four colorable, Part I: Discharging'' (pp. 429--490) and ``Part II: Reducibility'' with John Koch (pp. 491--567), \textit{Illinois Journal of Mathematics} 21 (1977). (\textit{Appel \& Haken 1977})} Rather than handing a frozen mathematical list to programmers at the end, Appel and Haken modified their discharging rules in direct response to computer feedback whenever a particular configuration resisted fast reducibility testing.

By June 1976, after testing and pruning thousands of subgraphs across roughly 1,200 hours of spare nighttime execution on an IBM System/360-75 (alongside IBM System/370-158 and 370-168 mainframes), they isolated an unavoidable set of 1,936 configurations (trimmed to 1,482 before formal publication in two massive 1977 papers in the \textit{Illinois Journal of Mathematics}) and verified by computer that every single one was reducible.\footnote{\label{fn:chapter-7:3}\textbf{1,200 Hours of CPU Time:} Executed across roughly six months in 1976 on the University of Illinois IBM System/360-75, producing more than 400 microfiche pages of configuration checks. (\textit{Appel \& Haken 1977; MacKenzie 2001})} When the Illinois mathematics department proudly added a metered mail stamp reading ``FOUR COLORS SUFFICE'' to outgoing envelopes, the discipline's jubilation was immediately shadowed by disquiet.

\section{Surveyability and Tymoczko's Epistemological Bombshell}
\label{sec:ch7-sec3}

For the first time in mathematical history, the proof of a celebrated classical theorem depended in an essential, non-eliminable way on a machine calculation far too vast for any human mind to re-enact by hand. Traditional mathematicians invoked philosopher Ludwig Wittgenstein's stern criterion in \textit{Remarks on the Foundations of Mathematics} (1956): a mathematical proof, Wittgenstein insisted, must be \textit{\"ubersichtlich}: surveyable, perspicuous, and graspable as a coherent structural whole by a human reader.\footnote{\label{fn:chapter-7:4}\textbf{Wittgenstein's Surveyability:} In \textit{Remarks on the Foundations of Mathematics} (1956, III-1), Wittgenstein argued: ``A mathematical proof must be perspicuous [\textit{\"ubersichtlich}]'' to distinguish deduction from experiment. (\textit{Wittgenstein 1956})} Without surveyability, how could mathematics separate deductive necessity from physical measurement?

In February 1979, philosopher Thomas Tymoczko sharpened that philosophical unease into a landmark bombshell in \textit{The Journal of Philosophy}, titled ``The Four-Color Problem and Its Philosophical Significance.''\footnote{\label{fn:chapter-7:5}\textbf{Tymoczko (1979):} Thomas Tymoczko, ``The Four-Color Problem and Its Philosophical Significance,'' \textit{The Journal of Philosophy} 76(2), Feb. 1979, pp. 57--83 (DOI: 10.2307/2025976). (\textit{Tymoczko 1979})} Tymoczko contended that by accepting Appel and Haken's argument as a genuine proof, mathematicians had quietly altered the very definition of mathematical truth, introducing \textit{empirical}, fallible evidence into what had always claimed to be an a priori deductive science. Accepting the Four Color Theorem meant trusting not merely axioms and human inference, but Fortran compilers, IBM silicon gates, operating-system schedulers, and the absence of transient hardware faults across 1,200 hours of execution.

\begin{paperquote}
  \itshape ``If we accept the 4CT as a theorem, we are committed to changing the sense of ``theorem,'' or, more to the point, to changing the sense of the underlying concept of ``proof.''''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Thomas Tymoczko, \textit{The Journal of Philosophy}, Vol. 76, No. 2 (1979)
\end{paperquote}

\section{Beijing, 1978: Wu Wenjun and the Mechanization of Geometry}
\label{sec:ch7-sec4}

Only a year after Appel and Haken published their planar-map verification in Illinois, an equally transformative assault on traditional geometric proof emerged from Beijing. Deeply engaged with classical Chinese algebraic treatises (\textit{Ji\v{u}zh\={a}ng Su\`ansh\`u} and Song--Yuan \textit{ti\={a}nyu\'ansh\`u} polynomial elimination from Chapter II), Chinese topologist Wu Wenjun (Wu Wen-ts\"un) realized that Descartes's coordinate translation could be paired with polynomial characteristic sets to automate Euclidean deduction completely. In his landmark 1978 \textit{Scientia Sinica} paper ``On the Decision Problem and the Mechanization of Theorem-Proving in Elementary Geometry,'' Wu bypassed the explosive computational complexity of Alfred Tarski's quantifier elimination and launched what he explicitly called ``mathematics mechanization.''\footnote{\label{fn:chapter-7:6}\textbf{Wu Wenjun's \textit{Mathematics Mechanization} (1978):} Wu Wen-ts\"un, ``On the Decision Problem and the Mechanization of Theorem-Proving in Elementary Geometry,'' \textit{Scientia Sinica} 21(2), 1978, pp. 159--172; drew on traditional Chinese polynomial elimination (\textit{ti\={a}nyu\'ansh\`u}) via characteristic sets. (\textit{Wu 1978})}

Developed further in Shang-Ching Chou's 1988 treatise \textit{Mechanical Geometry Theorem Proving}, Wu's method soon verified hundreds of intricate Euclidean theorems automatically, discovering overlooked non-degeneracy conditions in minutes.\footnote{\label{fn:chapter-7:7}\textbf{Chou Shang-Ching (1988):} Shang-Ching Chou, \textit{Mechanical Geometry Theorem Proving} (D. Reidel, 1988), proved hundreds of benchmark Euclidean geometry theorems using Wu's characteristic-set method. (\textit{Chou 1988})} Yet like Appel and Haken's discharging runs, algebraic elimination triggered genuine methodological unease among classical geometers: turning visual ruler-and-compass elegance into dense polynomial remainder chains proved statements rigorously while offering little humanly memorable geometric insight.

\section{Human Mega-Proofs, Serre's Skepticism, and Truth Without Illumination}
\label{sec:ch7-sec5}

Philosopher-mathematicians such as Edward R. Swart quickly countered in 1980 that human mathematics had \textit{already} broken individual surveyability without a single line of computer code.\footnote{\label{fn:chapter-7:8}\textbf{Swart's Defense (1980):} Edward R. Swart, ``The Philosophical Implications of the Four-Color Problem,'' \textit{American Mathematical Monthly} 87(9), 1980, argued computer checks and long human proofs share epistemic fallibility. (\textit{Swart 1980})} Swart pointed to the monumental Classification of Finite Simple Groups (CFSG), declared largely complete around 1981--1983 across roughly 10,000 to 15,000 journal pages scattered through hundreds of papers by over a hundred authors. Yet the CFSG soon revealed that purely human scale carried its own fragility: Fields Medalist Jean-Pierre Serre famously expressed skepticism toward treating the classification as securely settled while no single person could survey the whole proof and a critical piece (the quasithin case) remained unpublished for more than two decades until Michael Aschbacher and Stephen D. Smith released a two-volume, roughly 1,200-page proof in 2004.\footnote{\label{fn:chapter-7:9}\textbf{CFSG \& Serre's Skepticism (2004):} Michael Aschbacher (``The Status of the Classification of the Finite Simple Groups,'' 2004) recounts Jean-Pierre Serre's doubts over the \textasciitilde{}15,000-page proof prior to Aschbacher \& Smith's 2004 quasithin volumes. (\textit{Aschbacher 2004})}

Even so, many working pure mathematicians felt an aesthetic wound from Appel and Haken's mainframe output that comparisons to group theory could not heal. Speaking to interviewer Donald J. Albers in 1982, Paul Halmos lamented that the 400-plus microfiche pages of IBM output felt less like an explanation than a ``computer oracle'': mathematicians now knew four colors sufficed, yet remained in the dark about \textit{why} planar maps refused to require five.\footnote{\label{fn:chapter-7:10}\textbf{Halmos on Understanding:} Interviewed in 1982 (reprinted in Albers \& Alexanderson, \textit{Mathematical People}, 1985), Halmos expressed ``an article of faith'' that a conceptual human proof would someday be found. (\textit{Albers \& Alexanderson 1985})} Even after Neil Robertson, Daniel Sanders, Paul Seymour, and Robin Thomas dramatically cleaned up the proof in 1996 (published in full in 1997, cutting the unavoidable set down to 633 configurations and fixing minor bugs in Appel and Haken's original discharging details), the theorem still required computer verification of all 633 reducible configurations.\footnote{\label{fn:chapter-7:11}\textbf{Robertson, Sanders, Seymour, Thomas (1997):} Simplified Appel--Haken's discharging procedure to 633 configurations in \textit{Journal of Combinatorial Theory, Series B} 70(1), still requiring computer verification for reducibility. (\textit{Robertson et al. 1997})} Together, the Four Color Theorem, Wu's algebraic eliminations, and the CFSG permanently pried apart two ideals mathematicians had long assumed were identical: certainty that a theorem is true, and single-mind surveyability of its mechanism.

\chapter[The ``Death of Proof'' Wars]{The ``Death of Proof'' Wars}
\label{sec:chapter-8}
\noindent\textit{\color{mutedink}1980s--1990s --- New Math backlash, calculator wars, computer algebra, probabilistic proofs, and rigor vs. understanding}\par\medskip

\begin{paperquote}
  \itshape ``Mathematics is not a deductive science---that's a clich\'e. When you try to prove a theorem, you don't just list the hypotheses, and then start to reason. What you do is trial and error, experimentation, guesswork.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Paul R. Halmos, \textit{I Want to Be a Mathematician: An Automathography} (1985)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-8.png}}}
  \caption[The Mandelbrot Set in the Complex Plane ($z \mapsto z^{2} + c$)]{\textbf{\color{lapis}Plate VIII --- The Mandelbrot Set in the Complex Plane ($z \mapsto z^{2} + c$).} \textit{Points c in the complex plane (Re[c] $\in$ [$-$2, 1], Im[c] $\in$ [$-$1, 1]) whose orbits under $z_{n+1} = z_{n}^{2} + c$ remain bounded.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Mathematical plot by Connelly (Wikimedia Commons, File:Mandelset\_hires.png, Public Domain); visualizes the iterative boundary studied in Benoit B. Mandelbrot, \textit{The Fractal Geometry of Nature} (W. H. Freeman, 1982)  \textperiodcentered{}  Computational complex dynamics (1980--present); rendered via escape-time iteration in the complex plane.\normalfont\color{paperink}}
  \label{fig:plate-8}
\end{figure}

\section{From the New Math Backlash to the Calculator Wars (1971--1986)}
\label{sec:ch8-sec1}

Before electronic calculators sparked street protests in the 1980s, mathematics education endured an inverted panic over hyper-formalism. During the 1960s, inspired by the French Bourbaki collective's ultra-axiomatic \textit{\'El\'ements de math\'ematique}, ``New Math'' reforms flooded primary and secondary classrooms with set theory, modular bases, and formal axioms. In 1971, Fields Medalist Ren\'e Thom warned in \textit{American Scientist} that sacrificing intuitive meaning to Bourbaki-style formal rigor was a pedagogical and philosophical error; two years later, mathematician Morris Kline published \textit{Why Johnny Can't Add: The Failure of the New Math} (1973), charging that premature formal abstraction alienated students from calculation and physical insight alike.\footnote{\label{fn:chapter-8:1}\textbf{Thom (1971) \& Kline (1973) on New Math:} Ren\'e Thom (```Modern' Mathematics: An Educational and Philosophic Error?'', \textit{American Scientist} 59(6), 1971) and Morris Kline (\textit{Why Johnny Can't Add}, 1973) attacked Bourbaki-inspired formalism in schools. (\textit{Thom 1971; Kline 1973})}

As New Math receded, an even swifter hardware disruption extinguished a three-century-old mathematical habit. Introduced in 1972 at \$395, Hewlett-Packard's pocket-sized HP-35 scientific calculator compressed logarithms, trigonometry, and exponential functions onto a glowing red LED readout, driving traditional slide-rule makers (including dominant U.S. manufacturer Keuffel \& Esser, which halted production in 1975--1976) into abrupt extinction.\footnote{\label{fn:chapter-8:2}\textbf{HP-35 \& Slide-Rule Extinction (1972--1976):} Following the 1972 HP-35 scientific calculator, Keuffel \& Esser ceased U.S. slide-rule manufacture in 1975--1976; Cliff Stoll (``When Slide Rules Ruled,'' \textit{Scientific American} 294(5), May 2006, pp. 80--87) highlights how analog scales demanded mental order-of-magnitude estimation before reading digits. (\textit{Stoll 2006})} As physicist Cliff Stoll later observed in \textit{Scientific American}, seasoned engineers mourned more than a nostalgic craft: because an engraved slide rule returned only significant digits without marking a decimal point, every user had to estimate the power of ten mentally before reading a result. Floating-point pocket readouts eliminated that chore, and with it an effortless intuitive guard against gross errors of scale.

Traditionalist educators soon generalized that unease into an all-out classroom revolt, reviving William Oughtred's seventeenth-century fear verbatim: placing push-button shortcuts into young hands before arithmetic mastery would rot foundational number sense. The controversy ignited in 1980 when the National Council of Teachers of Mathematics (NCTM) published \textit{An Agenda for Action}, urging in Recommendation 3 that ``Mathematics programs should take full advantage of the power of calculators and computers at all grade levels.''\footnote{\label{fn:chapter-8:3}\textbf{NCTM, \textit{An Agenda for Action} (1980):} Recommendation 3 urged schools to ``take full advantage of the power of calculators and computers at all grade levels,'' shifting emphasis from manual calculation drill. (\textit{NCTM 1980})} Six years later, Oklahoma textbook publisher John Saxon led an impassioned picket line outside the April 1986 NCTM Annual Meeting in Washington, D.C. Carrying placards declaring ``The Button's Nothin' 'Til the Brain's Trained,'' Saxon argued weeks later in \textit{The Wall Street Journal} that premature electronic calculators were actively manufacturing mathematical illiteracy.\footnote{\label{fn:chapter-8:4}\textbf{John Saxon \& the 1986 Protest:} In April 1986, textbook publisher John Saxon picketed the NCTM Annual Meeting in Washington, D.C. and argued in \textit{The Wall Street Journal} (May 1986) against classroom calculators. (\textit{NCTM 1980; Saxon 1986})}

\section{Desktop Symbolic Engines, Numerical Simulation, and Fractals}
\label{sec:ch8-sec2}

Inside university departments, computing meanwhile escaped the basement mainframe and colonized the researcher's desktop. Symbolic engines such as MACSYMA, Waterloo's Maple, and Stephen Wolfram's Mathematica (launched in 1988) compressed pages of polynomial factoring, indefinite integration, and matrix algebra into single keystrokes. Extending the mid-century Monte Carlo and finite-difference tradition pioneered by von Neumann and Ulam into desktop graphics, Benoit Mandelbrot's \textit{The Fractal Geometry of Nature} (1982) turned simple complex iterations (\textit{z} $\mapsto$ \textit{z}$^{2}$ + \textit{c}) into infinitely intricate boundaries on raster displays, unveiling geometric phenomena that purely analytic techniques had failed to anticipate.\footnote{\label{fn:chapter-8:5}\textbf{Mandelbrot's Fractals (1982):} \textit{The Fractal Geometry of Nature} galvanized computer graphics exploration of self-similar boundaries and complex dynamics. (\textit{Mandelbrot 1982})} Even earlier, in August 1975 at Los Alamos, physicist Mitchell Feigenbaum had iterated the logistic map on a slow HP-65 programmable pocket calculator and stumbled upon universal period-doubling scaling constants (published in \textit{Journal of Statistical Physics} in 1978), an empirical discovery whose rigorous mathematical proof arrived only in 1982 when Oscar E. Lanford III converted Ramon Moore's interval arithmetic into a computer-assisted proof of the Feigenbaum conjectures.\footnote{\label{fn:chapter-8:6}\textbf{Feigenbaum (1978) \& Lanford (1982):} Mitchell J. Feigenbaum (\textit{Journal of Statistical Physics} 19(1), 1978, pp. 25--52) formulated period-doubling universality after 1975 HP-65 experiments; Oscar E. Lanford III (\textit{Bulletin of the AMS} 6(3), 1982, pp. 427--434) gave the first computer-assisted proof via interval arithmetic. (\textit{Feigenbaum 1978; Lanford 1982})}

At the University of Minnesota's NSF-funded Geometry Center, topologists and computer graphics pioneers produced dazzling animated films including \textit{Not Knot} (1991) and \textit{Outside In} (1994), rendering William Thurston's subtle ``corrugations'' method for turning a sphere inside out without creasing (Smale's sphere eversion).\footnote{\label{fn:chapter-8:7}\textbf{The Geometry Center (1991--1998):} Founded at the University of Minnesota; produced computer-animated topology films \textit{Not Knot} (1991) and \textit{Outside In} (1994, visualizing Smale's sphere eversion). (\textit{Levy et al. 1994})} Simultaneously, computational infrastructure reorganized mathematical pattern recognition and constant discovery. Neil Sloane, whose printed \textit{Handbook of Integer Sequences} (1973) had indexed 2,372 sequences, joined Simon Plouffe in 1995 to issue \textit{The Encyclopedia of Integer Sequences} (5,487 entries) before placing the database online in 1996 as the On-Line Encyclopedia of Integer Sequences (OEIS), turning cross-disciplinary pattern matching into an everyday lookup engine.\footnote{\label{fn:chapter-8:8}\textbf{Sloane's Integer Sequences \& OEIS (1973--1996):} N. J. A. Sloane (\textit{A Handbook of Integer Sequences}, 1973, 2,372 entries) and Sloane \& Simon Plouffe (\textit{The Encyclopedia of Integer Sequences}, 1995, 5,487 entries) laid the foundation for the online OEIS launched in 1996. (\textit{Sloane 1973; Sloane \& Plouffe 1995})} In September 1995, David H. Bailey, Peter B. Borwein, and Simon Plouffe used Helaman Ferguson's PSLQ integer-relation algorithm to discover an unexpected base-16 digit-extraction series for $\pi$ (published in \textit{Mathematics of Computation} in 1997), proving that numerical search could surface exact analytic identities invisible to classical inspection.\footnote{\label{fn:chapter-8:9}\textbf{BBP Formula \& PSLQ Discovery (1995/1997):} David H. Bailey, Peter B. Borwein, and Simon Plouffe (\textit{Mathematics of Computation} 66(218), April 1997, pp. 903--913) used Helaman Ferguson's PSLQ integer-relation algorithm in 1995 to discover a base-16 digit-extraction series for $\pi$. (\textit{Bailey, Borwein \& Plouffe 1997})}

To give such work a peer-reviewed home, David Epstein and Silvio Levy founded the journal \textit{Experimental Mathematics} in 1992, challenging pure theorists who still treated converged PDE simulations, sequence searches, and computer experiments as second-class heuristics rather than mathematical knowledge.\footnote{\label{fn:chapter-8:10}\textbf{\textit{Experimental Mathematics} (1992):} Founded by David Epstein and Silvio Levy to publish peer-reviewed insights, algorithms, and conjectures sparked by computational experimentation. (\textit{Epstein \& Levy 1995})} Meanwhile, beyond pure departments, applied mathematics migrated rapidly into proprietary derivative-pricing software and quantitative risk engines, where, as sociologist Donald MacKenzie later documented, opaque numerical calibrations and tail-risk assumptions could reshape financial markets faster than outsiders could audit them.\footnote{\label{fn:chapter-8:11}\textbf{Financial Models \& Opacity:} Donald MacKenzie's \textit{An Engine, Not a Camera} (MIT Press, 2006) documents how opaque mathematical pricing models and computational calibrations shaped modern financial markets. (\textit{MacKenzie 2006})}

\section{Jaffe and Quinn's Quarantine Proposal (1993)}
\label{sec:ch8-sec3}

To guardians of strict axiomatic rigor, this convergence of desktop computation and physics-inspired speculation looked perilous. In July 1993, mathematical physicists Arthur Jaffe and Frank Quinn published a provocative manifesto in the \textit{Bulletin of the American Mathematical Society} titled ``Theoretical Mathematics: Toward a Cultural Synthesis of Mathematics and Theoretical Physics.''\footnote{\label{fn:chapter-8:12}\textbf{Jaffe \& Quinn (1993):} Arthur Jaffe \& Frank Quinn, ``Theoretical Mathematics,'' \textit{Bulletin of the AMS} 29(1), July 1993, pp. 1--13; sparked sixteen replies in Vol. 30(2). (\textit{Jaffe \& Quinn 1993})} Alarmed both by heuristic claims imported from quantum field theory and by unverified computational conjectures, Jaffe and Quinn warned that casual acceptance of plausible patterns threatened the historical reliability of mathematical literature.

Echoing Archimedes's sharp split between heuristic discovery and deductive proof, yet institutionalizing it as journal policy, Jaffe and Quinn proposed a formal quarantine. Speculative, intuitive, or computationally suggested arguments should be explicitly branded ``theoretical mathematics'' and kept strictly distinct from certified ``rigorous mathematics,'' preventing students from mistaking vivid plausibility for proven theorem.

\section{Probabilistic Proofs, Horgan's Provocation, and the ``Horgan Surface''}
\label{sec:ch8-sec4}

Compounding the methodological crisis was the rise of algorithms that explicitly traded deductive certainty for overwhelming statistical likelihood. In 1977, Robert Solovay and Volker Strassen introduced a fast Monte Carlo primality test, followed by Michael O. Rabin's 1980 probabilistic algorithm: running \textit{k} random trials could certify a massive integer as prime with error probability below $4^{-k}$, far smaller than the odds of a cosmic ray flipping a bit in a human brain, yet never strictly zero.\footnote{\label{fn:chapter-8:13}\textbf{Probabilistic \& Interactive Proofs (1977--1989):} Solovay \& Strassen (1977) and Rabin (1980) introduced randomized primality algorithms; Goldwasser, Micali, \& Rackoff (1989) formalized interactive and zero-knowledge proofs. (\textit{Solovay \& Strassen 1977; Rabin 1980; Goldwasser, Micali \& Rackoff 1989})} By 1985--1989, Shafi Goldwasser, Silvio Micali, and Charles Rackoff extended randomness further into \textit{interactive} and \textit{zero-knowledge proof systems}, where a verifier becomes convinced that a theorem holds through randomized challenge-and-response without ever seeing a static written proof.

Three months after Jaffe--Quinn, science journalist John Horgan turned these converging disruptions into a public sensation with his October 1993 \textit{Scientific American} cover feature, ``The Death of Proof.''\footnote{\label{fn:chapter-8:14}\textbf{Horgan (1993):} John Horgan, ``The Death of Proof,'' \textit{Scientific American}, Vol. 269, No. 4, October 1993, pp. 92--103. (\textit{Horgan 1993})} Surveying Appel and Haken's mainframe verification, Rabin--Miller probabilistic primality tests, the Geometry Center's videos, and Andrew Wiles's monumental proof announcement for Fermat's Last Theorem (dismissed as a possible ``splendid anachronism'' in which a temporary gap became public later that autumn), Horgan boldly asserted that traditional deductive proof was an endangered relic yielding to empirical simulation and overwhelming length.

The reaction from the mathematical community was swift and indignant: letters flooded \textit{Scientific American} insisting that Wiles's scrupulous decision to repair his own gap, rather than settle for ``99\% probabilistic confidence,'' proved rigor was alive and fierce. An even sharper irony unfolded in differential geometry. A computer-rendered image of a presumed new minimal surface displayed at the time was playfully christened the ``Horgan surface'' by geometers David Hoffman and Hermann Karcher; in 1998, Matthias Weber rigorously proved that the deceptive computer-generated minimal surface could not actually exist, illustrating why visual machines still needed deductive proof as their court of appeal.\footnote{\label{fn:chapter-8:15}\textbf{The ``Horgan Surface'' (1998):} Matthias Weber (1998) proved the non-existence of the deceptive computer-rendered minimal pseudo-surface playfully named for John Horgan. (\textit{Weber 1998})}

\section{William Thurston's Rejoinder: Understanding Before Symbol-Pushing}
\label{sec:ch8-sec5}

The most enduring response to both Jaffe--Quinn and Horgan arrived in April 1994, when Fields Medalist William P. Thurston contributed ``On Proof and Progress in Mathematics'' to the \textit{Bulletin of the AMS} symposium of sixteen replies.\footnote{\label{fn:chapter-8:16}\textbf{Thurston (1994):} William P. Thurston, ``On Proof and Progress in Mathematics,'' \textit{Bulletin of the AMS} 30(2), April 1994, pp. 161--177. (\textit{Thurston 1994})} Thurston dismantled the hidden premise shared by formalist rigorists and breathless technology journalists alike: the mistaken belief that mathematics consists primarily of linear chains of formal deductions, such that computers capable of faster symbol checks or richer images render human proof obsolete.

Mathematics, Thurston contended, is not a factory for accumulating certified symbol strings; it is a deeply human, social enterprise devoted to building shared mental models of spatial, algebraic, and logical structure. Proofs serve primarily as communal instruments for communicating, testing, and refining human \textit{understanding}. Once that truth was placed back at the center, computer algebra systems and Geometry Center visualizations ceased to look like enemies of proof; they became powerful lenses for enriching human intuition, provided the community never mistook a glowing screen for comprehension itself.

\begin{paperquote}
  \itshape ``What we are doing is finding ways for people to understand and think about mathematics.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- William P. Thurston, ``On Proof and Progress in Mathematics,'' \textit{Bulletin of the AMS} (1994)
\end{paperquote}

\chapter[The Tyranny of the Machine Referee]{The Tyranny of the Machine Referee}
\label{sec:chapter-9}
\noindent\textit{\color{mutedink}2000s--2010s --- Interactive proof assistants, Pentium FDIV, Flyspeck, the abc impasse, 200-terabyte SAT logs, and Proofs from THE BOOK}\par\medskip

\begin{paperquote}
  \itshape ``You don't have to believe in God, but you should believe in The Book.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Paul Erd\H{o}s, Quoted by Martin Aigner \& G\"unter M. Ziegler, \textit{Proofs from THE BOOK} (1998)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-9.png}}}
  \caption[The Kepler Lattice and Formal Deduction Kernel]{\textbf{\color{lapis}Plate IX --- The Kepler Lattice and Formal Deduction Kernel.} \textit{Face-centered cubic sphere packing (maximum density $\pi$/$\sqrt{18}$ $\approx$ 74.048\%) paired with a schematic formal derivation tree modeled on the Flyspeck verification architecture.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); synthesized from Thomas Hales et al., ``A Formal Proof of the Kepler Conjecture,'' \textit{Forum of Mathematics, Pi} 5 (2017), e2, DOI: 10.1017/fmp.2017.1  \textperiodcentered{}  Flyspeck Project formalization (2003--2017): HOL Light \& Isabelle proof scripts (>500,000 lines).\normalfont\color{paperink}}
  \label{fig:plate-9}
\end{figure}

\section{Ninety-Nine Percent Certain Is Not One Hundred (1998--2005)}
\label{sec:ch9-sec1}

If mainframes of the 1970s had produced proofs too sprawling for human referees to verify, the early twenty-first century confronted an ironic twist: mathematicians turned back to software to police the software, and, increasingly, to police themselves. In 1998, Thomas Hales and his doctoral student Samuel Ferguson announced a solution to the Kepler Conjecture, posed by Johannes Kepler in 1611, asserting that no packing of equal spheres in three-dimensional space can exceed the density of the face-centered cubic ``cannonball'' lattice ($\pi$ / $\sqrt{18}$ $\approx$ 74.048\%).\footnote{\label{fn:chapter-9:1}\textbf{Hales (1998 / 2005):} Hales's proof of the Kepler Conjecture appeared in \textit{Annals of Mathematics} 162(3) (2005), pp. 1065--1185 after a four-year referee audit left panelists ``99\% certain.'' (\textit{Hales 2005})} Like Appel and Haken before them, Hales and Ferguson relied on roughly 100,000 custom linear-programming optimizations executed in computer code alongside 250 pages of intricate geometry.

Submitted to the \textit{Annals of Mathematics}, the manuscript underwent an arduous four-year audit by a panel of twelve referees chaired by G\'abor Fejes T\'oth. In 2003, exhausted by checking subtle geometric boundary inequalities and unverified computer scripts, the panel delivered an extraordinary verdict: they were ``99\% certain'' the proof was correct, yet could not exhaustively certify every line of custom software. The \textit{Annals} eventually published the theoretical paper in 2005 with a cautious editorial disclaimer while splitting the computational routines into \textit{Discrete \& Computational Geometry}. Refusing to let a nearly four-century-old theorem rest on probabilistic referee fatigue, Hales launched the Flyspeck Project in 2003, setting out to formalize every single step of the Kepler proof inside machine-checked interactive theorem provers.\footnote{\label{fn:chapter-9:2}\textbf{Flyspeck (2003--2017):} Thomas Hales et al. (22 authors), ``A Formal Proof of the Kepler Conjecture,'' \textit{Forum of Mathematics, Pi} 5, e2 (2017), formalized in HOL Light and Isabelle. (\textit{Hales et al. 2017})}

In dynamical systems, an analogous bridge between fallible numerical intuition and machine certification had just resolved a forty-year-old doubt. In 2002, Warwick Tucker settled Stephen Smale's 14th problem by combining normal-form theory and Poincar\'e maps with a rigorous ODE solver built on directed-rounding interval arithmetic, proving that Edward Lorenz's 1963 differential equations genuinely harbor a robust strange attractor rather than a floating-point mirage.\footnote{\label{fn:chapter-9:3}\textbf{Warwick Tucker \& the Lorenz Attractor (2002):} Warwick Tucker (``A Rigorous ODE Solver and Smale's 14th Problem,'' \textit{Foundations of Computational Mathematics} 2(1), 2002, pp. 53--117) used validated interval arithmetic and normal forms to prove the Lorenz strange attractor exists rigorously. (\textit{Tucker 2002})}

\section{Silicon Bugs, Small Kernels, and the Constructivist Irony}
\label{sec:ch9-sec2}

Tymoczko's 1979 warning that computer-assisted mathematics rested on fallible silicon ceased to be merely philosophical in October 1994, when Lynchburg College mathematician Thomas R. Nicely, while computing reciprocal sums of twin primes toward Brun's constant, isolated and publicly reported a subtle floating-point division (FDIV) defect etched directly into Intel's flagship Pentium microprocessor.\footnote{\label{fn:chapter-9:4}\textbf{The 1994 Pentium FDIV Bug:} Mathematician Thomas R. Nicely (Oct. 30, 1994) discovered Intel's hardware division lookup-table flaw while computing Brun's constant over twin primes. (\textit{Nicely 1994})} If commercial chips could silently miscalculate division, custom scientific code alone could never guarantee mathematical truth.

The architectural answer had been forged across a pioneering 1968--1979 lineage of logical proof checkers. Nicolaas Govert de Bruijn's Automath (presented in December 1968 and published in 1970) translated mathematical texts into typed lambda calculus verified by a tiny checker, followed by Robert S. Boyer and J Strother Moore's inductive theorem prover (begun in 1971, systematized in \textit{A Computational Logic} in 1979, and later formalized as Nqthm), Andrzej Trybulec's Mizar project (initiated in Warsaw in 1973 to keep formal articles close to readable prose), and Michael J. C. Gordon, Robin Milner, and Christopher P. Wadsworth's Edinburgh LCF (1979), which introduced the programming language ML (MetaLanguage) and enforced soundness by making theorems an abstract \textit{thm} type constructible only through primitive inference rules.\footnote{\label{fn:chapter-9:5}\textbf{Automath, Boyer--Moore (Nqthm), Mizar \& Edinburgh LCF (1968--1979):} Foundational proof-checker lineage: N. G. de Bruijn's Automath (1968/1970), Boyer \& Moore's Pure Lisp theorem prover (\textit{A Computational Logic}, 1979; later Nqthm), Andrzej Trybulec's Mizar (1973; Matuszewski \& Rudnicki 2005), and Gordon, Milner, \& Wadsworth's Edinburgh LCF (1979, introducing ML and abstract \textit{thm} proof kernels). (\textit{de Bruijn 1970; Boyer \& Moore 1979; Gordon, Milner \& Wadsworth 1979; Matuszewski \& Rudnicki 2005})}

Modern interactive proof assistants such as Coq, Isabelle, HOL Light (developed by John Harrison), and later Lean (created in 2013 by Brazilian computer scientist Leonardo de Moura, trained at PUC-Rio in Rio de Janeiro) descend directly from that lineage, answering the software trust gap through the \textit{de Bruijn criterion} and the LCF kernel guarantee: an entire gargantuan formal proof is checked by an extraordinarily tiny, auditable logical kernel of just a few hundred to a few thousand lines of code.\footnote{\label{fn:chapter-9:6}\textbf{Small Auditable Kernels:} Following Nicolaas de Bruijn's criterion and Edinburgh LCF's \textit{thm} architecture, provers like HOL Light and Lean isolate logical verification inside a minimal trusted kernel so bugs elsewhere cannot forge false theorems. (\textit{Hales 2008; de Moura \& Ullrich 2021})} Remarkably, the dependent type theories powering Automath, Coq, and Lean also grew out of an earlier anti-formalist tradition: Errett Bishop's \textit{Foundations of Constructive Analysis} (1967) had revived Brouwer's demand for explicit computational witnesses, and William A. Howard's ``formulae-as-types'' correspondence (circulated in 1969, published in 1980; the Curry--Howard isomorphism) revealed that constructive proofs are structurally identical to well-typed computer programs.\footnote{\label{fn:chapter-9:7}\textbf{Bishop (1967) \& Curry--Howard (1980):} Errett Bishop's \textit{Foundations of Constructive Analysis} (1967) and William A. Howard's ``formulae-as-types'' correspondence (1969/1980) linked constructive proofs to typed programs. (\textit{Bishop 1967; Howard 1980})}

In 2005 (published in \textit{Notices of the AMS} in 2008), computer scientist Georges Gonthier famously eliminated Appel and Haken's software trust gap by producing a completely formalized proof of the Four Color Theorem inside Coq, and in 2012 led a team that formalized the 255-page Feit--Thompson Odd Order Theorem.\footnote{\label{fn:chapter-9:8}\textbf{Gonthier's Coq Milestones (2008, 2012):} Georges Gonthier formalized the Four Color Theorem (\textit{Notices of the AMS} 55(11), 2008) and led the 2012 Coq formalization of the 255-page Feit--Thompson theorem. (\textit{Gonthier 2008})} In August 2014 (published in \textit{Forum of Mathematics, Pi} in 2017 by Hales and twenty-one co-authors), the Flyspeck Project crossed its finish line across HOL Light and Isabelle, translating the entire Kepler Conjecture into over half a million lines of verified formal script, turning 99\% human certainty into machine-certified completeness.

\section{Autonomous Search, 200-Terabyte SAT Logs, and the De Bruijn Factor}
\label{sec:ch9-sec3}

Alongside human-guided proof assistants, unsupervised automated provers pushed surveyability to even starker extremes. Already in 1996 (published 1997), William McCune's equational prover EQP autonomously solved the sixty-year-old Robbins Conjecture in Boolean algebra without human intermediate lemmas, marking a quiet early challenge to Lovelace's boundary. Twenty years later, in 2016, Marijn Heule, Oliver Kullmann, and Victor Marek settled the Boolean Pythagorean Triples problem (proving that the integers 1 through 7,825 cannot be two-colored without creating a monochromatic solution to \textit{a}$^{2}$ + \textit{b}$^{2}$ = \textit{c}$^{2}$) by running a Cube-and-Conquer SAT solver whose raw, machine-checkable DRAT proof certificate reached 200 terabytes (68 gigabytes compressed), physically larger than any human mathematician could ever inspect.\footnote{\label{fn:chapter-9:9}\textbf{EQP (1997) \& 200-TB SAT Proofs (2016):} William McCune's EQP (1997) proved the Robbins Conjecture autonomously; Heule, Kullmann, \& Marek (2016) produced a 200-terabyte DRAT certificate for Pythagorean Triples. (\textit{McCune 1997; Heule, Kullmann \& Marek 2016})}

Even in human-steered proof assistants, working pure mathematicians in the 2000s and 2010s often felt alienated by syntactic bureaucracy. Everyday mathematical prose thrives on shared background and graceful elision: authors write ``obviously,'' ``by symmetry,'' or ``without loss of generality,'' trusting experienced readers to supply trivial intermediate steps. Building on Automath's benchmark of complete formalization, researcher Freek Wiedijk documented in \textit{The Seventeen Provers of the World} (2006) what he termed the \textit{De Bruijn factor}: formalized scripts routinely expanded four to ten times longer than the informal human proofs from which they were translated.\footnote{\label{fn:chapter-9:10}\textbf{The De Bruijn Factor:} Benchmark studies in Freek Wiedijk (ed., 2006) showed formal proof scripts typically expand informal human proofs by roughly 4$\times$ to 10$\times$ in length. (\textit{Wiedijk 2006})} Many worried that wrestling with compiler errors and type coercions would turn subtle geometry into software engineering.

\section{Voevodsky's Crisis, the abc Impasse, and Erd\H{o}s's THE BOOK}
\label{sec:ch9-sec4}

What finally pushed prominent pure mathematicians to take the machine referee seriously was a growing crisis inside human peer review itself. In a widely read 2014 essay for the Institute for Advanced Study, Fields Medalist Vladimir Voevodsky revealed that undetected errors had persisted for years in his own highly cited homotopy-cohomology papers, and even more alarmingly in celebrated arguments by other top researchers, because modern technical proofs had grown too dense for human referees to audit line by line.\footnote{\label{fn:chapter-9:11}\textbf{Voevodsky (2014):} Fields Medalist Vladimir Voevodsky turned to Coq and Univalent Foundations after discovering unchallenged errors in celebrated peer-reviewed cohomology papers. (\textit{Voevodsky 2014})} Convinced that traditional refereeing broke down whenever trusted authors wrote complicated prose, Voevodsky pivoted his career toward Coq formalization and Univalent Foundations.

The fracture of purely human surveyability grew even starker in the decade-long impasse over Kyoto mathematician Shinichi Mochizuki's four-part paper series ``Inter-universal Teichm\"uller Theory'' (IUT), posted in 2012, spanning over five hundred pages, and purporting to prove the celebrated \textit{abc} conjecture.\footnote{\label{fn:chapter-9:12}\textbf{Mochizuki's IUT Papers (2012 / 2021):} Four-part treatise exceeding 500 pages claiming a proof of the \textit{abc} conjecture without computer code, published in \textit{Publications of the RIMS} Vol. 57 (2021). (\textit{Mochizuki 2021})} Containing not a single line of computer code, IUT nonetheless relied on an idiosyncratic architecture of bespoke terminology so dense that international workshops failed to establish consensus. In August 2018, arithmetic geometers Peter Scholze and Jakob Stix circulated a pointed critique diagnosing what they argued was an irreparable gap in Corollary 3.12; Mochizuki rejected their objection, and the papers were published in \textit{Publications of the RIMS} in 2021 even as many specialists continued to regard the \textit{abc} conjecture as open.\footnote{\label{fn:chapter-9:13}\textbf{Scholze \& Stix Critique (2018):} In ``Why abc is still a conjecture'' (August 2018), Peter Scholze and Jakob Stix identified what they considered a fatal flaw in Corollary 3.12 of Mochizuki's IUT. (\textit{Scholze \& Stix 2018})} Alongside the Classification of Finite Simple Groups and Voevodsky's own cohomology errors, IUT proved that human-only mathematics could break communal trust without any help from silicon.

Nevertheless, the friction between machine certainty and human beauty endured. Martin Aigner and G\"unter M. Ziegler's beloved 1998 anthology \textit{Proofs from THE BOOK}, inspired by Paul Erd\H{o}s's lifelong legend of a celestial book holding the shortest, most luminous proof of every mathematical truth, captured precisely what gigabyte-scale formalizations and 200-terabyte SAT logs lacked.\footnote{\label{fn:chapter-9:14}\textbf{\textit{Proofs from THE BOOK} (1998):} Martin Aigner and G\"unter M. Ziegler's anthology of concise, luminous proofs dedicated to Paul Erd\H{o}s's ideal of mathematical elegance. (\textit{Aigner \& Ziegler 1998})} As sociologist Donald MacKenzie showed in \textit{Mechanizing Proof} (2001), mathematicians had reached a dual epistemology: human insight and elegant brevity governed what was worth admiring in \textit{THE BOOK}, while cold formal kernels stood ready to adjudicate hyper-complex boundary cases no human referee could safely guarantee alone.\footnote{\label{fn:chapter-9:15}\textbf{MacKenzie (2001):} Donald MacKenzie, \textit{Mechanizing Proof} (MIT Press, 2001), examines how epistemic trust migrated from human peer communities to formal proof kernels. (\textit{MacKenzie 2001})}

\begin{paperquote}
  \itshape ``A technical argument by a trusted author, which is hard to check and looks similar to arguments known to be correct, is hardly ever checked in detail.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Vladimir Voevodsky, ``The Origins and Motivations of Univalent Foundations,'' Institute for Advanced Study (2014)
\end{paperquote}

\chapter[The Existential Mirror]{The Existential Mirror}
\label{sec:chapter-10}
\noindent\textit{\color{mutedink}2020s--Present --- Lean's Mathlib, AlphaProof, OpenAI's Erd\H{o}s disproof, Anthropic's million-line Lean proofs, classroom AI, and Lovelace's boundary}\par\medskip

\begin{paperquote}
  \itshape ``If one human had an understanding of all of modern pure mathematics simultaneously, how much further would they immediately be able to see?''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Kevin Buzzard, ``Proving Theorems with Computers,'' \textit{Notices of the AMS} 67(11) (2020)
\end{paperquote}

\begin{figure}[htbp]
  \centering
  {\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{0.4pt}\color{hairline}\fbox{\includegraphics[width=0.88\linewidth,height=0.36\textheight,keepaspectratio]{figures/plate-chapter-10.png}}}
  \caption[Neuro-Symbolic Auxiliary Construction]{\textbf{\color{lapis}Plate X --- Neuro-Symbolic Auxiliary Construction.} \textit{Classical Euclidean circle-and-triangle geometry intersected by a proposed auxiliary point (P) routed through a formal symbolic deduction check.} \par\smallskip\footnotesize\color{mutedink} \textbf{Source \& Citation:} Original inline vector scientific diagram (\textit{The Mechanized Mind}, Poyi Liu); diagram illustrating neuro-symbolic theorem proving after Trieu H. Trinh et al., ``Solving Olympiad Geometry without Human Demonstrations,'' \textit{Nature} 625 (2024), pp. 476--482, and Google DeepMind AlphaProof (2024)  \textperiodcentered{}  Contemporary computational mathematics literature (2024): neural auxiliary-point synthesis paired with Lean 4 formal verification.\normalfont\color{paperink}}
  \label{fig:plate-10}
\end{figure}

\section{From Mathlib to the Liquid Tensor Experiment (2017--2022)}
\label{sec:ch10-sec1}

Before generative AI shook mathematics in 2024, interactive theorem proving quietly underwent a social transformation. Launched at Microsoft Research by Leonardo de Moura in 2013 and rebuilt as Lean 4 with Sebastian Ullrich in 2021, the Lean proof assistant attracted a rapidly expanding community library called Mathlib, championed passionately by Imperial College London's Kevin Buzzard through his Xena Project.\footnote{\label{fn:chapter-10:1}\textbf{Lean 4 \& Mathlib:} Created by Leonardo de Moura (2013) and re-engineered in Lean 4 (de Moura \& Ullrich, 2021), Lean hosts Mathlib, a vast community-maintained library of formalized pure mathematics. (\textit{de Moura \& Ullrich 2021})}\footnote{\label{fn:chapter-10:2}\textbf{Kevin Buzzard \& Xena Project:} In ``Proving Theorems with Computers'' (\textit{Notices of the AMS} 67(11), 2020) and Xena audits, Buzzard pioneered university Lean formalization while stressing statement-equivalence checks. (\textit{Buzzard 2020})} Rather than formalizing antique theorems in isolation, Lean contributors began encoding modern graduate algebra, schemes, and analysis into a single interlocking repository.

The watershed test arrived in December 2020, when Fields Medalist Peter Scholze issued a public challenge, the Liquid Tensor Experiment, asking Lean developers to verify a dense, foundational theorem he and Dustin Clausen had recently proved in condensed mathematics, a result Scholze himself worried might harbor an unspotted technical flaw.\footnote{\label{fn:chapter-10:3}\textbf{Liquid Tensor Experiment (2022):} Peter Scholze's 2020 challenge to verify a dense theorem in condensed mathematics in Lean was completed by Johan Commelin and collaborators in 2022. (\textit{Scholze 2022})} Led by Johan Commelin, a team of mathematicians completed the formal verification in Lean by July 2022, and along the way uncovered a subtle structural simplification in the proof itself. Formalization had crossed from retrospective policing of old classics into real-time auditing of cutting-edge research.

\section{Black-Box Discovery Without Proof: Conjecture Engines and Neural PDEs}
\label{sec:ch10-sec2}

Even before neuro-symbolic systems paired neural search with formal proof kernels, a distinct strand of machine intelligence raised a sharper epistemological discomfort: generating true patterns or numerical solutions \textit{without} offering any humanly intelligible proof or error guarantee. Extending the empirical lineage of Neil Sloane's integer-sequence archive and the PSLQ-generated $\pi$ identity of Bailey, Borwein, and Plouffe (Chapter VIII), researchers led by Gal Raayoni and Ido Kaminer introduced the Ramanujan Machine in 2021, deploying automated search and optimization algorithms to discover dozens of novel polynomial continued-fraction conjectures for fundamental constants such as $\pi$, \textit{e}, and Catalan's constant, handing mathematicians striking, empirically accurate identities while leaving human analysts to supply the missing proofs.\footnote{\label{fn:chapter-10:4}\textbf{The Ramanujan Machine (2021):} Gal Raayoni et al. (\textit{Nature} 590, Feb. 2021, pp. 67--73) discovered novel continued-fraction conjectures for fundamental constants without generating proofs or explanations. (\textit{Raayoni et al. 2021})}

Later that same year, Alex Davies, Petar Veli\v{c}kovi\'c, and collaborators at DeepMind reported in \textit{Nature} on a partnership with pure mathematicians Andr\'as Juh\'asz, Marc Lackenby, and Geordie Williamson.\footnote{\label{fn:chapter-10:5}\textbf{ML Conjectures in Knots \& Representation Theory (2021):} Alex Davies et al. (\textit{Nature} 600, Dec. 2021, pp. 70--74) collaborated with Andr\'as Juh\'asz, Marc Lackenby, and Geordie Williamson to surface mathematical patterns via neural attribution. (\textit{Davies et al. 2021})} By training neural networks and examining gradient attributions, the team uncovered unexpected geometric links between hyperbolic and algebraic knot invariants, as well as structural clues connecting Bruhat intervals to Kazhdan--Lusztig polynomials in representation theory.

In applied computational science, a parallel shift took hold through \textit{physics-informed neural networks} (PINNs), introduced by Maziar Raissi, Paris Perdikaris, and George Karniadakis in 2019.\footnote{\label{fn:chapter-10:6}\textbf{Physics-Informed Neural Networks (2019):} Raissi, Perdikaris, \& Karniadakis (\textit{Journal of Computational Physics} 378, 2019) introduced neural PDE approximators that trade classical numerical stability guarantees for learned weights. (\textit{Raissi, Perdikaris \& Karniadakis 2019})} Rather than discretizing fluid or wave equations on classical finite-element meshes with proven convergence bounds, neural PDE operators approximate continuous physics directly inside high-dimensional weights, reviving Turing's, Lorenz's, and Halmos's discomfort over machines that output accurate numbers while keeping their mechanism opaque.

\section{Crossing the 1843 Boundary: From AlphaProof to Erd\H{o}s's Unit Distance Problem (2024--2026)}
\label{sec:ch10-sec3}

Where black-box conjecture generators offered unverified hunches, neuro-symbolic systems struck directly at Ada Lovelace's 1843 boundary by uniting neural invention with formal certification. In January 2024, Trieu H. Trinh and colleagues at Google DeepMind published AlphaGeometry in \textit{Nature}.\footnote{\label{fn:chapter-10:7}\textbf{AlphaGeometry (\textit{Nature}, 2024):} Trieu H. Trinh et al., ``Solving Olympiad Geometry without Human Demonstrations,'' \textit{Nature} 625 (Jan. 2024), pp. 476--482; paired neural auxiliary synthesis with symbolic deduction. (\textit{Trinh et al. 2024})} Earlier automated geometry systems built on Wu Wenjun's 1978 algebraic elimination method and Shang-Ching Chou's 1988 benchmarks had relied heavily on polynomial algebra rather than human-like synthetic steps. Pairing a neural language model trained exclusively on 100 million synthetic derivations with a deterministic deduction engine, AlphaGeometry outperformed Wu's-method baselines on International Mathematical Olympiad problems, solving 25 of 30 benchmark geometry tasks by proposing creative auxiliary midpoints, circumcircles, or reflections while checking deductive consequences symbolically.

Six months later, at the July 2024 International Mathematical Olympiad, Google DeepMind unveiled AlphaProof, combining reinforcement learning in the AlphaZero lineage with formal proof generation inside Lean 4, alongside AlphaGeometry 2.\footnote{\label{fn:chapter-10:8}\textbf{AlphaProof at IMO 2024:} Announced July 25, 2024 by Google DeepMind: AlphaProof (AlphaZero RL + Lean 4) and AlphaGeometry 2 solved 4 of 6 Olympiad problems (28/42 points, silver-medal threshold). (\textit{DeepMind 2024})} Together, the systems solved four of the six competition problems (scoring 28 out of 42 points, matching silver-medal rank and missing gold by a single point), including the notoriously difficult Problem 6. For the first time, a machine had coupled autonomous lemma search with an incorruptible formal proof kernel at elite Olympiad level.

Within two years, general-purpose reasoning models crossed two further thresholds without needing specialized geometry harnesses. In July 2025, an experimental OpenAI reasoning model trained via reinforcement learning and test-time deliberation (developed by Alexander Wei, Sheryl Hsu, Noam Brown, and colleagues) reached the gold-medal standard at the 2025 International Mathematical Olympiad, solving five of six problems (35 out of 42 points) in pure natural language across two 4.5-hour sessions without internet access, software execution, or Lean.\footnote{\label{fn:chapter-10:9}\textbf{OpenAI at IMO 2025:} In July 2025, Alexander Wei, Sheryl Hsu, Noam Brown, and colleagues reported an experimental OpenAI reasoning model scoring 35/42 (gold-medal threshold) in pure natural-language proofs graded by three former IMO gold medalists. (\textit{Wei et al. 2025})} Then, in May 2026, an internal OpenAI reasoning model autonomously disproved an eighty-year-old open research problem: Paul Erd\H{o}s's 1946 planar unit distance conjecture, which held that \textit{n} points in the plane determine at most nearly linear unit-distance pairs (exponent 1 + \textit{o}(1)). Rather than refining incidence geometry, the model connected discrete geometry to algebraic number theory, exploiting infinite class field towers and Golod--Shafarevich theory to construct planar point sets achieving a strictly superlinear polynomial exponent (1 + $\delta$). Nine specialists (Noga Alon, Thomas F. Bloom, W. T. Gowers, Daniel Litt, Will Sawin, Arul Shankar, Jacob Tsimerman, Victor Wang, and Melanie Matchett Wood) authored a human-verified exposition confirming the counterexample, and Sawin sharpened the lower-bound exponent to 1.014.\footnote{\label{fn:chapter-10:10}\textbf{Erd\H{o}s Unit Distance Disproof (May 2026):} Noga Alon, Thomas F. Bloom, W. T. Gowers, et al. (arXiv:2605.20695) and Will Sawin (arXiv:2605.20579, reaching exponent 1.014) verified and sharpened OpenAI's Golod--Shafarevich counterexample to Erd\H{o}s's 1946 conjecture. (\textit{Alon et al. 2026; Sawin 2026})} Gowers judged the work worthy of a top research journal, while Bloom noted that human geometers had spent decades trying to prove the upper bound without searching for a number-theoretic counterexample.

\section{Industrialized Proof, Semantic Auditing, and Million-Line Autoformalization (2023--2026)}
\label{sec:ch10-sec4}

As reasoning models demonstrated cross-disciplinary invention, formal proof assistants moved to absorb machine-generated mathematics at industrial scale. Early standalone large language models frequently hallucinated plausible-sounding nonsense when asked to write proofs in prose. By forcing every generated tactic through Lean's type-checking kernel, however, hallucination was neutralized: either a formal proof compiled cleanly, or it was rejected instantaneously.

In the collaborative phase of 2023--2025, leaders such as Fields Medalist Terence Tao and Kevin Buzzard pioneered a shared human-and-machine division of labor.\footnote{\label{fn:chapter-10:11}\textbf{Terence Tao on AI + Lean (2025):} In ``Machine-Assisted Proof'' (\textit{Notices of the AMS} 72(1), Jan. 2025, pp. 6--13), Tao analyzes collaborative formalization, PFR, and the 2024 Equational Theories Project. (\textit{Tao 2025})} Tao's team formalized the Polynomial Freiman--Ruzsa conjecture in Lean in late 2023 and launched the crowd-sourced Equational Theories Project in 2024, splitting 4,694 equational laws (over twenty-two million pairwise implications) across human volunteers, SAT/ATP provers, and Lean scripts. Yet both pioneers sounded crisp notes of epistemic caution: Tao argued in his January 2025 \textit{Notices of the AMS} lecture ``Machine-Assisted Proof'' that the social organization of mathematical labor was shifting fundamentally, while Buzzard warned that AI proof dumps still demand rigorous human \textit{semantic auditing}: confirming that a formalized Lean statement truly captures the mathematician's intended question rather than exploiting a trivial loophole in definitions.\footnote{\label{fn:chapter-10:12}\textbf{Semantic Auditing:} Even when Lean's kernel guarantees a proof is formally valid, human experts must audit that formalized definitions match intended mathematical meaning. (\textit{Buzzard 2020; Tao 2025})}

By autumn 2026, multi-agent autoformalization pushed that auditing problem to an unprecedented scale. In September 2026, Anthropic researchers orchestrated parallel Claude agents to generate the first complete Lean 4 formalization of Fermat's Last Theorem (following the Darmon--Diamond--Taylor exposition of Wiles's proof) in eleven days, spanning over 13 million lines and roughly 29,500 intermediate theorems. Buzzard, whose own EPSRC project sought reusable human-readable libraries, confirmed that the repository passed Lean FRO's statement-checking \textit{comparator} tool and the independent Rust kernel \textit{nanoda}, yet dryly remarked that the code was ``written to be checked rather than read.''\footnote{\label{fn:chapter-10:13}\textbf{Anthropic FLT Formalization (Sept. 2026):} Anthropic's Claude agents formalized Wiles's theorem in Lean 4 across 13 million lines in 11 days; Kevin Buzzard (``FLT: Anthropic has beaten me to it,'' Sept. 4, 2026) confirmed it via \textit{comparator} and \textit{nanoda}. (\textit{Buzzard 2026})} Two months later, on November 20, 2026, Anthropic number theorist Levent Alp\"oge and Claude released a 17.4-million-line Lean 4 proof of both the Riemann Hypothesis and the Generalized Riemann Hypothesis across 175,000 files, adapting Fourier-analytic and function-field methods to the integers. Within days, the Lean FRO, Mathlib Initiative, and independent verifiers led by MIT's Andrew Sutherland recompiled the entire library and audited its axioms across independent kernels (\textit{nanoda}, \textit{con-leche}, and \textit{con-ron}), certifying formal soundness under Lean's standard axioms while mathematicians (aided by streamlined refactorings such as Luke Sernau's 300,000-line reduction) began the far slower work of translating machine certainty into human comprehension.\footnote{\label{fn:chapter-10:14}\textbf{Alp\"oge \& Claude RH Proof (Nov. 2026):} Released Nov. 20, 2026 as a 17.4-million-line Lean 4 library and independently kernel-verified by the Lean FRO, Mathlib Initiative, and Andrew Sutherland; followed by Luke Sernau's 300,000-line refactoring. (\textit{Alp\"oge 2026})}

\begin{paperquote}
  \itshape ``Machine assistance in mathematics is far from new; however, the scale and nature of such assistance is changing.''
  \par\smallskip\normalfont\footnotesize\color{mutedink}\hfill --- Terence Tao, ``Machine-Assisted Proof,'' \textit{Notices of the AMS}, Vol. 72, No. 1 (January 2025)
\end{paperquote}

\section{Compute Asymmetry, Classroom Calculi, and the Existential Mirror}
\label{sec:ch10-sec5}

Alongside epistemological excitement, contemporary mathematicians voice institutional and pedagogical fears distinct from any earlier era. For centuries, pure mathematics prided itself on radical material egalitarianism: a chalkboard, paper, and quiet concentration enabled a scholar in a provincial town to rival any royal academy. When state-of-the-art proof search and large-scale autoformalization rely on massive GPU clusters, synthetic training corpora, and proprietary weights concentrated inside frontier labs in North America, East Asia, and the United Kingdom, mathematicians worry that computational asymmetry could divide the discipline between capital-rich centers and low-compute academic communities across the Global South and underfunded universities. Just as critically, open collaborative libraries like Mathlib and million-line AI-assisted formalizations revive older questions of credit across distributed mathematical labor, echoing Gaspard de Prony's table rooms, Edward Pickering's observatory computers, and ENIAC's early programmers in assigning authorship across thousands of modular lemmas. At the same time, whenever frontier reasoning models remain behind corporate walls rather than public academic infrastructure, they repeat the institutional enclosure of Galileo's guarded workshop, Tokugawa \textit{wasan} lineages, and Bletchley Park's classified Colossus.

Equally urgent is the pedagogical arc that now closes a twenty-four-century circle. From King Thamus's warning in Plato's \textit{Phaedrus} that written marks foster ``the appearance of wisdom, not true wisdom,'' through William Oughtred's 1632 fear of turning pupils into mechanical ``Juglers'' and John Saxon's 1986 Calculator Wars picket line, the boundary of student-outsourced labor has marched steadily upward: from pocket arithmetic, to computer algebra systems and WolframAlpha (2009), to smartphone camera solvers such as Photomath (2014), to generative LLM tutors capable of drafting full multi-step solutions in prose or Lean tactics. Traditionalists fear both a deluge of million-line machine-verified lemmas faster than human communities can digest them and a classroom shortcutting of the slow cognitive friction through which mathematical intuition matures. Yet at every turn, new instruments have pushed mathematicians to distinguish accidental mechanical execution from the conceptual work that gives it point: writing did not extinguish geometric imagination, logarithms did not destroy number sense, symbolic algebra did not end spatial thought, and neither mainframes nor Lean supersede the uniquely human acts of asking \textit{why} and deciding which theorems illuminate the world.

\chapter*{Epilogue: What Remains When the Machine Proposes the Lemma}
\markboth{Epilogue}{Epilogue}
\addcontentsline{toc}{chapter}{Epilogue: What Remains When the Machine Proposes the Lemma}

Across twenty-four centuries of mathematical controversy, the defensive line protecting human reason has never stood still; it has retreated upward through successively subtler layers of thought. In the fourth century BCE, Plato guarded pure contemplation against sliding mechanical linkages and workshop wood. Fifteen hundred years later, communities from tenth-century Damascus and Baghdad to fifteenth-century Venice debated whether permanent ink algorithms, conic-tracing compasses, Hindu-Arabic ledger digits, and Erhard Ratdolt's 1482 printed diagrams could sustain public audit and live geometric construction. By the 1630s, William Oughtred withheld his circular slide rule to shield proportional demonstration from unearned fluency, even as combinatorialists from Ramon Llull to Leibniz dreamed of mechanizing reason itself, and Jonathan Swift parodied their symbol-cranking ambition in Gulliver's Lagado Engine.

Within a single generation of Oughtred, suspicion shifted between brass linkages and ink notation. Descartes admitted sliding multi-bar compasses in Book II of \textit{La G\'eom\'etrie} when governed by polynomial equations, yet Thomas Hobbes recoiled from John Wallis's ``scab of symbols'' in 1656 because algebraic abbreviations severed proof from visible magnitude, and George Berkeley mocked Newton's vanishing increments as ``ghosts of departed quantities'' in 1734 because symbolic calculus worked without clear foundations. Across the globe in Tokugawa Japan, \textit{wasan} masters kept \textit{tenzan} algebra secret while hanging public \textit{sangaku} puzzles at shrines. In the nineteenth century, as Charles Babbage's table audits and Analytical Engine, George Boole's logic of 0 and 1, Charles Sanders Peirce's electrical switching vision, and female observatory ``human computers'' reorganized reckoning and deduction alike, Ada Lovelace drew a sharp line at origination in Note G (1843), while Qing mathematician Li Shanlan translated Western calculus into bespoke Chinese characters and Meiji Japan's 1872 \textit{Gakusei} decree legislated \textit{wasan} out of public classrooms.

That 1843 settlement held for more than a century, even as twentieth-century mathematics battered it from within. Shaken by non-Euclidean spaces, nowhere-differentiable curves, and Kronecker's finitist war against transfinite sets, Moritz Pasch and David Hilbert purged visual diagrams from geometry, Henri Poincar\'e dismissed Peano's symbolic logistic as ``shackles for the inventor'' in 1908, and Srinivasa Ramanujan's proof-free Madras notebooks forced G. H. Hardy to weigh European deductive certification against raw intuitive discovery. Within three decades, Kurt G\"odel and Alan Turing proved that mechanical decidability strikes immovable mathematical walls, fueling the G\"odel--Lucas--Penrose debate over whether human mathematical ``seeing'' exceeds any finite machine. Meanwhile, Claude Shannon's switching algebra, Vannevar Bush's differential analyzers, D. H. Lehmer's photoelectric sieve, Gertrude Blanch's WPA human computing rooms, Bletchley Park's secret Colossus, ENIAC's wartime programmers, and Ulam's Monte Carlo simulations transformed physical, statistical, and wartime computation, forcing Turing, James Wilkinson, Edward Lorenz, and Ramon Moore to confront how finite-precision truncation both breeds numerical chaos and enables rigorous interval bounds.

Once digital computers matured in the 1970s, the boundary shifted again and again under practical pressure. After Appel and Haken's IBM 360 proof of the Four Color Theorem, Wu Wenjun's 1978 revival of Chinese polynomial elimination for automated Euclidean geometry, the 15,000-page Classification of Finite Simple Groups, and randomized primality tests, Thomas Tymoczko, Jean-Pierre Serre, and Paul Halmos defended surveyability and geometric insight. As pocket calculators swept away slide rules, alongside the rise of desktop Mathematica, Maple, opaque financial models, Mitchell Feigenbaum's calculator-borne universality, Oscar Lanford's interval proofs, and PSLQ-discovered constant identities, William Thurston relocated the heart of mathematics to shared human understanding. Later hardware faults like the 1994 Pentium FDIV bug, Warwick Tucker's 2002 interval proof of the Lorenz attractor, Thomas Hales's Flyspeck Project, proof-checker lineages from Automath, Mizar, Boyer--Moore (later Nqthm), and Edinburgh LCF to Georges Gonthier's Coq verifications, Shinichi Mochizuki's disputed \textit{abc} manuscripts, and 200-terabyte SAT proofs left mathematicians balancing gigabyte machine certainty against Paul Erd\H{o}s's luminous ideal of \textit{Proofs from THE BOOK}.

Looking back across these ten episodes reveals a deep historical irony: every retreat was extraordinarily generative. Whenever an apparatus absorbed a dense layer of formal or arithmetic toil, releasing astronomers from logarithmic tables, analysts from hand integrations, or topologists from tedious case splits, mathematicians did not sink into intellectual idleness as traditionalists feared. Instead, freed from carrying every computational brick by hand, they climbed to higher altitudes of structure, inventing category theory, algebraic topology, and global conceptual frameworks, even turning Brouwer's anti-formalist constructivism, via the Curry--Howard bridge, into the type-theoretic foundation of modern proof assistants.

Yet the twenty-first-century convergence of large-scale reasoning models, black-box conjecture discovery, and interactive proof assistants alters the geometry of that ancient cycle in a crucial respect. Every earlier tool stayed behind Lovelace's boundary: slide rules could not choose which triangles to measure, mainframes did not invent the discharging weights for planar maps, and proof assistants like Coq or HOL Light sat stubbornly passive until a human mathematician typed every intermediate lemma. Systems such as the Ramanujan Machine and DeepMind's knot-theory and representation-theory models surfaced patterns without proof, while neuro-symbolic architectures like AlphaGeometry and AlphaProof, followed by OpenAI's natural-language Olympiad and Erd\H{o}s unit-distance breakthroughs and Anthropic's million-line Lean formalizations of Fermat's Last Theorem and the Riemann Hypothesis, demonstrated that machines can now bridge distant mathematical subfields, synthesize novel constructions, and certify sprawling libraries at a scale no single human reader can inspect line by line.

Does that mean mathematics faces the obsolescence of the human thinker? Only if one accepts the very caricature of mathematics that Henri Poincar\'e and William Thurston fought so hard to dismantle: the illusion that mathematical life consists solely of turning given axioms into verified truth strings inside a fixed formal game. Formal validity is the floor of mathematics, never its ceiling. An automated prover or neural conjecture engine can optimize over an existing benchmark, approximate a PDE without classical convergence bounds, or close a technical sub-lemma inside an established language, yet it cannot by itself decide which questions illuminate a dark frontier, which new definitions carve complex phenomena at their natural joints, or why one theorem unlocks an entire landscape while ten thousand equally valid corollaries deserve oblivion.

Just as urgently, history warns us that technological shifts in mathematics are never purely philosophical; they are institutional, gendered, and political. From Galileo's unillustrated sector, nineteenth-century observatory computers, and Meiji Japan's legislative eradication of \textit{wasan} to Bletchley Park's decades of state secrecy, ENIAC's early programmers, and the 1980s Calculator Wars, mathematical instruments have repeatedly redistributed credit, secrecy, and pedagogical power. Contemporary machine-assisted proof confronts universities and the Global South with sharp questions of compute asymmetry, credit across massive formal libraries, open-source mathematical infrastructure, and classroom design: when students move from WolframAlpha and Photomath to generative AI assistants, Plato's fear of mistaking the appearance of wisdom for genuine understanding returns in urgent modern dress.

What remains beyond Lovelace's boundary, then, is not a shrinking enclave of mechanical puzzles too hard for silicon, but the enduring core of mathematical agency: taste, curiosity, conceptual architecture, semantic interpretation, and communal meaning. A proof verified in Lean achieves absolute formal security, yet only a mind that asks \textit{why}, and cares enough to unify fragmented facts into an intelligible human story, turns verified syntax (or a machine's opaque conjecture) into knowledge. The machine may increasingly propose the lemma and certify the step; the human mathematician remains the author of the question.

\chapter*{Comparative Chronology: The Cycle of Outsourcing and Redefinition}
\markboth{Comparative Chronology}{Comparative Chronology}
\addcontentsline{toc}{chapter}{Comparative Chronology}

\begin{samepage}
\section*{Chapter I (Antiquity (c. 4th--3rd c. BCE)) --- The Banishment of Organa}
\textbf{Disruption:} External notation (\textit{Phaedrus}), three-dimensional mechanical curves for doubling the cube (Archytas, Eudoxus, Menaechmus), and Archimedes's mechanical heuristics.\par\nopagebreak
\textbf{Core Anxiety:} Memory atrophy and ontological corruption: dragging eternal, incorporeal truth down into sensory matter and ``banausic'' manual contrivance.\par\nopagebreak
\textbf{Boundary Defended:} Pure intellective demonstration (nous and exhaustion) versus mechanical discovery (organa and physical statics).\par\nopagebreak
\textbf{New Equilibrium:} Euclid and Archimedes institutionalize the straightedge-and-compass canon, quarantining mechanical methods to private heuristics or applied engineering.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter II (Medieval \& Renaissance (820--1606)) --- Dust Boards, Counting Boards, and Forbidden Digits}
\textbf{Disruption:} Erasable dust boards vs. ink-and-paper Hindu-Arabic algorithms (al-Uql\={\i}dis\={\i}, 952), al-Q\={u}h\={\i}'s conic-tracing ``perfect compass'' and Islamicate motion geometry (10th--11th c.), Fibonacci (1202), Kerala Sanskrit verse and \textit{yukti} rationales (c. 1400--1530), Erhard Ratdolt's 1482 printed \textit{Elements}, Ming \textit{su\`anp\'an} (Cheng Dawei, 1592), and Galileo's sector (1606).\par\nopagebreak
\textbf{Core Anxiety:} Ephemerality, forgery, typographical drift, and loss of craft: written ciphers felt alterable compared with tactile counters, printed diagrams risked passive reading and multiplied errata, commercial abaci eclipsed rod algebra, and brass sectors bypassed geometry.\par\nopagebreak
\textbf{Boundary Defended:} Transparent tactile reckoning and live construction (dust boards, line-boards, oral \textit{yukti}, hand-drawn figures) versus standardized ink ciphers, printed commodities, and commercial instruments.\par\nopagebreak
\textbf{New Equilibrium:} Ink arithmetic, bead abaci, and printed mathematical texts triumph alongside errata audits, physical fold-out models, and workshop gatekeeping.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter III (17th--Early 18th c. (1614--1726)) --- The Death of Mental Virtue}
\textbf{Disruption:} Printed logarithm tables (Napier, 1614), slide rules (Oughtred, c. 1621), mechanical calculators (Pascal, 1642; Leibniz, 1673), and Leibniz's \textit{Calculemus} universal calculus (1666--1690) descending from Ramon Llull's \textit{Ars} (1308).\par\nopagebreak
\textbf{Core Anxiety:} Skill atrophy, moral laziness, and satirical hubris: turning scholars into mechanical jugglers who obtain answers without understanding ratios, or caricaturing automated reason in Jonathan Swift's Lagado Engine (1726).\par\nopagebreak
\textbf{Boundary Defended:} Instrument versus Demonstration: calculating devices as mere clerks beneath the philosophical dignity of reason.\par\nopagebreak
\textbf{New Equilibrium:} Acceptance of logarithmic tables and instruments in astronomy and navigation once foundational geometry is taught first.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter IV (17th--18th Centuries (1591--1734)) --- The Scab of Symbols and Ghosts of Quantities}
\textbf{Disruption:} Cartesian analytic geometry (1637), John Wallis's \textit{Arithmetica Infinitorum} (1655), Newtonian/Leibnizian infinitesimal calculus, and Tokugawa Japan's \textit{tenzan} algebra and \textit{sangaku} temple tablets (Seki Takakazu, c. 1683).\par\nopagebreak
\textbf{Core Anxiety:} Loss of intuitive geometric presence and public transparency: European critics feared symbolic shorthand hid logical contradictions, while Japanese \textit{wasan} lineages guarded algebraic technique in secret transmission (\textit{hiden}) behind public visual puzzles.\par\nopagebreak
\textbf{Boundary Defended:} Visible Euclidean magnitude versus algebraic formalism; finite ratios versus ``ghosts of departed quantities''; public \textit{sangaku} geometry versus secret \textit{wasan} notation.\par\nopagebreak
\textbf{New Equilibrium:} Calculus and symbolic analysis prevail before Cauchy--Weierstrass rigorization, while East Asian \textit{wasan} balances guild secrecy with public temple geometry.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter V (Long 19th Century (1790s--1886)) --- The Mechanization of Symbol and Logic}
\textbf{Disruption:} Gaspard de Prony's table factory (1790s), salaried women ``human computers'' at nineteenth-century observatories, Charles Babbage's table audits and Engines (1822--1837), George Boole's symbolic logic (1847/1854), Jakob Amsler's polar planimeter (1854), Li Shanlan's sinicized calculus (\textit{Daiweiji Shiji}, 1859), Jevons's Logic Piano (1869), Meiji Japan's \textit{Gakusei} decree (1872), and C. S. Peirce's electrical switching vision (1886).\par\nopagebreak
\textbf{Core Anxiety:} Clericalization, symbolic colonization, and encroachment on pure thought: routine reckoning became low-status gendered labor, machines threatened to annex reasoning itself, and European notation displaced indigenous Qing and Tokugawa traditions.\par\nopagebreak
\textbf{Boundary Defended:} Lovelace's Note G (1843) and East Asian notational sovereignty: machines execute any rule-bound analysis we order without originating truths, while imported \textit{y\={o}san} notation displaces indigenous symbolic systems.\par\nopagebreak
\textbf{New Equilibrium:} A century-long consensus separating mechanical execution from origination, alongside global adoption of Western mathematical notation (modified by Li Shanlan's Chinese nomenclature and Japan's classroom \textit{soroban}).\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter VI (Modern Foundations \& Mid-20th Century (1868--1966)) --- Shackles on the Inventor and the Decision Limit}
\textbf{Disruption:} Beltrami's non-Euclidean models (1868), Weierstrass's nowhere-differentiable curve (1872), Kronecker's finitism vs. Cantor (1886), Pasch \& Hilbert's diagram purge (1882--1899), \textit{Principia Mathematica} (1910--1913), Ramanujan's notebooks (1913--1920), \textit{Entscheidungsproblem} (1928), Bush's Differential Analyzer (1931) \& Lehmer's photoelectric sieve (1932), Turing's proof (1936), WPA human computers, Bletchley Park's Colossus (1943--1944) \& ENIAC (1945--1948), Monte Carlo (1949), Turing--Wilkinson error analysis, Lorenz chaos \& Moore's interval analysis (1948--1966), Logic Theorist (1956), and the G\"odel--Lucas--Penrose debate (1951--1989).\par\nopagebreak
\textbf{Core Anxiety:} Sterility, rigor vs. discovery, clerical stratification, state secrecy, finite-precision drift, and mind-vs-machine limits: Kronecker and Poincar\'e warned unconstructive infinities and logistic fettered invention; Hardy feared rigid formal machinery might crush Ramanujan's intuition; human computing rooms were gendered as clerical work; wartime secrecy hid Colossus from open science; rounding truncation triggered chaos; and G\"odelian anti-mechanists argued human insight surpasses any Turing algorithm.\par\nopagebreak
\textbf{Boundary Defended:} Intuitive discovery vs. formal syntax; spatial diagrams vs. uninterpreted axioms; continuous analysis vs. finite-precision instability; and conscious mathematical insight vs. algorithmic deduction.\par\nopagebreak
\textbf{New Equilibrium:} Acceptance of computability limits, backward error analysis, interval bounds, and chaos theory in numerical computing, migration from human computers to electronic hardware, and split between heuristic AI and formal logic.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter VII (1970s--1980s) --- The Crisis of Surveyability}
\textbf{Disruption:} IBM 360 mainframes and Appel \& Haken's Four Color Theorem proof (1976/1977), Wu Wenjun's polynomial mechanization of Euclidean geometry (1978), and the purely human 15,000-page Classification of Finite Simple Groups.\par\nopagebreak
\textbf{Core Anxiety:} Opaque truth and algorithmic displacement: silicon-assisted exhaustive checks, sprawling human collective proofs, and algebraic geometry elimination outstripped any single mind's surveyable synthetic intuition.\par\nopagebreak
\textbf{Boundary Defended:} A priori surveyable deduction versus empirical mainframe check and distributed human trust.\par\nopagebreak
\textbf{New Equilibrium:} Acceptance of computer-assisted proofs alongside ongoing debate over explanation vs. verification and vulnerability of mega-proofs.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter VIII (1980s--1990s) --- The ``Death of Proof'' Wars}
\textbf{Disruption:} Bourbaki-inspired ``New Math'' curricula, pocket calculators displacing slide-rule estimation (HP-35, 1972; NCTM \textit{An Agenda for Action}, 1980), Feigenbaum's calculator-borne universality (1975/1978) and Lanford's interval proof (1982), Computer Algebra Systems (Maple, Mathematica 1988), Sloane's \textit{Encyclopedia of Integer Sequences} (1973/1995) and PSLQ discovery (1995), probabilistic and interactive proofs (1977--1989), Mandelbrot's fractals (1982), and \textit{Experimental Mathematics} (1992).\par\nopagebreak
\textbf{Core Anxiety:} Loss of intuition, scale sense, and deductive certainty: critics feared both hyper-formal New Math axiomatics and electronic crutches eroded number sense and mental magnitude estimation, while randomized algorithms and numerical discovery threatened classical necessity.\par\nopagebreak
\textbf{Boundary Defended:} Speculative heuristics, statistical confidence, and classroom calculators versus strict drill and deduction: Jaffe--Quinn's ``theoretical mathematics'' versus Thurston's social epistemology.\par\nopagebreak
\textbf{New Equilibrium:} Coexistence of experimental discovery, interval-validated proofs, and probabilistic verification with community-vetted deductive proof, alongside permanent integration of classroom calculators.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter IX (2000s--2010s) --- The Tyranny of the Machine Referee}
\textbf{Disruption:} Pentium FDIV silicon defect (1994), autonomous EQP proving the Robbins Conjecture (1996/1997), Warwick Tucker's validated interval proof of the Lorenz attractor (2002), interactive theorem provers from Automath, Boyer--Moore (Nqthm), Mizar, and Edinburgh LCF to Coq, HOL Light, Isabelle, and Lean, Thomas Hales's Flyspeck Project (2003--2017), Shinichi Mochizuki's IUT/abc manuscripts (2012--2021), and the 200-terabyte Boolean Pythagorean Triples SAT proof (2016).\par\nopagebreak
\textbf{Core Anxiety:} Hardware fallibility, peer-review breakdown, bureaucratic pedantry, and un-surveyable scale: both idiosyncratic human proofs (IUT) and 200-terabyte SAT logs fracture communal verification.\par\nopagebreak
\textbf{Boundary Defended:} Formal validity versus aesthetic elegance: Erd\H{o}s's compact, luminous insight versus gigabyte-scale formal scripts and 200-terabyte SAT certificates.\par\nopagebreak
\textbf{New Equilibrium:} Dual standards of certainty: human peer review for conceptual significance, alongside small auditable formal kernels and certified SAT checkers for hyper-complex verification.\par\medskip
\end{samepage}

\begin{samepage}
\section*{Chapter X (2020s--Present) --- The Existential Mirror}
\textbf{Disruption:} Lean 4 \& Mathlib, the Liquid Tensor Experiment (2022), the Ramanujan Machine \& ML conjecture discovery (2021), AlphaGeometry \& AlphaProof (2024), OpenAI's IMO 2025 gold-standard proofs and May 2026 disproof of Erd\H{o}s's unit distance conjecture, Anthropic's Lean 4 formalizations of Fermat's Last Theorem (Sept. 2026) and the Riemann Hypothesis (Nov. 2026), and LLM classroom solvers.\par\nopagebreak
\textbf{Core Anxiety:} Obsolescence of creative insight, million-line formal opacity, and classroom deskilling: reasoning models connect distant subfields and autoformalize tens of millions of lines of Lean code faster than human communities can read them, while compute remains concentrated outside universities.\par\nopagebreak
\textbf{Boundary Defended:} Creative agency and intelligible mechanism versus automated discovery and verification: when machines crack open conjectures and pass formal kernels across 175,000 modules, what remains the mathematician's signature?\par\nopagebreak
\textbf{New Equilibrium:} An emerging division between AI-assisted formal verification, rigorous semantic auditing (Tao, Buzzard, Sutherland), and defense of human conceptual explanation, open academic compute, and foundational pedagogy.\par\medskip
\end{samepage}

\chapter*{Annotated Bibliography}
\markboth{Annotated Bibliography}{Annotated Bibliography}
\addcontentsline{toc}{chapter}{Annotated Bibliography}

\section*{Primary Sources (120)}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55em}
\interlinepenalty=10000
\hangindent=1.5em\hangafter=1\noindent\textbf{Plato (c. 370 BCE).} \textit{Phaedrus (274c--275b) \& Republic (Books VI--VII, 509d--527c)}. Athens (trans. H. N. Fowler \& P. Shorey, Loeb Classical Library, Harvard University Press).\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- Myth of Theuth and King Thamus on number, calculation, and external writing; \textit{Republic} VI--VII on intelligible forms vs. physical manipulation. Earliest surviving philosophical critique warning that external cognitive tools produce ``not memory, but reminding'' and degrade geometry toward craft.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Euclid of Alexandria (trans. Thomas L. Heath, 1908) (c. 300 BCE).} \textit{The Thirteen Books of the Elements (Book I, Postulates 1--3)}. Cambridge: Cambridge University Press (1908; reprint Dover, 1956).\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- Codifies canonical plane constructions solely via idealized straight lines and circles. Institutionalized the exclusion of marked-ruler (neusis) and mechanical curve-drawing tools from elementary Greek proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Archimedes of Syracuse (trans. T. L. Heath) (c. 250 BCE).} \textit{The Works of Archimedes (including Quadrature of the Parabola) \& The Method of Mechanical Theorems}. Cambridge: Cambridge University Press (1897; 1912 supplement).\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- The \textit{Method} (Letter to Eratosthenes) was rediscovered by J. L. Heiberg in 1906 within the Archimedes Palimpsest. Separates heuristic discovery via physical levers and indivisibles from formal geometric demonstration via exhaustion.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Plutarch (c. 100 CE).} \textit{Life of Marcellus (14.4--6) \& Quaestiones Convivales / Table Talk (VIII.2, 718e)}. Chaeronea (trans. Bernadotte Perrin \& E. L. Minar, Loeb Classical Library).\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- Recounts Plato's condemnation of Archytas, Eudoxus, and Menaechmus for using physical mechanical instruments (organa) in geometry. Documents the classical split between pure, incorporeal geometry and ``banausic'' manual contrivance.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{al-Uql\={\i}dis\={\i}, Ab\={u} al-\d{H}asan A\d{h}mad ibn Ibr\={a}h\={\i}m (trans. A. S. Saidan, 1978) (952 CE).} \textit{Kit\={a}b al-Fu\d{s}\={u}l f\={\i} al-\d{H}is\={a}b al-Hind\={\i} (The Book of Chapters on Hindu Arithmetic)}. Damascus (S\"uleymaniye Library, Yeni Cami MS 802, Istanbul; ed. \& trans. Ahmad Salim Saidan, \textit{The Arithmetic of al-Uql\={\i}dis\={\i}}, Dordrecht: D. Reidel, 1978).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Oldest surviving Arabic work on Hindu-Arabic computation; adapts erasable dust-board (takht) methods for ink and paper. Demonstrates early medieval awareness of how permanent writing alters ephemeral computational workflows and introduces decimal fractions.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Fibonacci (Leonardo of Pisa) (1202).} \textit{Liber Abaci (The Book of Calculation)}. Pisa (trans. Laurence E. Sigler, Springer, 2002).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Introduced Hindu-Arabic positional numerals (0--9) and written arithmetic algorithms to Latin Europe. Catalyzed the three-century conflict between traditional counting-board abacists and positional-cipher algorists.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Arte del Cambio (Guild of Money Changers, Florence) (1299).} \textit{Statuto dell'Arte del Cambio (Article CII: Prohibition of Hindu-Arabic Figures in Ledgers)}. Archivio di Stato di Firenze (\textit{Statuti dell'Arte del Cambio di Firenze (1299--1316)}, ed. Giulia Camerani Marri, Florence: Leo S. Olschki, 1955).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Mandated writing sums openly and in full by way of letters or Roman numerals in official guild account books; see also Dirk J. Struik (1968) and Karl Menninger (1969). Primary regulatory restriction on written abaco digits to preserve ledger legibility and guard against alteration.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Llull, Ramon (1308).} \textit{Ars generalis ultima \& Ars brevis}. Pisa \& Lyon (critical ed. Alois Madre, Raimundi Lulli Opera Latina, Turnhout: Brepols, 1986).\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Combinatorial logic employing concentric rotating paper wheels (volvelles) marked with alphabetic principles to generate deductive arguments mechanically. Early medieval ancestor of formal combinatorics and symbolic inference machines.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Euclid of Alexandria (Campanus of Novara text; printed by Erhard Ratdolt) (1482).} \textit{Preclarissimus liber elementorum Euclidis perspicacissimi}. Venice: Erhard Ratdolt.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- First printed edition of Euclid's \textit{Elements}, pioneering crisp marginal geometric diagrams alongside movable type. Transformed geometric figures from bespoke hand-drawn teaching aids into uniform, reproducible printed commodities.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Reisch, Gregor (1503).} \textit{Margarita Philosophica (Book IV: De Principiis Arithmeticae: Typus Arithmeticae)}. Freiburg im Breisgau: Johann Schott.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Encyclopedic university textbook featuring the allegorical woodcut of Boethius (algorist) vs. Pythagoras (abacist). Iconic visual witness to the transition from physical counting boards to written place-value algorithms.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Ries, Adam (1522).} \textit{Rechnung auff der linihen und Federn}. Erfurt: Matthes Maler.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Vernacular German arithmetic textbook teaching both counting-board lines and written quill computation. Demonstrates 16th-century pedagogical bridging between tactile counters and pen algorithms.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Jye\d{s}\d{t}hadeva (ed. \& trans. K. V. Sarma, with notes by K. Ramasubramanian, M. D. Srinivas, \& M. S. Sriram) (c. 1530).} \textit{Ga\d{n}ita-Yukti-Bh\={a}\d{s}\={a} (Rationales in Mathematical Astronomy)}. Kerala (Malayalam treatise; modern critical ed. \& trans., New Delhi: Hindustan Book Agency / Springer, 2008).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Presents systematic geometric and arithmetic rationales (yukti) for the infinite series and trigonometric methods of M\={a}dhava's Kerala school. Demonstrates how oral Sanskrit verse traditions paired compact computational rules with explicit prose explanations.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Recorde, Robert (1543).} \textit{The Grounde of Artes: Teachyng the Worke and Practise of Arithmetike}. London: Reynold Wolfe.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- First major mathematics textbook printed in English; structured as master--scholar dialogues. Taught both written Hindu-Arabic algorism and physical counter boards for merchants wary of pen-only reckoning.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Euclid of Alexandria (trans. Henry Billingsley; preface by John Dee) (1570).} \textit{The Elements of Geometrie of the most auncient Philosopher Euclide of Megara}. London: John Daye.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- First complete English Euclid, opening with John Dee's ``Mathematicall Praeface'' and featuring fold-out paper polyhedra in Book XI. Illustrates Renaissance efforts to preserve spatial tactility against the flatness of printed geometric pages.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Cheng Dawei (1592).} \textit{Su\`anf\v{a} T\v{o}ngz\={o}ng (General Source of Computational Methods)}. Ming Dynasty China (17 chapters).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Bestselling manual of commercial su\`anp\'an (bead abacus) calculation that bridged decimal rod traditions and everyday mercantile arithmetic. Marks the East Asian consolidation of the portable bead abacus over loose bamboo counting rods (suanchou).}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Galilei, Galileo (trans. Stillman Drake, 1978) (1606).} \textit{Le operazioni del compasso geometrico et militare}. Padua: Pietro Marinelli (Smithsonian / Burndy Library ed., 1978).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Printed in a guarded run of sixty copies without engravings of the brass sector itself. Illustrates early modern anxieties over intellectual property and turning complex geometry into mechanical lookup for untrained users.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Napier, John (1614).} \textit{Mirifici Logarithmorum Canonis Descriptio}. Edinburgh: Andrew Hart.\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- First treatise introducing logarithms to simplify astronomical and trigonometric computation. Paired with \textit{Rabdologiae} (1617), which introduced physical numbering rods (``Napier's bones'').}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Kepler, Johannes (1624).} \textit{Chilias Logarithmorum ad totidem numeros rotundos}. Marburg: Caspar Chemlin.\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Kepler's systematic tables and geometric derivation of logarithms used for the Rudolphine planetary tables. Celebrated Napier's tables as doubling the effective working life of astronomers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Oughtred, William (trans. William Forster) (1632).} \textit{The Circles of Proportion and the Horizontall Instrument}. London: Augustine Mathewes.\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Epistle Dedicatory to Sir Kenelm Digby, recording Oughtred's 1630 pedagogical defense of Demonstration over Instruments. Primary source for Oughtred's warning against turning students into ``doers of tricks, and as it were Juglers.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Descartes, Ren\'e (1637).} \textit{La G\'eom\'etrie (Appendix to Discours de la m\'ethode)}. Leiden: Ian Maire (trans. D. E. Smith \& M. L. Latham, Open Court, 1925).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Introduced systematic coordinate algebra for solving geometric constructions via polynomial equations. Sparked seventeenth-century anxieties over replacing visible Euclidean intuition with symbolic ink mechanics.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wallis, John (1655).} \textit{Arithmetica Infinitorum}. Oxford: Leon. Lichfield (dedication dated 1655; title page dated 1656).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Algebraic treatment of quadratures, fractional exponents, and infinite products. Target of Thomas Hobbes's polemic against replacing visual Euclidean geometry with symbolic analysis.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hobbes, Thomas (1656).} \textit{Six Lessons to the Professors of the Mathematics}. London: Andrew Crooke (English Works, ed. W. Molesworth, Vol. VII, 1845).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Defense of classical corporeal geometry against John Wallis and Seth Ward. Contains Hobbes's famous dismissal of Wallis's analytic treatise as ``covered over with a scab of symbols.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Leibniz, Gottfried Wilhelm (1666 / 1890).} \textit{Dissertatio de arte combinatoria \& De arte characteristica ad perficiendas scientias ratione nitentes}. Leipzig: Johann Samuel Heinsius (and \textit{Die philosophischen Schriften}, Vol. VII, ed. C. I. Gerhardt, Berlin: Weidmann, 1890, p. 200).\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Outlines a universal symbolic calculus (\textit{Characteristica universalis}) so conceptual disputes could be settled by saying \textit{``calculemus''} (``let us calculate''). Extends Ramon Llull's combinatorial wheels into the dream of a universal calculus of reason.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Pascal, Blaise (1670).} \textit{Pens\'ees de M. Pascal sur la religion et sur quelques autres sujets}. Paris: Guillaume Desprez.\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Posthumous edition; includes reflections on the arithmetical machine (Lafuma 741) and esprit de g\'eom\'etrie. Distinguishes mechanical calculation effects from human will and intuitive comprehension.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Leibniz, Gottfried Wilhelm (1685).} ``Machina arithmetica in qua non additio tantum et subtractio sed et multiplicatio nullo, divisio vero paene nullo animi labore peragantur.'' Manuscript, Gottfried Wilhelm Leibniz Bibliothek, Hanover (trans. in D. E. Smith, \textit{A Source Book in Mathematics}, 1929).\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Technical and philosophical defense of the Stepped Reckoner. Contains the classic dictum: ``It is unworthy of excellent men to lose hours like slaves in the labour of calculation...''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Newton, Isaac (1687).} \textit{Philosophi{\ae} Naturalis Principia Mathematica}. London: Jussu Societatis Regiae ac Typis Josephi Streater.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Recasts dynamical discoveries largely in synthetic Euclidean and Apollonian geometry rather than Cartesian algebra. Illustrates Newton's enduring philosophical preference for classical geometric insight over mechanical symbol manipulation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Swift, Jonathan (1726).} \textit{Travels into Several Remote Nations of the World (Gulliver's Travels), Part III, Chapter V}. London: Benjamin Motte.\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Satirizes the Grand Academy of Lagado's wooden ``Engine'' that mechanically cranks random word combinations to produce books without ``genius or study.'' Classic Enlightenment literary backlash against Llullian and Leibnizian dreams of mechanized discovery.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Berkeley, George (1734).} \textit{The Analyst: Or, A Discourse Addressed to an Infidel Mathematician}. London: J. Tonson.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Section XXXV exposes the logical paradox of vanishing increments in Newtonian fluxions. Source of the classic critique mocking infinitesimals as ``ghosts of departed quantities.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Cauchy, Augustin-Louis (1821).} \textit{Cours d'analyse de l'\'Ecole Royale Polytechnique (I\`ere Partie: Analyse alg\'ebrique)}. Paris: Debure fr\`eres.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Anchored continuity, convergence, and derivatives in rigorous limit inequalities. Key foundational step toward resolving Berkeley's 1734 logical critique of vanishing increments.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Babbage, Charles (1827).} \textit{Table of the Logarithms of the Natural Numbers, from 1 to 108,000}. London: J. Mawman.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Stereotyped logarithmic tables cross-checked against Callet, Hutton, Vega, and Taylor, catching printing errata corrected in later plates. Illustrates Babbage's meticulous audit of human typesetting and proofreading errors in mathematical tables.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Babbage, Charles (1837).} ``On the Mathematical Powers of the Calculating Engine.'' Unpublished manuscript (Museum of the History of Science, Oxford; printed in Brian Randell, \textit{The Origins of Digital Computers}, Springer, 1973).\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Formalized the architectural split between the Store (memory) and the Mill (processing). Foundational technical blueprint of the general-purpose Analytical Engine.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Lovelace, Augusta Ada (trans. \& notes on L. F. Menabrea) (1843).} ``Sketch of the Analytical Engine Invented by Charles Babbage, Esq., with Notes by the Translator.'' \textit{Taylor's Scientific Memoirs}, Vol. 3, pp. 666--731.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Seven extensive analytical notes signed ``A.A.L.''; Note G formulates the Bernoulli algorithm and ``Lady Lovelace's Objection.'' Establishes the 19th-century ontological boundary: machines ``have no pretensions whatever to originate anything.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Boole, George (1854).} \textit{An Investigation of the Laws of Thought, on Which Are Founded the Mathematical Theories of Logic and Probabilities}. London: Walton and Maberly.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Completes the algebraization of propositional and syllogistic logic begun in \textit{The Mathematical Analysis of Logic} (1847). Foundational bridge between human logical deduction and symbolic manipulation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Li, Shanlan (trans.), and Alexander Wylie (1859).} \textit{Daiweiji Shiji (Steps in Differential and Integral Calculus, after Elias Loomis) \& Daishuxue (Elements of Algebra, after Augustus De Morgan)}. Shanghai: Mohai Shuguan (Inkstone Press).\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- First Chinese-language treatises on analytical geometry, differential/integral calculus, and symbolic algebra; introduced bespoke Chinese characters and traditional \textit{ti\={a}n--d\`{\i}} variable notation. Demonstrated how Qing mathematicians negotiated symbolic autonomy rather than adopting Latin notation verbatim.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Babbage, Charles (1864).} \textit{Passages from the Life of a Philosopher}. London: Longman, Green, Longman, Roberts, \& Green.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Memoir detailing the conception of the Difference Engine (1821--1822) and Analytical Engine (1834--1837). Includes Babbage's account of error-riddled astronomical tables motivating mechanical calculation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Beltrami, Eugenio (1868).} ``Saggio di interpretazione della geometria non-euclidea.'' \textit{Giornale di Matematiche}, Vol. VI, pp. 284--322.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Models hyperbolic non-Euclidean geometry inside Euclidean space via pseudospherical surfaces of constant negative curvature. Proved relative consistency of non-Euclidean geometry while fracturing classical Euclidean spatial intuition.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Jevons, William Stanley (1870).} ``On the Mechanical Performance of Logical Inference.'' \textit{Philosophical Transactions of the Royal Society of London}, Vol. 160 (Part II), pp. 497--518.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Describes the 1869 ``Logic Piano'' (Logical Machine) automating Boolean inference. First physical calculating machine designed specifically for symbolic logic rather than arithmetic.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{du Bois-Reymond, Paul (1875).} ``Versuch einer Classification der willk\"urlichen Functionen reeller Argumente nach ihren Aenderungen in den kleinsten Intervallen.'' \textit{Journal f\"ur die reine und angewandte Mathematik} (\textit{Crelle's Journal}), Vol. 79, pp. 21--37.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- First published Karl Weierstrass's July 18, 1872 Berlin Academy example of a continuous, nowhere-differentiable real function. Demonstrated that geometric visual intuition could fail catastrophically in real analysis.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Pasch, Moritz (1882).} \textit{Vorlesungen \"uber neuere Geometrie}. Leipzig: B. G. Teubner.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Identified implicit order axioms omitted by Euclid (including Pasch's Axiom) and insisted geometric proof must rely strictly on explicit axioms rather than drawn diagrams. Inaugurated modern axiomatics by separating valid deduction from sensory spatial intuition.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hilbert, David (1888--1890).} ``Zur Theorie der algebraischen Gebilde (1888) \& \"Uber die Theorie der algebraischen Formen (1890).'' \textit{G\"ottinger Nachrichten} (1888), pp. 450--457; \textit{Mathematische Annalen}, Vol. 36 (1890), pp. 473--534.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Proves the Hilbert Basis Theorem via a non-constructive existential argument without explicitly constructing finite invariant generators. Provoked Paul Gordan's famous protest: ``Das ist nicht Mathematik. Das ist Theologie.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Heawood, Percy John (1890).} ``Map-Colour Theorem.'' \textit{Quarterly Journal of Pure and Applied Mathematics}, Vol. 24, pp. 332--338.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Exposes the flaw in Alfred Bray Kempe's 1879 purported proof of the Four Color Conjecture. Demonstrated how subtle planar counterexamples baffled hand-checked coloring proofs for decades.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Weber, Heinrich (1893).} ``Leopold Kronecker.'' \textit{Jahresbericht der Deutschen Mathematiker-Vereinigung}, Vol. 2, pp. 5--31.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Memorial memoir recording (p. 19) Kronecker's 1886 Berlin remark: ``Die ganzen Zahlen hat der liebe Gott gemacht, alles andere ist Menschenwerk.'' Primary witness to nineteenth-century finitist resistance against Cantor's transfinite set theory.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hilbert, David (1899).} \textit{Grundlagen der Geometrie (Foundations of Geometry)}. Leipzig: B. G. Teubner (with Otto Blumenthal's biography in \textit{Gesammelte Abhandlungen}, Vol. III, Berlin: Springer, 1935).\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Axiomatized Euclidean geometry without appeal to visual diagrams; Blumenthal (\textit{Gesammelte Abhandlungen} III, pp. 402--403) records Hilbert's remark about ``tables, chairs, and beer mugs.'' Completed the formalization of geometry into uninterpreted axioms manipulable by syntactic rules.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Poincar\'e, Henri (trans. Francis Maitland, 1914) (1908).} \textit{Science and Method (Science et M\'ethode)}. Paris: Ernest Flammarion (English ed., London: Thomas Nelson \& Sons, 1914).\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Book II, Chapter V (``The Latest Efforts of the Logicians'') attacks Louis Couturat and Peano's \textit{Formulaire}. Rejects claims that formal logistic grants invention wings, declaring: ``On the contrary I see in logistic only shackles for the inventor.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Whitehead, Alfred North, and Bertrand Russell (1910--1913).} \textit{Principia Mathematica (3 vols.)}. Cambridge: Cambridge University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Monumental symbolic reduction of arithmetic and set theory to logical axioms and formal inference rules. Served simultaneously as target for Poincar\'e's critique and benchmark corpus for 1950s theorem provers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Brouwer, L. E. J. (trans. Arnold Dresden) (1913).} ``Intuitionism and Formalism.'' \textit{Bulletin of the American Mathematical Society}, Vol. 20, No. 2 (November 1913), pp. 81--96.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- English translation of Brouwer's October 14, 1912 University of Amsterdam inaugural address launching foundational intuitionism. Rejected non-constructive formal existence proofs and the unrestricted law of the excluded middle over infinite domains.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hilbert, David, and Wilhelm Ackermann (1928).} \textit{Grundz\"uge der theoretischen Logik (Principles of Mathematical Logic)}. Berlin: Julius Springer.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Poses the Entscheidungsproblem (Decision Problem) for first-order predicate logic. Crystallized the twentieth-century quest for a universal mechanical decision procedure.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{G\"odel, Kurt (1931).} ``\"Uber formal unentscheidbare S\"atze der Principia Mathematica und verwandter Systeme I.'' \textit{Monatshefte f\"ur Mathematik und Physik}, Vol. 38, pp. 173--198.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Proves that consistent formal systems expressive enough for arithmetic contain undecidable true propositions. Announced in K\"onigsberg on September 7, 1930, the day before Hilbert's ``Wir m\"ussen wissen, wir werden wissen'' broadcast.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Bush, Vannevar (1931).} ``The differential analyzer. A new machine for solving differential equations.'' \textit{Journal of the Franklin Institute}, Vol. 212, No. 4 (October 1931), pp. 447--488.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- DOI: \href{https://doi.org/10.1016/S0016-0032(31)90616-9}{\nolinkurl{10.1016/S0016-0032(31)90616-9}}. Documents MIT's mechanical wheel-and-disk continuous analog integrator. Exemplified early twentieth-century outsourcing of differential equations to physical mechanical analogy.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Turing, Alan M. (1936).} ``On Computable Numbers, with an Application to the Entscheidungsproblem.'' \textit{Proceedings of the London Mathematical Society}, Series 2, Vol. 42, pp. 230--265.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Defines the universal Turing machine and proves the Entscheidungsproblem is unsolvable. Simultaneously laid the theoretical bedrock of digital computation and proved its fundamental decision limits.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Shannon, Claude E. (1938).} ``A Symbolic Analysis of Relay and Switching Circuits.'' \textit{Transactions of the American Institute of Electrical Engineers}, Vol. 57, No. 12, pp. 713--723.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Demonstrates that Boolean algebra governs electrical relay and switching circuits, extending Charles Sanders Peirce's 1886 proposal to Allan Marquand. Connected nineteenth-century symbolic logic directly to twentieth-century electronic circuit synthesis.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hardy, Godfrey Harold (1940).} \textit{Ramanujan: Twelve Lectures on Subjects Suggested by His Life and Work}. Cambridge: Cambridge University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Assesses Srinivasa Ramanujan's proof-free notebooks alongside the tension between his intuitive discovery methods and Cambridge standards of formal rigor. Illuminates the friction between unmechanized pattern intuition and European formal proof apparatus.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Turing, Alan M. (1948).} ``Rounding-off Errors in Matrix Processes.'' \textit{Quarterly Journal of Mechanics and Applied Mathematics}, Vol. 1, pp. 287--308.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Introduces matrix condition numbers to quantify how finite-precision floating-point rounding amplifies instability in linear systems. Foundational paper of modern numerical error analysis alongside von Neumann and Goldstine (1947).}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Metropolis, Nicholas, and Stanis{\l}aw Ulam (1949).} ``The Monte Carlo Method.'' \textit{Journal of the American Statistical Association}, Vol. 44, No. 247 (September 1949), pp. 335--341.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- DOI: \href{https://doi.org/10.1080/01621459.1949.10483310}{\nolinkurl{10.1080/01621459.1949.10483310}}. Formalizes statistical random sampling on electronic computers for deterministic physical and analytical problems. Pioneered alongside John von Neumann; traded closed-form exact derivation for computational stochastic experiments.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Turing, Alan M. (1950).} ``Computing Machinery and Intelligence.'' \textit{Mind}, Vol. 59, No. 236, pp. 433--460.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Section 6 directly addresses and rebuts ``Lady Lovelace's Objection.'' Argues that complex rule-bound machines routinely surprise their creators with unforeseen consequences.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{G\"odel, Kurt (1951 / 1995).} ``Some Basic Theorems on the Foundations of Mathematics and Their Implications.'' In \textit{Kurt G\"odel: Collected Works, Vol. III: Unpublished Essays and Lectures} (ed. Solomon Feferman et al.), Oxford: Oxford University Press (1995), pp. 304--323.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- 25th Josiah Willard Gibbs Lecture (delivered December 26, 1951); argues either the human mind surpasses any finite machine or absolutely unsolvable Diophantine problems exist. Foundational text for the twentieth-century G\"odelian anti-mechanist debate.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Newell, Allen, J. C. Shaw, and Herbert A. Simon (1957).} ``Empirical Explorations of the Logic Theory Machine: A Case Study in Heuristic.'' \textit{Proceedings of the Western Joint Computer Conference} (Los Angeles, February 1957), pp. 218--230.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Documents the Logic Theorist proving 38 of the first 52 theorems of Whitehead \& Russell's \textit{Principia Mathematica}. Pioneered heuristic search in AI while provoking Hao Wang's sharp algorithmic counter-demonstration.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wang, Hao (1960).} ``Toward Mechanical Mathematics.'' \textit{IBM Journal of Research and Development}, Vol. 4, No. 1 (January 1960), pp. 2--22.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Used clean sequent-calculus algorithms on an IBM 704 to prove over 350 \textit{Principia Mathematica} logic theorems in minutes. Contains Wang's famous critique of Newell, Shaw, and Simon: ``There is no need to kill a chicken with a butcher's knife...''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Lucas, J. R. (1961).} ``Minds, Machines and G\"odel.'' \textit{Philosophy}, Vol. 36, No. 137 (April 1961), pp. 112--127.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- DOI: \href{https://doi.org/10.1017/S0031819100057983}{\nolinkurl{10.1017/S0031819100057983}}. Argues that human minds can always recognize the truth of a consistent formal machine's unprovable G\"odel sentence. Ignited decades of philosophical debate over whether G\"odelian incompleteness refutes computational mechanism.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wilkinson, James H. (1963).} \textit{Rounding Errors in Algebraic Processes}. London: Her Majesty's Stationery Office / Englewood Cliffs, NJ: Prentice-Hall.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Systematizes backward error analysis for floating-point arithmetic, eigenvalues, and linear systems. Established rigorous mathematical guarantees for trusting finite-precision electronic arithmetic in continuous scientific computation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Lorenz, Edward N. (1963).} ``Deterministic Nonperiodic Flow.'' \textit{Journal of the Atmospheric Sciences}, Vol. 20, No. 2 (March 1963), pp. 130--141.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Demonstrates sensitive dependence on initial conditions after a rounded computer printout (0.506 vs. 0.506127) diverged completely. Landmark demonstration that microscopic finite-precision truncation can qualitatively alter continuous dynamical trajectories.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Moore, Ramon E. (1966).} \textit{Interval Analysis}. Englewood Cliffs, NJ: Prentice-Hall.\\[-0.2em]{\footnotesize\color{mutedink}Chapters VI, VIII \& IX --- Formalizes validated bounding-interval arithmetic to enclose machine rounding errors within rigorous numerical bounds. Supplied the foundation for computer-assisted proofs by Lanford (1982), Tucker (2002), and Hales.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Bishop, Errett (1967).} \textit{Foundations of Constructive Analysis}. New York: McGraw-Hill.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Rebuilds core real analysis, measure theory, and functional analysis using explicit constructive witnesses without non-constructive choice. Revived constructivism in a computational idiom that helped bridge intuitionistic proof and typed programming.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{de Bruijn, Nicolaas Govert (1970).} ``The Mathematical Language AUTOMATH, Its Usage, and Some of Its Extensions.'' In \textit{Symposium on Automatic Demonstration} (Versailles, December 1968), Springer \textit{Lecture Notes in Mathematics}, Vol. 125, pp. 29--61.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- DOI: \href{https://doi.org/10.1007/BFb0060623}{\nolinkurl{10.1007/BFb0060623}}. Introduces the first computer-based proof checker using typed lambda calculus and small kernel verification. Established the de Bruijn criterion and line-by-line book formalization behind modern proof assistants.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Thom, Ren\'e (1971).} ```Modern' Mathematics: An Educational and Philosophic Error?'' \textit{American Scientist}, Vol. 59, No. 6 (November--December 1971), pp. 695--699.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- English translation of ``Les math\'ematiques modernes : une erreur p\'edagogique et philosophique ?'' (1970). Influential critique from a Fields Medalist warning against sacrificing geometric meaning to Bourbaki-style school formalism.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Kline, Morris (1973).} \textit{Why Johnny Can't Add: The Failure of the New Math}. New York: St. Martin's Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Polemical indictment of 1960s Bourbaki-inspired ``New Math'' school curricula emphasizing set-theoretic abstraction over calculation and physical intuition. Captures the 1970s backlash against hyper-formalized school mathematics immediately preceding the 1980s Calculator Wars.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Sloane, N. J. A. (1973).} \textit{A Handbook of Integer Sequences}. New York: Academic Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Lexicographically indexed 2,372 integer sequences across mathematics and science, initiating the collection that became the OEIS. Transformed cross-subfield pattern matching into a systematic reference instrument.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Appel, Kenneth, Wolfgang Haken, and John Koch (1977).} ``Every Planar Map Is Four Colorable (Part I: Discharging; Part II: Reducibility).'' \textit{Illinois Journal of Mathematics}, Vol. 21, No. 3, pp. 429--567.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- DOIs: \href{https://doi.org/10.1215/ijm/1256049011}{\nolinkurl{10.1215/ijm/1256049011}} (Part I) \& \href{https://doi.org/10.1215/ijm/1256049012}{\nolinkurl{10.1215/ijm/1256049012}} (Part II). First major theorem whose proof relied essentially on large-scale computer verification (\textasciitilde{}1,200 CPU hours). Announced in 1976; reduced planar maps to 1,936 (later trimmed to 1,482) reducible configurations.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Solovay, Robert M., and Volker Strassen (1977).} ``A Fast Monte-Carlo Test for Primality.'' \textit{SIAM Journal on Computing}, Vol. 6, No. 1 (March 1977), pp. 84--85 (erratum Vol. 7, No. 1, p. 118, 1978).\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- DOI: \href{https://doi.org/10.1137/0206006}{\nolinkurl{10.1137/0206006}}. Introduces polynomial-time randomized primality testing with exponentially decaying error. Catalyzed debate over whether bounded-error probabilistic certification counts as mathematical proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wu, Wen-ts\"un (Wu Wenjun) (1978).} ``On the Decision Problem and the Mechanization of Theorem-Proving in Elementary Geometry.'' \textit{Scientia Sinica}, Vol. 21, No. 2, pp. 159--172.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Introduces Wu's characteristic-set polynomial elimination algorithm for mechanical Euclidean geometry proof, inspired in part by classical Chinese \textit{ti\={a}nyu\'ansh\`u} methods. Inaugurated modern mathematics mechanization in China while sparking debate over algebraic elimination vs. synthetic geometric insight.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Feigenbaum, Mitchell J. (1978).} ``Quantitative Universality for a Class of Nonlinear Transformations.'' \textit{Journal of Statistical Physics}, Vol. 19, No. 1, pp. 25--52.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Derives universal period-doubling scaling behavior originally glimpsed on an HP-65 programmable pocket calculator in 1975. Classic case where pocket computation uncovered a universal constant ahead of formal proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Tymoczko, Thomas (1979).} ``The Four-Color Problem and Its Philosophical Significance.'' \textit{The Journal of Philosophy}, Vol. 76, No. 2 (February 1979), pp. 57--83.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- DOI: \href{https://doi.org/10.2307/2025976}{\nolinkurl{10.2307/2025976}}. Argues computer-dependent proofs introduce empirical, fallible elements into mathematical epistemology.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Boyer, Robert S., and J Strother Moore (1979).} \textit{A Computational Logic}. New York: Academic Press (ACM Monograph Series).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Formalizes the Pure Lisp inductive theorem prover initiated in Edinburgh in 1971 (later succeeded by Nqthm) for recursive functions and program verification. Pioneered automated inductive reasoning alongside interactive proof checkers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Gordon, Michael J. C., Robin Milner, and Christopher P. Wadsworth (1979).} \textit{Edinburgh LCF: A Mechanised Logic of Computation}. Berlin \& Heidelberg: Springer-Verlag (\textit{Lecture Notes in Computer Science}, Vol. 78).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Introduced the ML metalanguage, proof tactics, and the abstract \textit{thm} kernel design guaranteeing proof soundness. Established the LCF kernel architecture inherited by HOL Light, Isabelle, and Lean.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Swart, Edward R. (1980).} ``The Philosophical Implications of the Four-Color Problem.'' \textit{The American Mathematical Monthly}, Vol. 87, No. 9, pp. 697--707.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Rejoins Tymoczko by comparing computer verification with extraordinarily long collaborative human proofs. Argues long human proofs and computer-checked proofs share collective epistemological fallibility.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Rabin, Michael O. (1980).} ``Probabilistic Algorithm for Testing Primality.'' \textit{Journal of Number Theory}, Vol. 12, No. 1, pp. 128--138.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- DOI: \href{https://doi.org/10.1016/0022-314X(80)90084-0}{\nolinkurl{10.1016/0022-314X(80)90084-0}}. Establishes the Miller--Rabin probabilistic test with error bound $\leq$ $4^{-k}$ after k independent trials. Cited by John Horgan (1993) as emblematic of mathematical truth verified with overwhelming probability rather than deterministic deduction.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Howard, William A. (1980).} ``The Formulae-as-Types Notion of Construction.'' In \textit{To H. B. Curry: Essays on Combinatory Logic, Lambda Calculus and Formalism} (ed. J. P. Seldin \& J. R. Hindley), London: Academic Press, pp. 479--490.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Circulated in manuscript in 1969; formalizes the Curry--Howard correspondence linking intuitionistic proofs and typed $\lambda$-terms. Supplies the theoretical bridge underlying dependent-type proof assistants such as Coq and Lean.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{National Council of Teachers of Mathematics (NCTM) (1980).} \textit{An Agenda for Action: Recommendations for School Mathematics of the 1980s}. Reston, VA: National Council of Teachers of Mathematics.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Recommendation 3 calls on schools to ``take full advantage of the power of calculators and computers at all grade levels.'' Triggered the 1980s ``Calculator Wars,'' including John Saxon's 1986 Washington convention picket and \textit{Wall Street Journal} protest.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Lanford, Oscar E., III (1982).} ``A Computer-Assisted Proof of the Feigenbaum Conjectures.'' \textit{Bulletin of the American Mathematical Society} (New Series), Vol. 6, No. 3 (May 1982), pp. 427--434.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Converted Ramon Moore's validated interval arithmetic into a rigorous renormalization proof of Feigenbaum's period-doubling universality. Early landmark marrying experimental dynamical intuition with interval-certified proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Mandelbrot, Benoit B. (1982).} \textit{The Fractal Geometry of Nature}. San Francisco: W. H. Freeman and Company.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Catalyzed computer-graphic exploration of recursive sets and chaotic boundaries. Demonstrated how computational visualization could uncover structures unseen by classical analysis.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Halmos, Paul R. (1985).} \textit{I Want to Be a Mathematician: An Automathography}. New York: Springer-Verlag.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Philosophical memoir reflecting on mathematical discovery, trial and error, and intuition. Source of Chapter VIII's epigraph arguing mathematics is driven by experimentation and guesswork before formal proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Saxon, John (1986).} ``Classroom Calculators Add to Math Illiteracy.'' \textit{The Wall Street Journal} (May 16, 1986), following the April 1986 NCTM Convention protest.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Traditionalist rebuttal to NCTM's endorsement of calculators at all elementary and secondary grade levels. Exemplifies twentieth-century pedagogical backlash echoing Oughtred's 1630 fear of premature instruments.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Chou, Shang-Ching (1988).} \textit{Mechanical Geometry Theorem Proving}. Dordrecht: D. Reidel / Kluwer Academic Publishers (Mathematics and Its Applications, Vol. 41).\\[-0.2em]{\footnotesize\color{mutedink}Chapters VII \& X --- Expands Wu Wenjun's characteristic-set method to mechanically verify hundreds of non-trivial Euclidean geometry theorems. Supplied the classic symbolic-algebraic geometry baseline referenced by later neuro-symbolic provers such as AlphaGeometry (2024).}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Goldwasser, Shafi, Silvio Micali, and Charles Rackoff (1989).} ``The Knowledge Complexity of Interactive Proof Systems.'' \textit{SIAM Journal on Computing}, Vol. 18, No. 1 (February 1989), pp. 186--208 (preliminary version in STOC 1985).\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- DOI: \href{https://doi.org/10.1137/0218012}{\nolinkurl{10.1137/0218012}}. Defines interactive proofs and zero-knowledge proofs using randomized challenge--response protocols. Redefined proof from a static written artifact to a probabilistic, interactive verification protocol.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Penrose, Roger (1989).} \textit{The Emperor's New Mind: Concerning Computers, Minds, and the Laws of Physics}. Oxford: Oxford University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Argues from G\"odelian incompleteness that authentic mathematical insight is non-algorithmic and cannot be reduced to Turing computation. Major twentieth-century revival of the G\"odel--Lucas anti-mechanist challenge to strong AI.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Jaffe, Arthur, and Frank Quinn (1993).} ``Theoretical Mathematics: Toward a Cultural Synthesis of Mathematics and Theoretical Physics.'' \textit{Bulletin of the American Mathematical Society}, Vol. 29, No. 1, pp. 1--13.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Proposes distinguishing speculative/heuristic mathematics from formally proved results. Sparked the landmark 1993--1994 AMS \textit{Bulletin} debate on rigor and intuition.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Horgan, John (1993).} ``The Death of Proof.'' \textit{Scientific American}, Vol. 269, No. 4 (October 1993), pp. 92--103.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- DOI: \href{https://doi.org/10.1038/scientificamerican1093-92}{\nolinkurl{10.1038/scientificamerican1093-92}}. Popularized claims that computer visualization, probabilistic checks, and length threatened classical proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Thurston, William P. (1994).} ``On Proof and Progress in Mathematics.'' \textit{Bulletin of the American Mathematical Society}, Vol. 30, No. 2 (April 1994), pp. 161--177.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Direct rejoinder to Jaffe and Quinn, centering human understanding and social verification. Classic articulation of mathematics as communal sense-making rather than formal string production.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Levy, Silvio, Delle Maxwell, and Tamara Munzner (1994).} \textit{Outside In (Computer Animation \& Companion Guide)}. Minneapolis: The Geometry Center, University of Minnesota / A K Peters.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Visualizes William Thurston's corrugations method for Smale's topological sphere eversion. Landmark demonstration of computer graphics conveying counterintuitive geometric proofs.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Nicely, Thomas R. (1994).} ``Bug in the Pentium FPU (Technical Dispatch on Twin Prime Reciprocal Computations).'' Electronic dispatch from Lynchburg College (October 30, 1994).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Documents the Intel Pentium floating-point division (FDIV) lookup-table flaw discovered while computing Brun's constant over twin primes. Provided empirical proof that commercial silicon hardware can silently invalidate high-precision mathematical computations.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Epstein, David B. A., and Silvio Levy (1995).} ``Experimentation and Proof in Mathematics.'' \textit{Notices of the American Mathematical Society}, Vol. 42, No. 6, pp. 670--674.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Defends the founding of \textit{Experimental Mathematics} (1992) as complementary to deductive proof. Articulates editorial standards for peer-reviewed computational exploration.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Sloane, N. J. A., and Simon Plouffe (1995).} \textit{The Encyclopedia of Integer Sequences}. San Diego, CA: Academic Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Expanded the 1973 handbook to 5,487 sequences immediately before moving the archive online as the OEIS in 1996. Catalyzed the digital communal index of integer sequences across number theory and combinatorics.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Robertson, Neil, Daniel P. Sanders, Paul Seymour, and Robin Thomas (1997).} ``The Four-Colour Theorem.'' \textit{Journal of Combinatorial Theory, Series B}, Vol. 70, No. 1, pp. 2--44.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Streamlined the unavoidable set to 633 configurations while retaining computer reducibility verification. Fixed minor errors in Appel--Haken while confirming that human surveyability remained elusive.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Bailey, David H., Peter B. Borwein, and Simon Plouffe (1997).} ``On the Rapid Computation of Various Polylogarithmic Constants.'' \textit{Mathematics of Computation}, Vol. 66, No. 218 (April 1997), pp. 903--913.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Presents the hexadecimal BBP digit-extraction series for $\pi$ discovered in 1995 using Helaman Ferguson's PSLQ integer-relation algorithm. Demonstrated how numerical search algorithms could uncover unexpected exact analytic identities.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{McCune, William (1997).} ``Solution of the Robbins Problem.'' \textit{Journal of Automated Reasoning}, Vol. 19, No. 3 (October 1997), pp. 263--276.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- DOI: \href{https://doi.org/10.1023/A:1005843212881}{\nolinkurl{10.1023/A:1005843212881}}. Documents EQP's October 1996 autonomous equational proof that every Robbins algebra is Boolean. First celebrated open algebraic conjecture solved autonomously by a theorem-proving program without human lemmas.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Weber, Matthias (1998).} ``On the Horgan Minimal Non-Surface.'' \textit{Calculus of Variations and Partial Differential Equations}, Vol. 7, pp. 373--379.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Rigorously proved the non-existence of the deceptive computer-rendered ``Horgan surface'' named by Hoffman and Karcher. Ironic coda to the 1993 ``Death of Proof'' controversy.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Tucker, Warwick (2002).} ``A Rigorous ODE Solver and Smale's 14th Problem.'' \textit{Foundations of Computational Mathematics}, Vol. 2, No. 1, pp. 53--117.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Combined normal-form theory, Poincar\'e maps, and validated interval arithmetic to prove rigorously that the Lorenz equations harbor a robust strange attractor. Resolved forty years of uncertainty over whether Lorenz's 1963 trajectories reflected chaos or floating-point noise.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Aschbacher, Michael (2004).} ``The Status of the Classification of the Finite Simple Groups.'' \textit{Notices of the American Mathematical Society}, Vol. 51, No. 7 (August 2004), pp. 736--740.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Reviews the \textasciitilde{}10,000--15,000-page distributed proof, Jean-Pierre Serre's skepticism, and the 2004 Aschbacher--Smith volumes closing the quasithin gap. Documents how purely human mathematics broke single-mind surveyability independently of computers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hales, Thomas C. (2005).} ``A Proof of the Kepler Conjecture.'' \textit{Annals of Mathematics}, Vol. 162, No. 3, pp. 1065--1185.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Published with an unprecedented editorial note after referees reported 99\% certainty. Catalyzed the eleven-year Flyspeck formalization effort.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Gonthier, Georges (2008).} ``Formal Proof---The Four-Color Theorem.'' \textit{Notices of the American Mathematical Society}, Vol. 55, No. 11, pp. 1382--1393.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Reports the complete 2005 formalization of the Four Color Theorem inside the Coq proof assistant. Eliminated the Appel--Haken software trust gap via an independent small formal kernel.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hales, Thomas C. (2008).} ``Formal Proof.'' \textit{Notices of the American Mathematical Society}, Vol. 55, No. 11, pp. 1370--1380.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Surveys the philosophy and architecture of interactive theorem provers and small auditable kernels. Describes kernel-verification regress as ``a rather manageable regress.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Voevodsky, Vladimir (2014).} ``The Origins and Motivations of Univalent Foundations.'' \textit{The Institute Letter}, Institute for Advanced Study (Summer 2014).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Autobiographical account of errors in peer-reviewed cohomology proofs motivating computer verification in Coq. Argues human refereeing breaks down on dense technical papers relying on author reputation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Heule, Marijn J. H., Oliver Kullmann, and Victor W. Marek (2016).} ``Solving and Verifying the Boolean Pythagorean Triples Problem via Cube-and-Conquer.'' \textit{Theory and Applications of Satisfiability Testing -- SAT 2016} (Springer LNCS Vol. 9710), pp. 228--245.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- DOI: \href{https://doi.org/10.1007/978-3-319-40970-2_15}{\nolinkurl{10.1007/978-3-319-40970-2_15}}. Proves 1 through 7,825 cannot be two-colored without a monochromatic Pythagorean triple via a 200 TB DRAT proof (68 GB compressed). Established a physical scale record for machine-checkable proofs far beyond human inspection.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Hales, Thomas, et al. (22 authors) (2017).} ``A Formal Proof of the Kepler Conjecture.'' \textit{Forum of Mathematics, Pi}, Vol. 5, e2, pp. 1--29.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- DOI: \href{https://doi.org/10.1017/fmp.2017.1}{\nolinkurl{10.1017/fmp.2017.1}}. Formalizes the Flyspeck Project in HOL Light and Isabelle. Definitive resolution of the 1998 Kepler proof's ``99\% certainty'' referee impasse.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Scholze, Peter, and Jakob Stix (2018).} ``Why abc is still a conjecture.'' Circulated mathematical manuscript (August 2018).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Identifies an alleged gap in Corollary 3.12 of Shinichi Mochizuki's Inter-universal Teichm\"uller Theory. Crystallized the breakdown of communal consensus over an un-computerized, 500-page technical argument.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Raissi, Maziar, Paris Perdikaris, and George Em Karniadakis (2019).} ``Physics-informed neural networks: A deep learning framework for solving forward and inverse problems involving nonlinear partial differential equations.'' \textit{Journal of Computational Physics}, Vol. 378 (February 2019), pp. 686--707.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Introduces neural-network PDE solvers trained via automatic differentiation against physical residuals. Illustrates modern black-box approximation of continuous physical systems without classical finite-element error guarantees.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Buzzard, Kevin (2020).} ``Proving Theorems with Computers.'' \textit{Notices of the American Mathematical Society}, Vol. 67, No. 11 (December 2020), pp. 1791--1799.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- DOI: \href{https://doi.org/10.1090/noti2177}{\nolinkurl{10.1090/noti2177}}. Outlines how Lean and formal math libraries reshape collaboration and comprehension in pure mathematics. Supplemented by Buzzard's Xena Project verification audits of AI-generated Lean proofs.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{de Moura, Leonardo, and Sebastian Ullrich (2021).} ``The Lean 4 Theorem Prover and Programming Language.'' \textit{Automated Deduction -- CADE 28} (Springer LNCS Vol. 12699), pp. 625--635.\\[-0.2em]{\footnotesize\color{mutedink}Chapters IX \& X --- DOI: \href{https://doi.org/10.1007/978-3-030-79876-5_37}{\nolinkurl{10.1007/978-3-030-79876-5_37}}. System description introducing Lean 4's extensible architecture and performance. Establishes the technical foundation for Mathlib and AI-guided formal proof systems such as AlphaProof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Mochizuki, Shinichi (2021).} ``Inter-universal Teichm\"uller Theory I--IV.'' \textit{Publications of the Research Institute for Mathematical Sciences (RIMS)}, Vol. 57, Nos. 1--2.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Four-part treatise (preprints posted 2012) exceeding 500 pages purporting to prove the abc conjecture without computer code. Triggered a decade-long verification impasse between Kyoto defenders and critics such as Scholze and Stix.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Raayoni, Gal, Shahar Gottlieb, Yahel Manor, Ido Kaminer, et al. (2021).} ``Generating conjectures on fundamental constants with the Ramanujan Machine.'' \textit{Nature}, Vol. 590 (February 2021), pp. 67--73.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Automated search algorithms led by Ido Kaminer's Technion group discovered novel continued-fraction conjectures for $\pi$, e, and Catalan's constant. Exemplifies black-box mathematical discovery that yields true-looking formulas without proofs or mechanisms.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Davies, Alex, Petar Veli\v{c}kovi\'c, Andr\'as Juh\'asz, Marc Lackenby, Geordie Williamson, et al. (2021).} ``Advancing mathematics by guiding human intuition with AI.'' \textit{Nature}, Vol. 600 (December 2021), pp. 70--74.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- DeepMind collaboration surfacing new conjectures linking knot-theory invariants and Kazhdan--Lusztig polynomials. Shows statistical attribution maps acting as heuristic guides rather than formal theorem provers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Scholze, Peter (2022).} ``Liquid Tensor Experiment.'' \textit{Experimental Mathematics}, Vol. 31, No. 2, pp. 349--354.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- DOI: \href{https://doi.org/10.1080/10586458.2021.1926016}{\nolinkurl{10.1080/10586458.2021.1926016}}. Reports the successful Lean formalization (led by Johan Commelin) of a frontier theorem in condensed mathematics. Marked a turning point in pure mathematicians trusting proof assistants on contemporary research.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Trinh, Trieu H., Yuhuai Wu, Quoc V. Le, He He, and Thang Luong (2024).} ``Solving Olympiad Geometry without Human Demonstrations.'' \textit{Nature}, Vol. 625 (January 2024), pp. 476--482.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- DOI: \href{https://doi.org/10.1038/s41586-023-06747-5}{\nolinkurl{10.1038/s41586-023-06747-5}}. Introduces AlphaGeometry. Demonstrated neural synthesis of auxiliary points paired with a symbolic deduction engine.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Google DeepMind AlphaProof \& AlphaGeometry Teams (2024).} ``AI Achieves Silver-Medal Standard Solving International Mathematical Olympiad Problems.'' Google DeepMind Technical Report / Announcement (July 25, 2024).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- AlphaProof (AlphaZero + Lean 4) and AlphaGeometry 2 scored 28/42 at IMO 2024. First AI system to achieve medal-level formal proof performance at the International Mathematical Olympiad.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Tao, Terence (2025).} ``Machine-Assisted Proof.'' \textit{Notices of the American Mathematical Society}, Vol. 72, No. 1 (January 2025), pp. 6--13.\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- DOI: \href{https://doi.org/10.1090/noti3041}{\nolinkurl{10.1090/noti3041}}. Based on his Joint Mathematics Meetings Colloquium Lectures; examines AI, Lean formalization, and collaborative proof. Articulates how formalization and AI alter the scale and division of labor in contemporary mathematics.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wei, Alexander, Sheryl Hsu, Noam Brown, and OpenAI Reasoning Team (2025).} \textit{IMO 2025 Experimental Reasoning Model Proofs (35/42 Gold-Medal Standard)}. OpenAI Public Proof Archive (openai-imo-2025-proofs, July 2025).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Solved 5 of 6 problems on the 2025 International Mathematical Olympiad in natural language without external tools, graded independently by three former IMO gold medalists. Demonstrated Olympiad gold-level mathematical proof generation via test-time compute scaling without formal theorem provers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Alon, Noga, Thomas F. Bloom, W. T. Gowers, Daniel Litt, Will Sawin, Arul Shankar, Jacob Tsimerman, Victor Wang, and Melanie Matchett Wood (2026).} \textit{Remarks on the disproof of the unit distance conjecture}. arXiv:2605.20695 (May 2026).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Human-verified exposition and reflections on OpenAI's autonomous counterexample disproving Paul Erd\H{o}s's 1946 planar unit distance conjecture via Golod--Shafarevich class field towers. Documents how an AI reasoning model connected algebraic number theory to discrete geometry to crack an eighty-year-old open problem.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Sawin, Will (2026).} \textit{An explicit lower bound for the unit distance problem}. arXiv:2605.20579 (May 2026).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Refines the Golod--Shafarevich CM-field lattice construction building on OpenAI's disproof to establish an explicit lower-bound exponent of 1.014. Illustrates rapid human refinement and sharpening of an AI-originated research breakthrough.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Buzzard, Kevin (2026).} \textit{FLT: Anthropic has beaten me to it}. Xena Project / Imperial College London (September 4, 2026).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- Evaluates Anthropic's 13-million-line Lean 4 formalization of Fermat's Last Theorem (following Darmon--Diamond--Taylor) verified with Lean FRO's \textit{comparator} and \textit{nanoda}. Distinguishes automated formalization ``written to be checked rather than read'' from human-oriented Mathlib libraries.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Alp\"oge, Levent (with Anthropic / Claude) (2026).} \textit{Formalization of the Riemann Hypothesis and Generalized Riemann Hypothesis in Lean 4}. Lean 4 Release \& Verification Records by Lean FRO, Mathlib Initiative, and Andrew Sutherland (November 2026).\\[-0.2em]{\footnotesize\color{mutedink}Chapter X --- 17.4-million-line Lean 4 formalization across 175,000 files using Fourier-analytic and function-field transport methods, followed by Luke Sernau's 300,000-line refactoring. Audited by independent kernels (\textit{nanoda}, \textit{con-leche}, \textit{con-ron}) and \textit{comparator}, highlighting the gap between formal validity and human digestion.}\par
\endgroup

\section*{Secondary Scholarship (28)}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55em}
\interlinepenalty=10000
\hangindent=1.5em\hangafter=1\noindent\textbf{Cajori, Florian (1909).} \textit{A History of the Logarithmic Slide Rule and Allied Instruments}. New York: Engineering News Publishing Co..\\[-0.2em]{\footnotesize\color{mutedink}Chapter III --- Historical reconstruction of Gunter, Oughtred, Wingate, and Delamain priority disputes. Documents early modern tensions over teaching instruments vs. pure geometry.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Heath, Thomas L. (1921).} \textit{A History of Greek Mathematics (2 vols.)}. Oxford: Clarendon Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- Standard historical survey of classical Greek geometry, the Delian cube problem, and Archimedes. Clarifies the distinction between plane, solid, and mechanical constructions across Greek mathematical treatises.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wittgenstein, Ludwig (ed. G. H. von Wright, R. Rhees, G. E. M. Anscombe) (1956).} \textit{Remarks on the Foundations of Mathematics}. Oxford: Basil Blackwell.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Part III formulates the philosophical requirement of proof surveyability (\"Ubersichtlichkeit). Widely cited in the 1970s debate over computer-assisted proofs.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Menninger, Karl (trans. Paul Broneer) (1969).} \textit{Number Words and Number Symbols: A Cultural History of Numbers}. Cambridge, MA: MIT Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Comprehensive history of counting boards, Roman numerals, and the 1299 Florence ban on Arabic ciphers. Essential secondary source on the Abacist--Algorist transition and European merchant bookkeeping.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Eisenstein, Elizabeth L. (1979).} \textit{The Printing Press as an Agent of Change: Communications and Cultural Transformations in Early-Modern Europe}. Cambridge: Cambridge University Press (2 vols.).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Examines how movable type standardized mathematical tables and diagrams while creating new concerns over typographical errata. Provides foundational context for the transition from manuscript copying to printed Euclidean editions and ephemerides.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Rossiter, Margaret W. (1982).} \textit{Women Scientists in America: Struggles and Strategies to 1940}. Baltimore, MD: Johns Hopkins University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Documents the recruitment of women as salaried ``human computers'' in nineteenth-century astronomical observatories such as Harvard. Demonstrates how mathematical reckoning was organized as gendered clerical labor prior to electronic machinery.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Albers, Donald J., and Gerald L. Alexanderson (eds.) (1985).} \textit{Mathematical People: Profiles and Interviews}. Boston: Birkh\"auser.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VII --- Contains Albers's 1982 interview with Paul Halmos on the Four Color Theorem. Preserves Halmos's skepticism regarding un-explanatory computer proofs.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Swetz, Frank J. (1987).} \textit{Capitalism and Arithmetic: The New Math of the 15th Century}. La Salle, IL: Open Court.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Analyzes Renaissance Italian \textit{Treviso Arithmetic} (1478) and commercial resistance to positional notation. Documents how mercantile accounting practices mediated the adoption of pen arithmetic.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Grattan-Guinness, Ivor (1990).} ``Work for the Hairdressers: The Production of de Prony's Logarithmic and Trigonometric Tables.'' \textit{IEEE Annals of the History of Computing}, Vol. 12, No. 3, pp. 177--185.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Historical account of Gaspard de Prony's three-tier table factory in revolutionary Paris. Documents how Adam Smith's division of labor shaped nineteenth-century mechanized calculation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Rashed, Roshdi (1993).} \textit{G\'eom\'etrie et dioptrique au Xe si\`ecle : Ibn Sahl, al-Q\={u}h\={\i} et Ibn al-Haytham}. Paris: Les Belles Lettres (Collection \textit{Sciences et Philosophie Arabes -- Textes et \'Etudes}).\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Edits and analyzes tenth- and eleventh-century Arabic treatises on Ab\={u} Sahl al-Q\={u}h\={\i}'s conic-tracing ``perfect compass'' (\textit{al-birk\={a}r al-t\={a}mm}), al-Sijz\={\i}, and Ibn al-Haytham. Primary scholarly study documenting medieval Islamic debates over continuous kinematic motion in geometry.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Sasaki, Chikara (1994).} ``The Adoption of Western Mathematics in Meiji Japan, 1853--1903.'' In \textit{The Intersection of History and Mathematics} (ed. Chikara Sasaki, Mitsuo Sugiura, \& Joseph W. Dauben), Basel: Birkh\"auser, pp. 165--186.\\[-0.2em]{\footnotesize\color{mutedink}Chapter V --- Documents the institutional displacement of Tokugawa \textit{wasan} by Western mathematics (\textit{y\={o}san}) following Japan's 1872 \textit{Gakusei} educational decree. Traces how Meiji state curriculum reform ended formal \textit{wasan} teaching while preserving the \textit{soroban} abacus as practical computation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Martzloff, Jean-Claude (trans. Stephen S. Wilson) (1997).} \textit{A History of Chinese Mathematics}. Berlin \& Heidelberg: Springer-Verlag (orig. French ed., Masson, 1987).\\[-0.2em]{\footnotesize\color{mutedink}Chapters II \& V --- Surveys counting-rod algebra, the Ming shift to su\`anp\'an abacus manuals, and Cheng Dawei's \textit{Su\`anf\v{a} T\v{o}ngz\={o}ng} (1592). Clarifies how commercial bead calculation coexisted with and eventually overshadowed rod-calculus traditions.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Aigner, Martin, and G\"unter M. Ziegler (1998).} \textit{Proofs from THE BOOK}. Berlin \& Heidelberg: Springer (6th ed. 2018).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Anthology of concise, aesthetically supreme proofs dedicated to Paul Erd\H{o}s. Articulates the human aesthetic benchmark against which sprawling formal scripts are measured.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Jesseph, Douglas M. (1999).} \textit{Squaring the Circle: The War Between Hobbes and Wallis}. Chicago: University of Chicago Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Full historical and philosophical analysis of Thomas Hobbes's assault on John Wallis's symbolic analysis. Shows how seventeenth-century disputes over algebra hinged on competing visions of mathematical rigor and visibility.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Light, Jennifer S. (1999).} ``When Computers Were Women.'' \textit{Technology and Culture}, Vol. 40, No. 3 (July 1999), pp. 455--483.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Reconstructs how wartime ballistics human computers became ENIAC's first programmers while programming was initially coded as clerical work. Essential scholarship on the gendered continuity between human-computing rooms and early stored-program computing.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{MacKenzie, Donald (2001).} \textit{Mechanizing Proof: Computing, Risk, and Trust}. Cambridge, MA: MIT Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapters VII \& IX --- Sociological and historical study of formal verification, Appel--Haken, and automated proof communities. Essential secondary synthesis tracing trust migration from human referees to machine kernels.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Grier, David Alan (2005).} \textit{When Computers Were Human}. Princeton, NJ: Princeton University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapters V \& VI --- History of organized human computation from astronomical almanacs to Gertrude Blanch and the WPA Mathematical Tables Project (1938--1948). Reveals how human mathematical labor was mechanized into standardized workflows prior to electronic computers.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Matuszewski, Roman, and Piotr Rudnicki (2005).} ``Mizar: The First 30 Years.'' \textit{Mechanized Mathematics and Its Applications}, Vol. 4, No. 1, pp. 3--24.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Chronicles Andrzej Trybulec's 1973 Warsaw inception of the Mizar proof language and its library of formalized mathematics. Documents early European efforts to design readable human-facing formal mathematical prose.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Biagioli, Mario (2006).} \textit{Galileo's Instruments of Credit: Telescopes, Images, Secrecy}. Chicago: University of Chicago Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Analyzes Galileo's deliberate omission of diagrams in the 1606 \textit{Compasso} manual and the Capra dispute. Explains how early modern instruments balanced public prestige, secrecy, and pedagogical authority.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Copeland, B. Jack (ed.) (2006).} \textit{Colossus: The Secrets of Bletchley Park's Code-Breaking Computers}. Oxford: Oxford University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VI --- Collects technical reconstructions and testimonies by Tommy Flowers, cryptanalysts, and historians on the Lorenz-cipher Colossus computers and post-war secrecy. Establishes the decades-long impact of wartime classification on the public history of electronic digital computation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{MacKenzie, Donald (2006).} \textit{An Engine, Not a Camera: How Financial Models Shape Markets}. Cambridge, MA: MIT Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- Analyzes how mathematical pricing models and opaque computational calibrations became embedded inside modern financial markets. Extends the epistemic history of applied mathematical models beyond pure academic proof.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Stoll, Cliff (2006).} ``When Slide Rules Ruled.'' \textit{Scientific American}, Vol. 294, No. 5 (May 2006), pp. 80--87.\\[-0.2em]{\footnotesize\color{mutedink}Chapter VIII --- DOI: \href{https://doi.org/10.1038/scientificamerican0506-80}{\nolinkurl{10.1038/scientificamerican0506-80}}. Chronicles the 1972 HP-35 disruption, Keuffel \& Esser's 1975--1976 slide-rule exit, and the mental decimal-point estimation built into analog scales. Illuminates how digital calculators eliminated the cognitive habit of order-of-magnitude pre-estimation.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Wiedijk, Freek (ed.) (2006).} \textit{The Seventeen Provers of the World}. Berlin \& Heidelberg: Springer (Lecture Notes in Computer Science, Vol. 3600).\\[-0.2em]{\footnotesize\color{mutedink}Chapter IX --- Benchmarks 17 proof assistants on the irrationality of $\sqrt{2}$ and discusses the ``De Bruijn factor.'' Quantifies the formalization expansion ratio between informal human proofs and machine-checked scripts.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Netz, Reviel, and William Noel (2007).} \textit{The Archimedes Codex: How a Medieval Prayer Book Is Revealing the True Genius of Antiquity's Greatest Scientist}. Philadelphia: Da Capo Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter I --- Modern imaging and historical account of the Archimedes Palimpsest and \textit{The Method}. Illuminates Archimedes's private mechanical heuristics vs. his formal Greek demonstrations.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Fukagawa, Hidetoshi, and Tony Rothman (2008).} \textit{Sacred Mathematics: Japanese Temple Geometry}. Princeton, NJ: Princeton University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Surveys Edo-period sangaku wooden geometry tablets hung at Shinto shrines and Buddhist temples alongside wasan traditions. Illuminates the contrast between public visual temple challenges and guarded algebraic lineage methods.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Guicciardini, Niccol\`o (2009).} \textit{Isaac Newton on Mathematical Certainty and Method}. Cambridge, MA: MIT Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Examines Newton's ambivalence toward Cartesian algebra and his recovery of Pappus's geometrical analysis. Contextualizes Newton's 1708 remark dismissing symbolic algebra as ``the analysis of the bunglers in mathematics.''}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Plofker, Kim (2009).} \textit{Mathematics in India}. Princeton, NJ: Princeton University Press.\\[-0.2em]{\footnotesize\color{mutedink}Chapter II --- Authoritative history covering Sanskrit mathematical verse traditions, Kerala infinite series, and Malayalam yukti rationales. Clarifies how mnemonic verse rules and prose demonstrations coexisted in South Asian mathematical pedagogy.}\par
\hangindent=1.5em\hangafter=1\noindent\textbf{Horiuchi, Annick (2010).} \textit{Japanese Mathematics in the Edo Period (1600--1868): A Study of the Works of Seki Takakazu (?-1708) and Takebe Katahiro (1664--1739)}. Basel: Birkh\"auser.\\[-0.2em]{\footnotesize\color{mutedink}Chapter IV --- Traces the rise of written tenzan algebra, determinants, and circle-series methods in Tokugawa wasan. Primary scholarly study in English on Seki Takakazu's algebraic notation and guild secrecy (hiden).}\par
\endgroup

\end{document}